\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,enumitem,etoolbox}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate]{font=\upshape}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\DeclareRobustCommand{\foreignlanguage}[2]{{\language255 #2}}

\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase}{}{}{}
\makeatother
\author[Y. Ishida and K. Takeuchi]{Contributed by Yawara Ishida and Kota Takeuchi}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\GVF}{\mathrm{GVF}}
\newcommand{\Pl}{\mathrm{Pl}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\hgt}{ht}
\DeclareMathOperator{\std}{std}
\DeclareMathOperator{\cov}{cov}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}

\title{Stability of existentially closed globally valued fields}
\date{Version 2, 1 January 2027}

\begin{document}

\begin{abstract}
The height of an algebraic number measures its complexity. It is defined by absolute values that satisfy a product formula. Fields with such a height are called globally valued fields. For every $e\ge0$, those with Archimedean error at most $e$ have a model companion in unbounded continuous logic. We prove that it is stable: no formula, with or without quantifiers, orders arbitrarily long sequences of elements of bounded height with a fixed gap. This answers a question of Ben Yaacov and Hrushovski. For formulas without quantifiers the result was announced by Ben Yaacov and Hrushovski, and later by them and Adiprasito. The main step is a lower bound for the heights of linear maps with independent copies, proved with the law of large numbers. We also prove a form of a conjecture of Hrushovski: in countable models, functions from the Harder--Narasimhan filtration generate the definable closure. No completion is superstable.
\end{abstract}

\maketitle

\noindent\textbf{About this paper.} This paper is part of a project on open problems in model theory \cite{OpenProblems}. AI agents found its results and proofs and wrote most of the text. Other AI agents reviewed the proofs in two ways, independently of each other: one reconstructed them from the statements of the theorems and, where needed, of intermediate lemmas, and another tried to refute them. People were involved, but no human expert has checked the proofs, and there may be mistakes. Those who make this paper public do not claim to have discovered its results or proofs, and they claim no priority. Please keep this in mind when you cite it.

\section{Introduction}\label{sec:intro}

The field of algebraic numbers is \emph{stable}: no condition $\varphi(x,y)$ that is written with addition, multiplication and quantifiers puts arbitrarily long sequences of its elements in order. (In the field of real numbers there is such a condition: $y-x$ is a square.) Now give every algebraic number its height, a real number that measures how complicated it is. Real numbers are ordered, so formulas about heights might be able to order long sequences. We prove that they cannot do this with a fixed gap between the values, as long as the heights of the elements are bounded. The same is true for algebraic functions and for all other existentially closed globally valued fields. This answers a question of Ben Yaacov and Hrushovski.

\subsection{Heights}\label{sub:heights}

The height of a fraction $a/b$ in lowest terms is the number $\log\max(\abs a,\abs b)$. So $\frac32$ has the height $\log3$, but $\frac{3001}{2000}$, almost the same number, has the height $\log3001$. The height is determined by the absolute values of the number. Besides the usual one, $\abs\cdot_\infty$, there is one for every prime number $p$: if $c=p^ka/b$ with integers $a,b$ not divisible by $p$, then $\abs c_p=p^{-k}$. For example, $\abs{12}_\infty=12$, $\abs{12}_2=\frac14$, $\abs{12}_3=\frac13$, and $\abs{12}_p=1$ for all other primes; the product of these numbers is $1$. This is true for every rational number $c\ne0$ and is called the \emph{product formula}. The height counts the absolute values that are greater than $1$: it is $\hgt(c)=\sum_v\log\max(1,\abs c_v)$, where $v$ runs through $\infty$ and all primes. For $c=\frac32$ this is $\log\frac32+\log2=\log3$.

By the product formula, a number other than $0$ cannot be small for all absolute values together. Suppose that $\abs z_2\le\frac14$, $\abs z_3\le\frac13$, $\abs z_p\le1$ for all other primes, and $\abs z_\infty\le11$. The product of these bounds is $\frac{11}{12}<1$, so $z=0$. (Indeed, $z$ is an integer that is divisible by $12$.)

Every algebraic number has a height of this kind, its \emph{Weil height}. The absolute values of $2^{1/n}$ are $n$-th roots of those of $2$, so $\hgt(2^{1/n})=\frac1n\log2$; the roots of unity have height $0$. Rational functions in a variable $t$ have an absolute value for every point of the projective line, which is $e^{-k}$ at a zero of order $k$ and $e^k$ at a pole of order $k$. The product formula says that there are as many zeros as poles, and the height of a polynomial is its degree.

Ben Yaacov and Hrushovski proposed to study all fields with a product formula together, by the methods of model theory \cite{BY13,BH22}. These \emph{globally valued fields} (Definition~\ref{def:height}) have a measure on the set of their absolute values, and the sum over $v$ is replaced by an integral. For algebraic numbers $\hgt(x+y)\le\hgt(x)+\hgt(y)+\log2$, because $\abs{x+y}_\infty\le2\max(\abs x_\infty,\abs y_\infty)$. The other absolute values are \emph{non-Archimedean}: they do not need the factor $2$. So for algebraic functions $\log2$ can be left out. A bound $e$ for this summand is called the \emph{Archimedean error}. Let $\GVF_e$ be the theory of the globally valued fields with Archimedean error at most $e$; these are its models.

\subsection{The question}\label{sub:question}

A formula about heights has real numbers as values, instead of `true' and `false'. It is built from heights of polynomials, such as $\hgt(x-y)$, by continuous functions, and by suprema and infima over all elements of bounded height, which take the place of quantifiers. With them a formula can search for solutions of equations. For example, let $H(s,p)$ be the larger height of the two roots of $z^2-sz+p=0$, see \eqref{eq:roots}. So $H(5,6)=\log3$, with the roots $2$ and $3$.

Can a formula $\varphi(x,y)$ see which of two elements comes first? Take $x_1,\dots,x_n$ and $y_1,\dots,y_n$, and write the numbers $\varphi(x_i,y_j)$ into a square table. We call the table \emph{ordered} with the gap $\delta>0$ if there is a number $\gamma$ such that all entries above the diagonal are at most $\gamma$ and all entries below it are at least $\gamma+\delta$. For $x_i=y_i=2^i$ and $\varphi(x,y)=\hgt(x)-\hgt(y)$ the entries are $(i-j)\log2$, and the table is ordered, but the heights $i\log2$ are not bounded. For $x_i=y_i=2^{1/i}$ the heights $\frac1i\log2$ are bounded, and the formula $\hgt(y)-\hgt(x)$ gives an ordered table, but its gap tends to $0$ when $n$ grows. So we fix the gap and a bound for the heights. A formula $\varphi(x,y)$ is \emph{stable} in a theory if for all $R,\delta>0$ there is a number $n$ such that no model of the theory contains an ordered table of size $n$ with the gap $\delta$ and elements of height at most $R$. A theory is \emph{stable} if all formulas are (Definition~\ref{def:stable}). The gap is essential. In ordinary logic, where every statement is true or false, the formula $\hgt(x)<\hgt(y)$ orders the numbers $2^{1/i}$. In this logic the theory of the algebraic numbers with their heights is even undecidable \cite[p.~5]{BDHS}: one can define the ring of totally real algebraic integers \cite[Theorem~3]{HS}, and this ring is undecidable by a theorem of Julia Robinson \cite{Ro}, see \cite[p.~1]{HS}.

It is not clear in advance that formulas about heights are stable, because heights are defined by maxima. The maximum norm of vectors is not stable: let $x_i$ be the vector with $i$ ones, followed by zeros, and $y_j$ the $j$-th unit vector. The norm of $x_i$ and of $y_j$ is $1$, but that of $x_i+y_j$ is $1$ if $i<j$, and $2$ if $i>j$.

Why does one want to know this? Stable theories have a good notion of independence, similar to linear independence. For fields without heights it was used in Diophantine geometry, in the proof of the geometric Mordell--Lang conjecture, so a connection with heights is called desirable in \cite[p.~3]{BDHS}.

\subsection{The result}\label{sub:result}

A model of $\GVF_e$ is called \emph{existentially closed} if every finite system of polynomial equations, inequations and strict inequalities between heights over it that has a solution in a larger model of $\GVF_e$ has one in the model itself. (Without heights this says that a field is algebraically closed.) Szachniewicz proved that the field of algebraic numbers has this property \cite[Theorem 3.2.15]{Sz}, and Ben Yaacov and Hrushovski proved it for the algebraic closures of $\Q(t)$ and of $\Fp(t)$ \cite[Theorem 2.1]{BH22}. The existentially closed models are the models of a theory $T_e^*$, the \emph{model companion} of $\GVF_e$, by another paper of this project \cite[Theorem 1.7]{Com}.

\begin{theorem}\label{thm:main}
For every $e\ge0$ the model companion $T^*_e$ of $\GVF_e$ is stable. So every completion of $T_e^*$ is stable, that is, the theory of the field of algebraic numbers with a positive multiple of the Weil height, and the theories of the algebraic closures of $\Q(t)$ and of $\Fp(t)$, for all primes $p$, with the height that is given by the degree.
\end{theorem}

\begin{corollary}\label{cor:qf}
Every formula without quantifiers is stable in $\GVF_e$.
\end{corollary}

\emph{What was known.} In 2013 Ben Yaacov asked in a report on joint work with Hrushovski: ``Is the model companion stable?'' \cite[p.~38]{BY13}. Hrushovski conjectured this in 2016, ``at least at the qf level'' \cite[Conjecture~5.2]{Hr16}, that is, for formulas without quantifiers, and in 2018 for all formulas \cite[p.~27]{Hr18}. Corollary~\ref{cor:qf} is a theorem in slides of Hrushovski of 2017 on joint work with Ben Yaacov, with an outline of a proof \cite[pp.~22--28]{Hr17}; our proof in Section~\ref{sec:symmetry} has the same plan. It was announced again by Adiprasito, Ben Yaacov and Hrushovski in 2022 \cite[p.~28]{Hr22} and 2024 \cite[p.~27]{Hr24}, see also \cite[Section 1.3]{Sz}. For formulas with quantifiers there are results on special formulas and sets in \cite[p.~32]{Hr17}, \cite[pp.~24--25]{Hr18} and \cite[p.~30]{Hr24}. For algebraically closed fields with one non-Archimedean absolute value Ben Yaacov proved stability for all formulas \cite[Theorem 2.4 and Corollary 2.10]{BY14}. We do not claim that Theorem~\ref{thm:main}, Corollary~\ref{cor:qf} or Theorem~\ref{thm:closed} is new.

\emph{Why quantifiers matter.} The heights of all polynomials in $s$ and $p$ do not determine $H(s,p)$. Let $s=u+v$ and $p=uv$ with two variables $u$ and $v$; these are the roots. We consider two heights on the field $\Q(u,v)$: the one that is given by the degree in $u$, and the mean of this one and the one for $v$. They agree for symmetric expressions, so on the field $\Q(s,p)$. But $u$ and $v$ have the heights $1$ and $0$ in the first case, and $\frac12$ and $\frac12$ in the second case. So $H(s,p)$ is $1$ or $\frac12$ (a case of \cite[Example 10.6]{BDHS}). A formula with quantifiers sees more than all formulas without them, so it might see an order.

\emph{Further results.} Hrushovski conjectured in 2018 that the missing information is given by certain functions that find subspaces of small volume, the \emph{Minkowski functions} \cite[pp.~18--19]{Hr18}. We prove a form of this conjecture (Theorem~\ref{thm:closed}). Let $F$ be a perfect subfield of two countable models of $T_e^*$, with the same heights, and with $\sqrt{-1}\in F$ if the characteristic is $0$. If $F$ is closed under Minkowski functions in both models, then every formula has the same values at the elements of $F$ in both. The stronger property of superstability fails for $T_e^*$ (Proposition~\ref{prop:superstable}).

\subsection{The idea of the proof}\label{sub:idea}

\emph{One equation.} Suppose that a formula $\varphi$ has arbitrarily large ordered tables with a fixed gap $\delta$ and elements of bounded height. By the construction of Ehrenfeucht and Mostowski there is then one field with a sequence of pairs $(a_i,b_i)$, indexed by the rational numbers, such that $\varphi(a_0,b_1)\le\gamma$ and $\varphi(a_0,b_{-1})\ge\gamma+\delta$, but no formula distinguishes the pairs with the indices $i_1<\dots<i_k$ from those with the indices $j_1<\dots<j_k$. We show that nevertheless $\varphi(a_0,b_1)=\varphi(a_0,b_{-1})$, a contradiction.

For formulas without quantifiers it suffices that all heights of polynomials agree at the two pairs (Section~\ref{sec:symmetry}). For all formulas we take existentially closed fields $U$ and $V$ that contain $a_0,b_1$ and $a_0,b_{-1}$, respectively. Let $D\subset U$ be the field that is generated by two smaller existentially closed fields, one with $a_0$ and one with $b_1$. By Section~\ref{sec:symmetry}, $V$ contains a copy of $D$ with the same heights, in which $b_{-1}$ takes the place of $b_1$. We construct a globally valued field that contains $U$ and $V$ such that the two copies of $D$ coincide. This suffices, because the values of formulas do not change when an existentially closed field is embedded into another one.

\emph{Numbers that are too small.} The only obstacle to such a field is the product formula. Recall that no number $z\ne0$ has the bounds $\frac14$, $\frac13$ and $11$. In the same way, if the heights of $U$ and $V$ do not extend to the field that $U$ and $V$ generate freely over $D$, then this field contains an element $\Psi=f_1g_1+\dots+f_rg_r\ne0$, with $f_i$ in $U$ and $g_i$ in $V$, for which the absolute values on $U$ and on $V$ force upper bounds whose product is less than $1$. If $r=1$, this is impossible, because $f_1$ and $g_1$ satisfy the product formula. If $r>1$, we look for a vector $\lambda$ with coordinates in $D$ for which the element $\lambda_1f_1+\dots+\lambda_rf_r$ of $U$ is too small, or for a similar element of $V$. The bounds for $\Psi$ give a norm at every absolute value such that this element is small if $\lambda$ is short. So we need a vector $\lambda\ne0$ that is short for all these norms together, like a short vector in a lattice. For example, the pairs $(x,y)$ of integers with $\abs{x-5y}_2\le\frac14$ and $\abs{x-5y}_3\le\frac13$ form a lattice; here $x-5y$ is divisible by $12$. A basis spans a parallelogram of area $12$, so by a theorem of Minkowski there is a vector $\ne0$ of length at most $\sqrt2\cdot\sqrt{12}$, for example $(2,-2)$. Over existentially closed fields there is a theorem of this kind \cite[Theorem 1.5]{Com}, so the argument would work if $D$ were existentially closed. Without Archimedean absolute values it is in slides of Ben Yaacov \cite[slides 5 and 16--18]{BY17}.

\emph{The main step.} However, $D$ is not existentially closed, and there may be no short vectors over it. But we only have to show that the linear map $\lambda\mapsto\lambda_1f_1+\dots+\lambda_rf_r$ cannot have small norms at all absolute values together. This is Theorem~\ref{thm:estimate}, a lower bound for the \emph{height} of the map, that is, for the sum (or integral) of the logarithms of these norms. The bound is false for arbitrary injective linear maps (Example~\ref{ex:fail}). But here we can move the index $1$ to $n$ other places and obtain $n$ independent copies of the map. Their tensor product is a linear map in $r^n$ variables. The $n$ copies of $b_1$ together lie in one existentially closed field, and over this field there are short vectors.

Suppose for example that $r=2$, and that at some absolute value the norm of $\lambda$ is $\max(2\abs{\lambda_1},\frac12\abs{\lambda_2})$. In the product each of the $2^n$ coordinates has a weight $2^k$. The weights can depend on $a_0$, so we have to look for vectors that are short without them, and then the largest weight $2^n$ seems to spoil the estimate. But $k$ is a sum of $n$ signs $\pm1$, and mostly they almost cancel: for $n=1000$ the weight is between $2^{-100}$ and $2^{100}$ for more than $99.8$ percent of the coordinates. We only use vectors for which the other coordinates vanish. This costs almost nothing, and the error for one copy is a factor $2^{1/10}$ instead of $2$. By the law of large numbers it tends to $1$.

One error remains, like the factor $\sqrt r$ in Minkowski's theorem. It disappears when we take powers $\Psi^m$: the product of the bounds decreases exponentially in $m$, but the number of summands grows only polynomially.

\subsection{The parts of the paper, and what remains open}\label{sub:parts}

Sections~\ref{sec:norms} to~\ref{sec:mixed} contain the definitions and the tools, Section~\ref{sec:symmetry} the proof of Corollary~\ref{cor:qf}, Section~\ref{sec:estimate} the main step, and Section~\ref{sec:amalgamation} the common extension of $U$ and $V$; it can be read before Section~\ref{sec:estimate}. Theorem~\ref{thm:closed} does not use Section~\ref{sec:estimate}.

We end with two open questions. Roots of unity of growing order have limits in a larger field, which are new elements of height $0$, and so have the numbers $2^{1/n}$. By a theorem of Bilu no formula without quantifiers distinguishes these new elements \cite[Section 3.6]{CL}. Is this true for all formulas (Question~\ref{q:minimal})? The second question asks how large ordered tables can be. For $e=0$ and $\hgt(x-y)$ the size is less than $\exp(1+4\pi R/\delta)$, but we do not know such a bound for $H(s,p)$ (Question~\ref{q:bounds}).

\section{Heights, formulas and norms}\label{sec:norms}

This section begins with the formal definitions of heights, formulas and models, as in \cite{BDHS}. Then we represent heights by integrals over absolute values, and single out the functions of the absolute value that are determined by the heights over a subfield. Finally we introduce norms that vary with the absolute value. They are the language of the whole proof; lattices in $\Q^r$ are a special case (Example~\ref{ex:lattice}).

\subsection{Definitions}\label{sub:definitions}

For tuples $x\in F^n$ and $y\in F^m$ let $(x,y)\in F^{n+m}$ be the concatenation and $x\otimes y=(x_iy_j)_{i,j}\in F^{nm}$ the tuple of all products.

\begin{definition}[{\cite[Definition 1.1]{BDHS}}]\label{def:height}
Let $e\ge0$. A \emph{height} with \emph{Archimedean error} at most $e$ on a field $F$ is a function $h$ from the finite nonempty tuples of elements of $F$ to $\R\cup\{-\infty\}$ such that for all $x\in F^n$ and $y\in F^m$
\begin{enumerate}[label=(\roman*)]
\item $h(x)=-\infty$ if and only if $x=0$;
\item $h(1,1)=0$, and $h(x)$ does not change when the entries of $x$ are permuted;
\item $h(x\otimes y)=h(x)+h(y)$ and $h(x)\le h(x,y)$;
\item $h(x+y)\le h(x,y)+e$ if $m=n$.
\end{enumerate}
The height is \emph{global} if $h(c)=0$ for all $c\in F^\times$. A \emph{globally valued field} is a field with a global height. We write $\hgt(c)=h(1,c)$ for $c\in F$, and for a tuple $x$ we denote by $\hgt(x)$ the maximum of the heights of its entries.
\end{definition}

The axioms say that $h$ behaves like $h(x)=\int\log\max_i\abs{x_i}_w\,d\nu(w)$ for a measure $\nu$ on absolute values $w$ of $F$. For such an integral the first part of (iii) holds because the largest product $\abs{x_iy_j}_w$ is the product of the two maxima. Condition (iv) is the triangle inequality: at an Archimedean absolute value it costs a factor $2$, and $e$ bounds the sum of these losses. The condition $h(c)=0$ is the product formula $\int\log\abs c_w\,d\nu(w)=0$. In fact every global height on a countable field is an integral of this kind (Fact~\ref{fact:repr}).

The main examples are the field $Q_a$ for $a>0$, which is the field $\Qbar$ of algebraic numbers with $a$ times the absolute logarithmic Weil height, and the algebraic closures $F_p$ of $\Fp(t)$, for a prime $p$, and $F_0$ of $\Q(t)$, with the height that is defined by degrees: the height of a tuple of polynomials in $t$ without a common factor is the largest degree. There the constants have height $0$, and $\hgt(t)=1$. In $Q_a$ the number $e$ can be any number $\ge a\log2$, and in $F_p$ and $F_0$ it can be $0$.

\emph{Formulas.} Heights are real numbers, so the appropriate logic is continuous. We use the unbounded continuous logic of \cite{BY08} in the form of \cite[Section~11]{BDHS}. Atomic formulas are heights of tuples of polynomials, with the value $-1$ for the zero tuple, and equations with the values $0$ (true) and $1$ (false). Connectives are continuous functions. The quantifiers are $\sup_xf(\hgt(x))\varphi(x,y)$ and $\inf_xf(\hgt(x))\varphi(x,y)$ with continuous functions $f\colon[0,\infty)\to\R$ of compact support; so they see only elements of bounded height. (In \cite{BDHS} such an infimum is replaced by $0$ if it is positive, and such a supremum if it is negative. This makes no difference if there are elements of arbitrarily large height, as in all models of the theory $T_e^*$ below. In \cite{BY13} the functions $w\mapsto\log\abs c_w$ belong to a second sort, an $L^1$ lattice; here, as in \cite{BDHS}, the heights are predicates.) For example, the larger height of the two roots of a quadratic equation,
\begin{equation}\label{eq:roots}
H(s,p)=\max\{\hgt(z):z^2-sz+p=0\},
\end{equation}
is given by a formula as long as $\hgt(s)$ and $\hgt(p)$ are bounded by a constant $R$. Indeed, if $z$ is a root and $\abs z_w>1$, then $\abs z^2_w\le2\max(\abs s_w,\abs p_w)\abs z_w$, where the factor $2$ is needed only at Archimedean absolute values. Hence $\hgt(z)\le\hgt(s)+\hgt(p)+\hgt(2)\le2R+e$. So if $f=1$ on $[0,2R+e]$, and if $[z^2-sz+p=0]$ denotes the value of the equation, then
\[
H(s,p)=\sup_z\,f(\hgt(z))\,\bigl(1-[z^2-sz+p=0]\bigr)\,\hgt(z).
\]

\emph{Models.} The globally valued fields with Archimedean error at most $e$ are the models of a theory $\GVF_e$. A model $M$ of $\GVF_e$ is \emph{existentially closed} if every finite system of polynomial equations and inequations and of strict inequalities for heights of tuples of polynomials, all over $M$, that has a solution in an extension $M'\models\GVF_e$ of $M$ has a solution in $M$. These fields are the models of a theory $T_e^*$, the \emph{model companion} of $\GVF_e$. That it exists was conjectured in \cite[Conjecture 12.7]{BDHS} and is proved in \cite[Theorem 1.7]{Com}, a paper of the same project. Every model of $\GVF_e$ embeds into a model of $T_e^*$, and all embeddings between models of $T^*_e$ are \emph{elementary}, that is, they preserve the values of all formulas. The completions of $T_e^*$ are the theories of the fields $F_p$, $F_0$ and $Q_a$ with $a\log2\le e$ \cite[Corollary 7.3]{Com}. That these fields are existentially closed was proved by Ben Yaacov and Hrushovski for $F_p$ and $F_0$ \cite[Theorem 2.1]{BH22}, and by Szachniewicz for $Q_a$ \cite[Theorem 3.2.15]{Sz}.

\emph{Stability.} This is the formal version of the definition by ordered tables in Section~\ref{sub:question}.

\begin{definition}\label{def:stable}
A formula $\varphi(x,y)$, where $x,y$ are tuples of variables, is \emph{stable} in a theory $T\supset\GVF_e$ if for all real numbers $R,\delta>0$ there is an integer $n$ such that no model of $T$ contains tuples $x_1,\dots,x_n$ and $y_1,\dots,y_n$ of height at most $R$ for which there is $\gamma\in\R$ with
\[
\varphi(x_i,y_j)\le\gamma\ \text{ for }i<j\qquad\text{and}\qquad\varphi(x_i,y_j)\ge\gamma+\delta\ \text{ for }i>j .
\]
The theory $T$ is \emph{stable} if all formulas are stable in $T$.
\end{definition}

\subsection{Heights as integrals}\label{sub:integrals}

For a tuple $x$ and an absolute value $w$ we write $\norm x_w=\max_i\abs{x_i}_w$. An absolute value is trivial if its only values are $0$ and $1$.

\begin{fact}[{\cite[Corollary 7.11 and Remark 5.15]{BDHS}}]\label{fact:repr}
Let $L$ be a countable globally valued field, and let $\Omega$ be the set of nontrivial absolute values on $L$, a Borel subset of the Polish space $\R^L$. There is a measure $\nu$ on $\Omega$ such that for every $c\in L^\times$ the function $w\mapsto\log\abs c_w$ is integrable with integral $0$, and
\[
h(x)=\int_\Omega\log\norm x_w\,d\nu(w)
\]
for every nonzero tuple $x$ of elements of $L$. One can choose $\nu$ such that almost every Archimedean $w$ is the restriction of the usual absolute value of $\C$ under an embedding $L\to\C$.
\end{fact}

The equation $\int\log\abs c_w\,d\nu(w)=0$ is the \emph{product formula}. We fix $L$ and $\nu$ in this section. The elements of $\Omega$ are called \emph{places}, and $\int b$ means $\int_\Omega b\,d\nu$. Let $\chi(w)=1$ if $w$ is Archimedean, and $\chi(w)=0$ otherwise. Since $\log\max(1,\abs2_w)=\chi(w)\log2$, we have
\[
\rho:=\int\chi=\frac{\hgt(2)}{\log2},\qquad\text{and}\qquad \Bigl|\sum_{i=1}^mc_i\Bigr|_w\le m^{\chi(w)}\max_i\abs{c_i}_w .
\]

Let $F\subset L$ be a subfield. A place is \emph{trivial on $F$} if its restriction to $F$ is trivial. Let $\Lambda(F)$ be the set of all functions $\frac1k(\log\norm x-\log\norm y)$ on $\Omega$ with an integer $k\ge1$ and nonzero tuples $x,y$ of elements of $F$. Since
\begin{align*}
\log\norm x+\log\norm y&=\log\norm{x\otimes y},\\
\max(\log\norm x,\log\norm y)&=\log\norm{(x,y)},
\end{align*}
and $k\log\norm x=\log\norm{(x_i^k)_i}$, the set $\Lambda(F)$ is a vector space over $\Q$ that is closed under maxima and minima. The integral of the function above is $\frac1k(h(x)-h(y))$. We denote by $L^1(F)$ the closure of $\Lambda(F)$ in $L^1(\Omega,\nu)$ and call its elements \emph{functions over $F$}. They are defined up to null sets.

\begin{lemma}\label{lem:functions}
Let $F\subset L$ be a subfield.
\begin{enumerate}[label=(\alph*)]
\item There is $g_F\in L^1(F)$ such that $g_F(w)>0$ if $w$ is nontrivial on $F$, and $g_F(w)=0$ otherwise. Put $\Omega_F=\{g_F>0\}$.
\item There is a $\sigma$-algebra $\Sigma_F$ on $\Omega_F$, which contains the null sets, such that $L^1(F)$ consists of all $b\in L^1(\Omega,\nu)$ that vanish almost everywhere outside $\Omega_F$ and for which $b/g_F$ is $\Sigma_F$-measurable.
\item Let $\theta\colon F\to F'$ be an isomorphism between subfields of $L$ that preserves heights. There is a unique linear isometry $\theta_*\colon L^1(F)\to L^1(F')$ that preserves maxima, minima and integrals and satisfies $\theta_*(\log\norm x)=\log\norm{\theta(x)}$ for all nonzero tuples $x$. It induces an isomorphism from $\Sigma_F$ to $\Sigma_{F'}$ modulo null sets.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take $g_F=\sum_{c\in F^\times}d_c\,\bigl|\log\abs c\bigr|$ with real numbers $d_c>0$ such that the sum of the integrals is finite.

(b) The measure $\mu=g_F\nu$ on $\Omega_F$ is finite, and the functions in $L^1(F)$ vanish outside $\Omega_F$. So $b\mapsto b/g_F$ is an isometry from $L^1(F)$ onto a closed subspace $\mathcal E$ of $L^1(\mu)$ that contains $1$ and is closed under maxima and minima. Let $\Sigma_F$ be the set of all $S$ with $1_S\in\mathcal E$. This is a $\sigma$-algebra. If $f\in\mathcal E$ and $t\in\R$, then $1_{\{f>t\}}=\lim_k\min(1,k\max(f-t,0))$ belongs to $\mathcal E$. So the elements of $\mathcal E$ are $\Sigma_F$-measurable. Conversely, a $\Sigma_F$-measurable function in $L^1(\mu)$ is a limit of simple functions and belongs to $\mathcal E$.

(c) If $b=\frac1k(\log\norm x-\log\norm y)$, then $\abs b=\max(b,-b)$ belongs to $\Lambda(F)$, so $\int\abs b$ is determined by the height on $F$. Hence $\theta$ induces a well-defined isometry from $\Lambda(F)$ onto $\Lambda(F')$, and it extends to the closures. The function $\theta_*(g_F)$ is positive on $\Omega_{F'}$ and $0$ elsewhere, up to a null set, because it is again a sum as in the proof of (a). A set $S\subset\Omega_F$ belongs to $\Sigma_F$ if and only if $1_Sg_F\in L^1(F)$, and these functions are the $b\in L^1(F)$ with $\min(b,g_F-b)=0$. So $\theta_*$ maps them to the functions $1_{S'}\theta_*(g_F)$ with $S'\in\Sigma_{F'}$.
\end{proof}

We call the elements of $\Sigma_F$ the \emph{$F$-sets}. By (b), if $b\in L^1(F)$ and $S$ is an $F$-set, then $1_Sb\in L^1(F)$, and $\{b>0\}$ is an $F$-set. If $f\colon\R^m\to\R$ is a Borel function with $f(tx)=tf(x)$ for $t>0$, and if $b_1,\dots,b_m\in L^1(F)$ and $f(b_1,\dots,b_m)$ is integrable, then $f(b_1,\dots,b_m)\in L^1(F)$. On the Archimedean places homogeneity is not needed, because $\chi\in L^1(F)$. By (c), if $\theta$ is as in (c), then all data that are described by functions over $F$ can be transported to $F'$, and the integrals do not change. We use this constantly.

\begin{example}\label{ex:functions}
Let $L$ have characteristic $0$, and let $F=\Q$. A place $w$ that is nontrivial on $\Q$ is there a power $\abs\cdot_p^t$ of the $p$-adic absolute value, with $t=t(w)>0$, or, for almost every Archimedean $w$, the usual one $\abs\cdot_\infty$, and then we put $t(w)=1$. A function over $\Q$ must scale with the logarithm of the absolute value. So the functions over $\Q$ are the functions $w\mapsto t(w)b_p$, where a real number $b_p$ is given for every prime number $p$ and for $p=\infty$, and $\sum_p\abs{b_p}<\infty$ (if $\rho>0$). The integral of this function is $\rho\sum_pb_p$: by the product formula for the number $p$, the integral of $t$ over the places above $p$ is the same number for all $p$, and for $p=\infty$ it is $\rho$. In particular the measure $\nu$ may split $\abs\cdot_p$ into several of its powers, and the heights over $\Q$ do not see how this is done. A function of $w$ that depends only on the restriction to $\Q$, but does not scale in this way, is not a function over $\Q$.
\end{example}

\subsection{Adelic norms}\label{sub:norms}

An adelic norm on a vector space over $F$ consists of a norm for every place, such that the values are functions over $F$. All norms are written additively, so $N_w(\lambda)$ is the logarithm of the norm of $\lambda$ at the place $w$. Such norms are well known: they are the adelic vector bundles on adelic curves of Chen and Moriwaki \cite[Chapter 4]{CM20} and the adelic valuations of Hrushovski \cite[p.~18]{Hr18}. We need only the few facts that we prove here.

\emph{From now on every field $F\subset L$ of characteristic $0$ over which we consider norms contains $\sqrt{-1}$, so that its image under an embedding in $\C$ is dense.} Let $W$ be a vector space over $F$ of finite dimension $r\ge1$. For a basis $e=(e_1,\dots,e_r)$ of $W$ and $c\in F^r\setminus0$ let $\std_e(\sum_ic_ie_i)$ be the function whose value at $w$ is $\log\max_i\abs{c_i}_w$ if $w$ is non-Archimedean, and $\frac12\log\sum_i\abs{c_i}_w^2$ if $w$ is Archimedean.

\begin{definition}\label{def:norm}
An \emph{adelic norm} $N$ on $W$ over $F$ assigns to every $\lambda\in W\setminus0$ a function $N(\lambda)\in L^1(F)$, written $w\mapsto N_w(\lambda)$, such that the following holds for almost every place $w$.
\begin{enumerate}[label=(\arabic*)]
\item $N_w(c\lambda)=\log\abs c_w+N_w(\lambda)$ for $c\in F^\times$ and $\lambda\in W\setminus0$.
\item If $w$ is non-Archimedean, then $W$ has a basis $f_1,\dots,f_r$ with $N_w(\sum_ic_if_i)=\max_i(\log\abs{c_i}_w+N_w(f_i))$ for all $c\in F^r\setminus0$.
\item If $w$ is Archimedean, then $\exp N_w$ is the restriction of a Hermitian norm on $W\otimes_F\C$, for an embedding $F\to\C$ that induces $w$.
\item There are a basis $e$ of $W$ and $b\in L^1(F)$, which do not depend on $w$, with $\abs{N_w(\lambda)-\std_{e,w}(\lambda)}\le b(w)$ for all $\lambda\in W\setminus0$.
\end{enumerate}
\end{definition}

A basis as in (2) is called \emph{orthogonal} for $N_w$. For Archimedean $w$ the word has its usual meaning, for bases of $W\otimes_F\C$. If $w$ is trivial on $F$, then $N_w=0$. If (4) holds for one basis $e$, then it holds for every basis. For example, $\std_e$ is an adelic norm.

\begin{example}[Lattices]\label{ex:lattice}
Over $\Q$, with the usual absolute values $\abs\cdot_p$ and $\abs\cdot_\infty$ and with Euclidean instead of Hermitian norms, the following adelic norms are the same as lattices. Let $\Gamma\subset\Q^r$ be the group that is generated by a basis $f_1,\dots,f_r$ of $\Q^r$. Let $N_\infty(\lambda)$ be the logarithm of the Euclidean length of $\lambda$, and for a prime number $p$ let $N_p$ be the norm for which $f_1,\dots,f_r$ is orthogonal with the values $0$. So $N_p(\lambda)\le0$ for all $p$ if and only if $\lambda\in\Gamma$. If $\lambda\in\Gamma$ is not a multiple $k\lambda'$ of an element $\lambda'\in\Gamma$ with $k\ge2$, then $N_p(\lambda)=0$ for all $p$. So the sum of all $N_p(\lambda)$ and $N_\infty(\lambda)$, which corresponds to $\int N(\lambda)$, is the logarithm of the length of $\lambda$.

For example, let $\Gamma$ be the lattice of the introduction, which consists of all $(x,y)\in\mathbb Z^2$ for which $x-5y$ is divisible by $12$. It has the basis $(12,0)$, $(5,1)$, so the area of the parallelogram that is spanned by a basis is $12$. Its shortest vector is $(2,-2)$, of length $\sqrt8$. By a theorem of Minkowski every lattice in $\Q^r$ contains a nonzero vector of length at most $\sqrt r\,\mathrm{vol}^{1/r}$, where $\mathrm{vol}$ is the volume of the parallelepiped that is spanned by a basis; here this number is $\sqrt{24}$. In the notation that we introduce below, the theorem says that there is $\lambda\ne0$ with $\int N(\lambda)\le\frac1r\cov(N)+\frac12\log r$. In Section~\ref{sec:closed} we shall see that a theorem of this form holds over existentially closed fields.
\end{example}

Let $w$ be non-Archimedean and let $W'\subset W$ be a subspace. Then \emph{there is an orthogonal basis of $W$ for $N_w$ that contains a basis of $W'$.} Indeed, let $f$ be an orthogonal basis and $0\ne\lambda=\sum_ic_if_i\in W'$. If $i$ is an index for which $\log\abs{c_i}_w+N_w(f_i)$ is maximal, then we obtain again an orthogonal basis when we replace $f_i$ by $\lambda$, and $W'$ is the direct sum of $F\lambda$ and the intersection of $W'$ with the span of the other $f_{i'}$. We continue with this intersection. For Archimedean $w$ the same is true over $\C$. In particular, if $w$ is non-Archimedean, $X_1,\dots,X_k$ span the space $W^*$ of linear forms on $W$, and $b_1,\dots,b_k\in\R$, then the norm
\begin{equation}\label{eq:matrixnorm}
\lambda\mapsto\max_i\bigl(\log\abs{X_i(\lambda)}_w+b_i\bigr)
\end{equation}
has an orthogonal basis in $W$: apply this to the image of $W$ in $F^k$ under $(X_1,\dots,X_k)$. The basis stays orthogonal for \eqref{eq:matrixnorm} over every larger field.

It follows that adelic norms admit the usual operations.
\begin{itemize}
\item \emph{Subspaces and quotients.} The restriction of $N$ to a subspace $W'$ and the quotient norm $\lambda''\mapsto\inf\{N(\lambda):\lambda\mapsto\lambda''\}$ on $W/W'$ are adelic norms.
\item \emph{Duality.} The \emph{dual norm} on $W^*=\Hom_F(W,F)$ is the adelic norm
\[
N^*_w(X)=\sup_{\lambda\in W\setminus0}\bigl(\log\abs{X(\lambda)}_w-N_w(\lambda)\bigr).
\]
If $f$ is an orthogonal basis for $N_w$, then the dual basis is orthogonal for $N_w^*$, and $N_w^*(f_i^*)=-N_w(f_i)$.
\item \emph{Tensor products.} For two spaces $(W,N)$ and $(W',N')$ there is the adelic norm $N\otimes N'$ on $W\otimes W'$, for which the products of the elements of orthogonal bases form an orthogonal basis and $(N\otimes N')_w(\lambda\otimes\lambda')=N_w(\lambda)+N'_w(\lambda')$.
\item \emph{Larger fields.} If $F\subset F'\subset L$, then $N$ extends to an adelic norm on $W\otimes_FF'$ over $F'$ for which every orthogonal basis for $N_w$ in $W$ stays orthogonal. We denote it by $N$ again.
\item \emph{Different norms at different places.} If $\Omega_F$ is a disjoint union of finitely many $F$-sets, and an adelic norm on $W$ is given for each of them, then we obtain an adelic norm if we take at every place the norm that belongs to the set in which it lies.
\end{itemize}

The values of all these norms are functions over $F$ (over $F'$ for the extension): at non-Archimedean places they are infima or suprema over countably many vectors or representations, and at Archimedean places they are continuous functions of the entries of Gram matrices, which are determined by the values of $N$ at finitely many vectors. Condition (4) holds with the same bounds: if $e$ contains a basis of $W'$, then all operations turn standard norms into standard norms, and they do not increase the distance of two norms; for the tensor product the two bounds are added.

\emph{Covolumes.} Let $e$ be a basis of $W$. For bases $f$ of $W$ (of $W\otimes\C$ if $w$ is Archimedean) let $\det(f:e)$ be the determinant of the matrix that expresses $f$ by $e$. If $f$ is orthogonal for $N_w$, we put
\begin{equation}\label{eq:cov}
\begin{aligned}
\cov_w(N;e)&=\sum_{i=1}^rN_w(f_i)-\log\abs{\det(f:e)}_w,\\
\cov(N)&=\int\cov_w(N;e)\,d\nu(w).
\end{aligned}
\end{equation}
The number $\cov_w(N;e)$ is the logarithm of the norm of $e_1\wedge\dots\wedge e_r$ for the norm on $\bigwedge^rW$ induced by $N_w$. So it does not depend on $f$. If we change $e$, then a summand $\log\abs d_w$ with $d\in F^\times$ is added. So $\cov(N)$ does not depend on $e$, by the product formula. We have $\cov(\std_e)=0$, and $\cov$ does not change if we extend $N$ to a larger field. For a lattice as in Example~\ref{ex:lattice} the number $\cov(N)$ is the logarithm of the volume that is spanned by a basis. To see this, let $e$ be the standard basis of $\Q^r$. Then the Archimedean summand is $0$, and the other ones have the sum $-\sum_p\log\abs{\det(f:e)}_p=\log\abs{\det(f:e)}_\infty$, by the product formula. In Arakelov geometry $-\cov(N)$ is the degree of the adelic vector bundle $(W,N)$.

\begin{lemma}\label{lem:cov}
Let $N$ be an adelic norm on $W$, let $e$ be a basis of $W$, and let $w$ be a place as in Definition~\textup{\ref{def:norm}}.
\begin{enumerate}[label=(\alph*)]
\item $\cov_w(N;e)\le\sum_iN_w(f_i)-\log\abs{\det(f:e)}_w$ for every basis $f$ of $W$ \textup{(}or of $W\otimes\C$\textup{)}.
\item $\cov_w(N^*;e^*)=-\cov_w(N;e)$, and for all $X_1,\dots,X_r\in W^*$
\[
\log\abs{\det(X_i(e_j))_{i,j}}_w\le\cov_w(N;e)+\sum_iN_w^*(X_i).
\]
\item If $N'$ is a second adelic norm and $N_w\le N'_w+s$ on $W\setminus0$ with $s\in\R$, then $\cov_w(N;e)\le\cov_w(N';e)+rs$.
\item Let $W'\subset W$ be a subspace, and let $e$ consist of a basis $e'$ of $W'$ and representatives of a basis $e''$ of $W/W'$. Then $\cov_w(N;e)=\cov_w(N|_{W'};e')+\cov_w(N'';e'')$ with the quotient norm $N''$.
\item Let $X_1,\dots,X_k\in W^*$ be linearly independent and $W'=\bigcap_i\ker X_i\ne0$, and let $e$ consist of a basis $e'$ of $W'$ and vectors $e''_1,\dots,e''_k$ with $X_i(e''_j)=\delta_{ij}$. Then $\cov_w(N|_{W'};e')\le\cov_w(N;e)+\sum_iN_w^*(X_i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Hadamard's inequality: express $f$ by an orthogonal basis and estimate the determinant. The first part of (b) follows from the definition, and the second part is (a) for the dual norm. For (c) apply (a) to $N$ and an orthogonal basis for $N'$. For (d) use an orthogonal basis that contains a basis of $W'$; the images of its other elements form an orthogonal basis of $W/W'$ for $N''$, with the same values. For (e) we apply (b) to $W/W'$. The $X_i$ are linear forms on this space with $N''^*_w(X_i)=N^*_w(X_i)$, so $0\le\cov_w(N'';e'')+\sum_iN^*_w(X_i)$, and (d) gives the claim.
\end{proof}

\emph{The height of a linear map.} Let $u\colon W\to L$ be a nonzero $F$-linear map. We put
\[
N^*_w(u)=\sup_{\lambda\in W\setminus0}\bigl(\log\abs{u(\lambda)}_w-N_w(\lambda)\bigr),\qquad h_N(u)=\int N^*_w(u)\,d\nu(w).
\]
By (4) this function is integrable, and it is a function over the field generated by $F$ and $u(W)$. If $f$ is an orthogonal basis and $w$ is non-Archimedean, then $N^*_w(u)=\max_i(\log\abs{u(f_i)}_w-N_w(f_i))$. In particular $N_w^*(u)$ does not change if we extend $N$ and $u$ to a larger field.

\emph{Small vectors give lower bounds for the height of a linear map.} If $\lambda\in W$ and $u(\lambda)\ne0$, then $\log\abs{u(\lambda)}_w\le N^*_w(u)+N_w(\lambda)$, and by the product formula
\begin{equation}\label{eq:product}
0=\int\log\abs{u(\lambda)}\le h_N(u)+\int N(\lambda).
\end{equation}
For example, take the lattice $\Gamma$ with the condition $12\mid x-5y$ in Example~\ref{ex:lattice} and the linear form $u(x,y)=x-5y$ over $\Q$. All values of $u$ on $\Gamma$ are divisible by $12$, and the Euclidean norm of $u$ is $\sqrt{26}$. So $h_N(u)=\log\frac14+\log\frac13+\log\sqrt{26}$. The vector $\lambda=(2,-2)$ satisfies $u(\lambda)=12$, and \eqref{eq:product} says that $0\le\log\frac{\sqrt{26}}{12}+\log\sqrt8$.

If $W$ contains vectors that are as small as in Minkowski's theorem, and $u$ is injective, then \eqref{eq:product} is a lower bound for the number $h_N(u)+\cov(N)/r$. We shall prove such bounds also in cases where there are no small vectors. The number has two simple properties. If $l\in L^1(F)$, then $N+l$ is again an adelic norm, and
\begin{equation}\label{eq:twist}
h_{N+l}(u)+\tfrac1r\cov(N+l)=h_N(u)+\tfrac1r\cov(N).
\end{equation}
If $\abs{N-N'}\le s$ on $W\setminus0$ with $s\in L^1(F)$, then $h_N(u)+\cov(N)/r$ and $h_{N'}(u)+\cov(N')/r$ differ by at most $2\int s$, by Lemma~\ref{lem:cov}(c). For $r=1$ and $W=F\lambda$ we have $N_w^*(u)+\cov_w(N;\lambda)=\log\abs{u(\lambda)}_w$, so
\begin{equation}\label{eq:rankone}
h_N(u)+\cov(N)=0\qquad(r=1).
\end{equation}

\subsection{Finite descriptions}\label{sub:finite}

An adelic norm is an infinite object. In this subsection we approximate it by data that are given by finitely many elements of $F$. The places are divided into finitely many pieces, such that on each piece one fixed basis of $W$ is almost orthogonal, and the pieces are described by inequalities between logarithms of absolute values of elements of $F$. For a basis $\mu=(\mu_1,\dots,\mu_r)$ of $W$, a place $w$ and $\beta_1,\dots,\beta_r\in\R$ let $\std_{\mu,\beta}$ be the norm for which $\mu$ is orthogonal with the values $\beta_l$, that is,
\[
\std_{\mu,\beta}\bigl(\textstyle\sum_lc_l\mu_l\bigr)=\max_l\bigl(\log\abs{c_l}_w+\beta_l\bigr)\quad\text{or}\quad\frac12\log\sum_l\abs{c_l}_w^2e^{2\beta_l}
\]
for non-Archimedean and for Archimedean $w$, respectively. For $\beta=0$ this is $\std_\mu$.

\begin{lemma}\label{lem:common}
Let $w$ be a non-Archimedean place, and let $N,N'$ be two norms on $W$ that have orthogonal bases at $w$. Then there is a basis of $W$ that is orthogonal for both.
\end{lemma}

\begin{proof}
Let $f$ be orthogonal for $N$ and $f'$ for $N'$, and let $f_i=\sum_ja_{ij}f'_j$. Choose $(i,j)$ such that $\log\abs{a_{ij}}+N'(f'_j)-N(f_i)$ is maximal. We replace every other $f_{i'}$ by $f_{i'}-(a_{i'j}/a_{ij})f_i$. Since $\log\abs{a_{i'j}/a_{ij}}+N(f_i)\le N(f_{i'})$, the new basis is again orthogonal for $N$, and its elements other than $f_i$ lie in the span $W_1$ of the $f'_{j'}$ with $j'\ne j$. Moreover $N'(f_i)=\log\abs{a_{ij}}+N'(f'_j)$, so $f'$ stays orthogonal for $N'$ if we replace $f'_j$ by $f_i$. Hence $W=Ff_i\oplus W_1$ is an orthogonal decomposition for both norms, and we continue with $W_1$.
\end{proof}

For two Hermitian norms the same is true over $\C$, by the spectral theorem.

\begin{lemma}\label{lem:simple}
Let $N$ be an adelic norm on $W$, let $e$ be a basis of $W$, and let $\eps>0$. There are finitely many bases $\mu^{(1)},\dots,\mu^{(k)}$ of $W$, functions $\beta^{(i)}_l$ and $\varrho_1,\dots,\varrho_{k-1}$ in $\Lambda(F)$ and a function $\sigma\in L^1(F)$ with $\sigma\ge0$ and $\int\sigma\le\eps$ such that for almost every place $w$ the following holds. Let $i<k$ be the smallest index with $\varrho_i(w)>0$, and $i=k$ if there is none. Then on $W\setminus0$
\begin{equation}\label{eq:simple}
\abs{N_w-\std_{\mu^{(i)},\beta^{(i)}(w)}}\le\sigma(w)\qquad\text{and}\qquad\abs{\std_{e,w}-\std_{\mu^{(i)},w}}\le\sigma(w).
\end{equation}
\end{lemma}

\begin{proof}
For a basis $\mu$ of $W$ let $S_\mu$ be the set of all $w\in\Omega_F$ for which \eqref{eq:simple} holds with $\mu$, with $\beta_l=N_w(\mu_l)$ and with $\eps'g_F$ in place of $\sigma$, where $\eps'>0$. This is an $F$-set, because it is described by countably many conditions. These sets cover $\Omega_F$ up to a null set: at a non-Archimedean place there is a basis that is orthogonal for $N_w$ and for $\std_{e,w}$, by Lemma~\ref{lem:common}, and we can multiply its elements by constants so that their values for $\std_{e,w}$ are $0$; at an Archimedean place we take a basis of $W$ that is close to a basis of $W\otimes\C$ that is orthogonal for $N_w$ and orthonormal for $\std_{e,w}$. Let $b\in L^1(F)$ be as in Definition~\ref{def:norm}(4). Finitely many bases suffice outside of a set on which the integral of $b$ is as small as we wish, and on this set we take the basis $e$. The error there is at most $2b$. Thus the lemma holds with a partition of $\Omega_F$ into $F$-sets $T_1,\dots,T_k$, where $\mu^{(i)}$ belongs to $T_i$, and with functions $\beta^{(i)}_l\in L^1(F)$. We may replace these functions by elements of $\Lambda(F)$ that are close to them in $L^1(F)$.

It remains to approximate the sets $T_i$. Let $T$ be an $F$-set. Let $f_T=g_F$ on $T$ and $f_T=-g_F$ outside $T$. If elements $l_n$ of $\Lambda(F)$ converge to $f_T$ in $L^1(F)$ and almost everywhere, then the indicator functions of $\{l_n>0\}$ converge to that of $T$ almost everywhere. So we can replace the $T_i$ by sets that are given by functions $\varrho_i$ as in the lemma and differ from them by sets on which the integrals of the errors are small.
\end{proof}

We say that the data in the lemma \emph{describe $N$ up to $\sigma$}. They consist of the bases $\mu^{(i)}$, which are almost orthogonal for $N$, of the values $\beta^{(i)}_l$ of $N$ on these bases, and of the functions $\varrho_i$, which decide to which index $i$ a place belongs. We shall use the following consequence of \eqref{eq:simple} and Lemma~\ref{lem:cov}(c): if $w$ and $i$ are as in the lemma, then
\begin{equation}\label{eq:betasum}
\Bigl|\sum_{l=1}^r\beta^{(i)}_l(w)-\cov_w(N;e)\Bigr|\le2r\sigma(w).
\end{equation}
Indeed, by \eqref{eq:cov} the sum of the $\beta_l$ is the difference of $\cov_w(\std_{\mu,\beta};e)$ and $\cov_w(\std_\mu;e)$, and $\cov_w(\std_e;e)=0$.

\section{Approximation and small vectors over existentially closed fields}\label{sec:closed}

We derive the two properties of existentially closed fields that the proof uses. The first one says that we can approximate finitely many elements at the same time, at different places, with radii that are prescribed at every place, as long as the integral of the logarithms of the radii is positive. A similar fact over $\Q$ is that every closed interval of length $12$ contains an integer $z$ for which $z-5$ is divisible by $12$; in $[90,102]$ it is $101$. The conditions prescribe the radii $\frac14$ and $\frac13$ around $5$ at the primes $2$ and $3$, the radius $1$ around $0$ at the other primes, and the radius $6$ around $96$ at the usual absolute value. With the radius $4$ instead of $6$ there is no such integer.

The second property is a form of Siegel's lemma, or of Minkowski's theorem in Example~\ref{ex:lattice}: vector spaces with an adelic norm contain small vectors. For fields without Archimedean absolute values it is called fullness in \cite[slide~16]{BY17}.

Let $M\subset L$ be countable globally valued fields, where $M$ is an existentially closed model of $\GVF_e$ for some $e$. Then $M$ is algebraically closed and contains an element of positive height \cite[Lemma 2.3]{Com}. Moreover, for all $m\ge r\ge1$, every subspace $W\subset M^m$ of dimension $r$ and every $\eps>0$ there is a basis $v_1,\dots,v_r$ of $W$ with
\begin{equation}\label{eq:S}
\sum_{j=1}^rh(v_j)\le h_{\Pl}(W)+\rho\,r\log r+\eps,
\end{equation}
where $h_\Pl(W)$ is the height of the tuple of all $r\times r$ minors of a matrix whose columns form a basis of $W$ \cite[Theorem 1.5]{Com}.

\begin{lemma}[Approximation]\label{lem:approx}
Let $S_1,\dots,S_k$ be disjoint $M$-sets with union $\Omega_M$, let $c_1,\dots,c_k\in M$, and put $c(w)=c_i$ for $w\in S_i$. Let $R\in L^1(M)$ with $\int R>0$. For every $\eps>0$ there is $\varphi\in M$ with
\[
\int_{\Omega_M}\max\bigl(0,\log\abs{\varphi-c(w)}_w-R(w)\bigr)\,d\nu(w)\le\eps .
\]
Given a finite subset of $M$, one can choose $\varphi$ outside this set.
\end{lemma}

\begin{proof}
Since $M$ is existentially closed, it suffices to construct an extension of $M$ that contains such an element. We take the field $M(T)$ of rational functions and let $T$ be, at every place $w$, a generic point of the disk with center $c(w)$ and radius $e^{R(w)}$, or of its boundary if $w$ is Archimedean. We may assume that the $c_i$ are distinct. We define a measure on absolute values of $M(T)$. A non-Archimedean $w\in\Omega_M$ is extended by the Gauss norm with center $c(w)$ and radius $e^{R(w)}$, that is, $\abs{\sum_ja_j(T-c(w))^j}_w=\max_j\abs{a_j}_we^{jR(w)}$. For an Archimedean $w$ we take the embedding $M\to\C$ that induces $w$ and maps a fixed square root of $-1$ to $i$, and send $T$ to a point of the circle with center $c(w)$ and radius $e^{R(w)}$, with the uniform distribution on the circle; almost all points of the circle are transcendental over $M$. This gives a measure $\nu_0$. By the definition of the Gauss norm, and by Jensen's formula on the circles,
\begin{equation}\label{eq:mass}
\begin{aligned}
m_\alpha:=\int\log\abs{T-\alpha}\,d\nu_0&=\int_{\Omega_M}\max\bigl(\log\abs{\alpha-c(w)}_w,R(w)\bigr)\,d\nu(w)\\
&\ge\int R>0
\end{aligned}
\end{equation}
for all $\alpha\in M$.
For every $\alpha\in M$ we add the absolute value $\exp(-\ord_{T-\alpha})$, which is trivial on $M$, with the mass $m_\alpha$. Since $M$ is algebraically closed, every element of $M(T)^\times$ is a product of a constant and of powers of elements $T-\alpha$. So for the new measure all functions $\log\abs f$ with $f\in M(T)^\times$ are integrable with integral $0$. By integration we obtain a global height on $M(T)$, which extends the height of $M$ and has the same value $\hgt(2)$. So $M(T)$ is a model of $\GVF_e$.

Put $R_i=R$ on $S_i$, and $R_i=\max(R,\max_{j\ne i}\log\abs{c_i-c_j}_w)+\chi\log2$ on $\Omega_M\setminus S_i$. At every place in the support of the new measure we have $\log\abs{T-c_i}\le R_i$: on $S_i$ there is equality, on $S_j$ with $j\ne i$ we use the triangle inequality, and at the added places $\abs{T-c_i}\le1$ and $R_i=0$. We approximate $R_i$ in $L^1(M)$ by an element $\frac1n(\log\norm x-\log\norm y)$ of $\Lambda(M)$ with an error of at most $\eps/(3k)$. Then, in $M(T)$,
\[
\tfrac1n\bigl(h((T-c_i)^ny,\,x)-h(x)\bigr)=\int\max\bigl(0,\log\abs{T-c_i}-\tfrac1n(\log\norm x-\log\norm y)\bigr)\le\tfrac\eps{3k} .
\]
We can choose the same $n$ for all $i$, but the tuples $x,y$ depend on $i$. The conditions that the number on the left is less than $\eps/(2k)$ for $i=1,\dots,k$, together with finitely many inequations for $T$, form a finite system of conditions over $M$. Since $M$ is existentially closed, the system has a solution $\varphi$ in $M$. Then the integral of $\max(0,\log\abs{\varphi-c_i}-R_i)$ is at most $\eps/k$, and $R_i=R$ on $S_i$.
\end{proof}

\begin{corollary}\label{cor:tuple}
Let $b\in L^1(M)$ with $\int b\ge0$, and let $\eps>0$. There is a nonzero tuple $x$ of elements of $M$ with $\int\abs{\log\norm x-b}\le\eps$.
\end{corollary}

\begin{proof}
Let $c_0\in M$ be an element of positive height, and put $g=\log\max(1,\abs{c_0})$, so $\int g=\hgt(c_0)$. The function $b_0=b-(\int b/\int g)g$ has integral $0$. Let $\eta>0$. Lemma~\ref{lem:approx} with $k=1$, $c_1=0$ and $R=b_0+\eta g$ gives $\varphi\in M^\times$ such that the positive part of $\log\abs\varphi-R$ has integral at most $\eta$. Since the integral of $\log\abs\varphi-R$ is $-\eta\int g$, we get $\int\abs{\log\abs\varphi-b_0}\le2\eta+2\eta\int g$. Finally let $q\ge0$ be a rational number close to $\int b/\int g$, and let $c_1\in M$ be a value of $c_0^q$. Then $qg=\log\max(1,\abs{c_1})$, and the tuple $x=(\varphi,\varphi c_1)$ satisfies $\log\norm x=\log\abs\varphi+qg$.
\end{proof}

\begin{proposition}[Small vectors]\label{prop:small}
Let $N$ be an adelic norm on a vector space $W$ over $M$ of dimension $r$.
\begin{enumerate}[label=(\alph*)]
\item For every $\eps>0$ there is $\lambda\in W\setminus0$ with $\int N(\lambda)\le\frac1r\cov(N)+\frac32\rho\log r+\eps$.
\item If $u\colon W\to L$ is an injective $M$-linear map, then $h_N(u)+\frac1r\cov(N)\ge-\frac32\rho\log r$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\eta>0$, and let the bases $\mu^{(i)}$ and the functions $\beta^{(i)}_l$ and $\varrho_i$ describe $N$ up to $\sigma$ as in Lemma~\ref{lem:simple}, with $\int\sigma\le\eta$. Let $T_i$ be the set of the places that belong to the index $i$, and let $Y^{(i)}_l$ be the elements of the dual basis of $\mu^{(i)}$. We put $b_{il}=\beta^{(i)}_l$ on $T_i$ and $b_{il}=\beta^{(i)}_l-c$ outside $T_i$, where $c\in L^1(M)$ is chosen so large that $\log\abs{Y^{(i)}_l(\lambda)}+\beta^{(i)}_l-c\le N(\lambda)$ for all $i,l$ and $\lambda\ne0$. Then for all $\lambda\ne0$
\begin{equation}\label{eq:rows}
\begin{aligned}
\max_{i,l}\bigl(\log\abs{Y^{(i)}_l(\lambda)}+b_{il}\bigr)-\sigma&\le N(\lambda)\\
&\le\max_{i,l}\bigl(\log\abs{Y^{(i)}_l(\lambda)}+b_{il}\bigr)+\sigma+\tfrac12\chi\log r .
\end{aligned}
\end{equation}
Since $\int(N+l)(\lambda)-\frac1r\cov(N+l)$ does not depend on $l\in L^1(M)$, we may add such a function $l$ to $N$ and to all $b_{il}$. So we may assume that $\int b_{il}\ge0$ for all $i,l$. By Corollary~\ref{cor:tuple} there are nonzero tuples $x_{il}$ over $M$ such that the integral of $\sigma'=\sum_{i,l}\bigl|\log\norm{x_{il}}-b_{il}\bigr|$ is at most $\eta$. Consider the injective linear map $\iota\colon W\to M^m$ that sends $\lambda$ to the concatenation of the tuples $Y_l^{(i)}(\lambda)x_{il}$. Then
\begin{equation}\label{eq:iota}
N(\lambda)\le\log\norm{\iota(\lambda)}+\sigma+\sigma'+\tfrac12\chi\log r.
\end{equation}
By \eqref{eq:S} the space $\iota(W)$ has a basis whose heights have a sum of at most $h_\Pl(\iota(W))+\rho r\log r+\eta$. So there is $\lambda\ne0$ with $h(\iota(\lambda))\le\frac1rh_\Pl(\iota(W))+\rho\log r+\frac\eta r$. Let $e$ be a basis of $W$. An $r\times r$ minor of the matrix with the columns $\iota(e_j)$ is a determinant $\det(X_i(e_j))$ of linear forms $X_i=yY^{(i')}_l$, where $y$ is an entry of $x_{i'l}$. By \eqref{eq:rows} we have $N^*(X_i)\le\sigma+\sigma'$. So by Lemma~\ref{lem:cov}(b) the logarithm of the absolute value of the minor is at most $\cov_w(N;e)+r(\sigma+\sigma')$. Hence $h_\Pl(\iota(W))\le\cov(N)+2r\eta$. We insert this and integrate \eqref{eq:iota}. The result is $\int N(\lambda)\le\frac1r\cov(N)+\frac32\rho\log r+5\eta$.

(b) If $\lambda$ is as in (a), then $u(\lambda)\ne0$, and \eqref{eq:product} gives $h_N(u)\ge-\int N(\lambda)\ge-\frac1r\cov(N)-\frac32\rho\log r-\eps$ for every $\eps>0$.
\end{proof}

\section{An indiscernible sequence}\label{sec:sequence}

We now start the proof of Theorem~\ref{thm:main}. We assume that a formula is not stable and construct an indiscernible sequence in which every set of indices has its own elementary submodel. Then we show that these submodels are as independent from each other as possible, first in the sense of linear algebra, and then for the absolute values. All arguments of this section use the same idea: finitely many indices can be moved into an outer part of the sequence without changing any height (Lemma~\ref{lem:moving}).

\subsection{The construction}\label{sub:construction}

Fix $e\ge0$. In this paper a \emph{model} is a model of $T^*_e$, that is, an existentially closed model of $\GVF_e$ (Section~\ref{sub:definitions}).

\begin{proposition}\label{prop:EM}
Suppose that the formula $\varphi(x,y)$ is not stable, that is, there are $R,\delta>0$ such that for every $n$ some model contains tuples $x_1,\dots,x_n$, $y_1,\dots,y_n$ of height at most $R$ and there is $\gamma\in\R$ with $\varphi(x_i,y_j)\le\gamma$ for $i<j$ and $\varphi(x_i,y_j)\ge\gamma+\delta$ for $i>j$. Then there are a countable model $L$, tuples $a_i,b_i$ in $L$ for $i\in\Q$, a number $\gamma\in\R$, and elementary submodels $L_I$ of $L$ for all $I\subset\Q$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item If $i\in I$, then $a_i,b_i\in L_I$. If $I\subset I'$, then $L_I\subset L_{I'}$. Every $L_I$ is the union of the $L_{I'}$ for the finite subsets $I'$ of $I$.
\item Every order-preserving bijection $\sigma\colon I\to I'$ between subsets of $\Q$ induces an isomorphism $\sigma_*\colon L_I\to L_{I'}$ of globally valued fields with $\sigma_*(a_i)=a_{\sigma(i)}$ and $\sigma_*(b_i)=b_{\sigma(i)}$ for $i\in I$. The restriction of $\sigma_*$ to $L_J$ for $J\subset I$ is $(\sigma|_J)_*$.
\item $\varphi(a_i,b_j)\le\gamma$ for $i<j$, and $\varphi(a_i,b_j)\ge\gamma+\delta$ for $i>j$.
\end{enumerate}
\end{proposition}

\begin{proof}
This is the construction of Ehrenfeucht and Mostowski, with approximate Skolem functions. The language is countable. So there is a countable set $\Phi$ of formulas that contains $\varphi$ and is closed under subformulas, such that on tuples of bounded height every formula is a uniform limit of formulas in $\Phi$: use polynomials with rational coefficients as connectives, and rational piecewise linear cutoff functions in the quantifiers. In every model we choose functions as follows. Let $\inf_xf(\hgt(x))\psi(x,y)$ be a formula in $\Phi$ and $n\ge1$. If its value at $y$ is negative, then $s_n(y)$ is a tuple such that $f(\hgt(s_n(y)))\psi(s_n(y),y)$ is smaller than the value plus $\frac1n$, and negative; otherwise $s_n(y)=0$. The support of $f$ is bounded, so the height of $s_n(y)$ is bounded by a constant. We do the same for suprema. We add the functions $-x$ and $x^{-1}$, with $0^{-1}=0$. Let $\mathcal T$ be the set of all terms built from the ring operations and these functions. On tuples of bounded height every term and every formula of $\Phi$ is bounded, uniformly in all models, and the numbers $\gamma$ belonging to patterns of length at least $2$ are bounded.

By Ramsey's theorem we can thin out long patterns so that, up to a given $\eps>0$, finitely many given expressions $\psi(t_1,\dots,t_m)$, with $\psi\in\Phi$ or an equation or a height and with $t_1,\dots,t_m\in\mathcal T$, have at increasing tuples of indices values that depend only on the expression. Now let the finite set of expressions grow, let $\eps$ tend to $0$, and index the patterns by finite subsets of $\Q$. In an ultraproduct of the models, formed with families of bounded height as in \cite[Construction 11.9]{BDHS}, we obtain tuples $a_i,b_i$ for $i\in\Q$ and a number $\gamma$ with (c). The added functions are defined in the ultraproduct as well, because equality in the ultraproduct means equality of almost all components, and because the functions preserve bounded height. By the theorem of Łoś \cite[Theorem 11.10]{BDHS} the ultraproduct is a model, the values of the $s_n$ are still approximate witnesses, and the value of an expression $\psi(t_1,\dots,t_m)$ at an increasing tuple of indices depends only on the expression.

Let $L_I$ be the set of all values of terms in $\mathcal T$ at the tuples $a_i,b_i$ with $i\in I$. This is a subfield. By induction on formulas in $\Phi$, their values in $L_I$ and in the ultraproduct agree: for a quantifier use the functions $s_n$. (If an infimum or supremum is $0$, use an element of $L_I$ whose height lies outside the support of $f$. There is one: we may assume that $\Phi$ contains a formula $\sup_xg(\hgt(x))$ with a function $g\ge0$, not $0$, whose support is contained in $(0,\infty)$. The functions $s_n$ for this formula give elements of positive height, and the powers of such an element have arbitrarily large heights.) By uniform approximation this holds for all formulas, so $L_I$ is an elementary submodel. We put $L=L_\Q$. The map $\sigma_*$ sends the value of a term at certain indices to its value at the images of the indices. This is well defined and preserves heights, since equations and heights are among the expressions.
\end{proof}

We fix $L$, $a_i,b_i$ and $L_I$ as in the proposition, and a measure $\nu$ as in Fact~\ref{fact:repr} for the countable field $L$. Put
\[
K_J=L_{(\Q\setminus[-1,1])\cup J}\quad\text{for finite }J\subset\Q\cap[-1,1],\qquad K=K_\emptyset,\qquad A=K_{\{0\}}.
\]
The numbers in $\Q\cap[-1,1]$ are called \emph{inner} indices, the other ones \emph{outer} indices. So the field $K$ belongs to all outer indices, and a field $K_J$ has finitely many inner indices in addition:
\[
\underbrace{\ \cdots\cdots\cdots\ }_{\text{outer indices}}\quad\Bigl[\;\underset{\textstyle K_{\{-1\}}}{-1}\quad\cdots\quad\underset{\textstyle A=K_{\{0\}}}{0}\quad\cdots\quad\underset{\textstyle K_{\{1\}}}{1}\;\Bigr]\quad\underbrace{\ \cdots\cdots\cdots\ }_{\text{outer indices}}
\]
\emph{From now on $J,J',J'',H,J_1,J_2,\dots$ denote finite sets of inner indices.} We say that $J'$ lies \emph{on one side} of $J''$ if every element of $J'$ is smaller than every element of $J''$, or every element of $J'$ is larger than every element of $J''$. All fields $K_J$ are countable models. In particular they are algebraically closed and existentially closed, and the results of Section~\ref{sec:closed} apply to them. An order-preserving bijection $\sigma\colon J\to J'$ induces an isomorphism $K_J\to K_{J'}$ that preserves heights, and this isomorphism is the identity on $K_H$ if $\sigma$ fixes the elements of $H\subset J$; we call it a \emph{transport}. Our final aim is to show that $K_{\{0,1\}}$ and $K_{\{-1,0\}}$ can be amalgamated in such a way that $b_1$ is identified with $b_{-1}$. This contradicts (c).

The elements of a finite set $J'$ at one side of $J''$ can be moved to the outside. Then the elements of $K_{J'}$ move into $K$, those of $K_{J''}$ stay, and all heights are preserved.

\begin{lemma}[Moving indices]\label{lem:moving}
Let $J'$ lie on one side of $J''$, and let $C\subset K_{J'\cup J''}$ be finite. There is an isomorphism $\theta$ of globally valued fields from a subfield of $L$ that contains $C$ into $L$ that is the identity on $C\cap K_{J''}$ and maps $C\cap K_{J'\cup H}$ into $K_H$ for every $H\subset J''$. We call $\theta$ a \emph{shift} of $J'$ for $C$.
\end{lemma}

\begin{proof}
Choose a finite set $I\subset\Q$ of indices whose inner elements are those of $J'\cup J''$ such that for every $H\subset J'\cup J''$ the elements of $C\cap K_H$ belong to $L_{I\setminus((J'\cup J'')\setminus H)}$. There is an order-preserving injection $\sigma\colon I\to\Q$ that fixes $J''$ and all outer indices in $I$ and maps $J'$ to outer indices: if $J'$ lies to the right of $J''$, choose the images of $J'$ greater than $1$ and smaller than all outer indices $>1$ in $I$; the other case is symmetric. Then $\theta=\sigma_*$ has the required properties, by Proposition~\ref{prop:EM}(b).
\end{proof}

\subsection{Linear independence}\label{sub:independence}

If $F_1,F_2$ are subfields of $L$, then $F_1F_2$ denotes the subfield that they generate.

\begin{lemma}\label{lem:disjoint}
Let $J',J'',H$ be pairwise disjoint such that $J'$ lies on one side of $J''\cup H$. Then $K_{J'\cup H}$ and $K_{J''\cup H}$ are linearly disjoint over $K_H$.
\end{lemma}

\begin{proof}
Let $\sum_ld_lz_l=0$ with $d_l\in K_{J'\cup H}$, not all zero, and $z_l\in K_{J''\cup H}$. A shift $\theta$ of $J'$ (with respect to $J''\cup H$) for the set of all $d_l,z_l$ gives $\sum_l\theta(d_l)z_l=0$ with $\theta(d_l)\in K_H$, not all zero. So the $z_l$ are linearly dependent over $K_H$.
\end{proof}

For the next lemma let $0<J_1<\dots<J_n$, that is, $0$ is smaller than all elements of $J_1$, and all elements of $J_j$ are smaller than all elements of $J_{j+1}$; or let the same hold for the reversed order. We write $K_{0J}$ for $K_{\{0\}\cup J}$.

\begin{lemma}[Tensor independence]\label{lem:tensor}
Put $J=J_1\cup\dots\cup J_n$. For every $j$ let $z_{j1},\dots,z_{jr_j}\in K_{0J_j}$ be linearly independent over $AK_{J_j}$.
\begin{enumerate}[label=(\alph*)]
\item The elements $z_{11},\dots,z_{1r_1}$ are linearly independent over the compositum $K_{0,J_2\cup\dots\cup J_n}K_J$.
\item The products $z_{1k_1}\cdots z_{nk_n}$ with $1\le k_j\le r_j$ are linearly independent over $AK_J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose that there is a nontrivial relation. We may multiply it by a common denominator, so that its coefficients are sums of products of elements of $K_{0,J_2\cup\dots\cup J_n}$ and of $K_J$. A shift of $J_2\cup\dots\cup J_n$ away from $0$ and $J_1$ maps these elements into $A$ and into $K_{J_1}$, and it fixes the $z_{1k}$. It gives a nontrivial relation over $AK_{J_1}$, a contradiction.

(b) We use induction on $n$. Consider a linear relation between the products with coefficients in $AK_J$. We order it by the elements $z_{1k}$. The coefficient of $z_{1k}$ lies in $K_{0,J_2\cup\dots\cup J_n}K_J$ and vanishes by (a). So for every $k$ we have a linear relation between the products $z_{2k_2}\cdots z_{nk_n}$ with coefficients in $AK_J$. Put $H=J_2\cup\dots\cup J_n$. By induction these products are linearly independent over $AK_H$. By Lemma~\ref{lem:disjoint}, applied to $\{0\}$, $J_1$ and $H$, the fields $K_{0H}$ and $K_J$ are linearly disjoint over $K_H$. So $K_{0H}$ and $AK_J$ are linearly disjoint over $AK_H$ (in general, if $E$ and $F$ are linearly disjoint over $k$ and $k\subset E'\subset E$, then $E$ and $E'F$ are linearly disjoint over $E'$), and the products, which lie in $K_{0H}$, are linearly independent over $AK_J$. Hence all coefficients are zero.
\end{proof}

\subsection{Approximation by a shift}\label{sub:shift}

The next lemma is the analytic counterpart of these statements. For almost every place the absolute values themselves are approximated when indices are moved to the outside. The reason is that we can move the indices to many positions. If the places without an approximation had positive measure, then we would obtain arbitrarily many disjoint sets of places with this measure inside a set of finite measure.

\begin{lemma}\label{lem:shift}
Let $J'$ lie on one side of $J''$. For almost every place $w$ that is nontrivial on $K_{J''}$ the following holds: for every finite set $C\subset K_{J'\cup J''}$ and every $\eps>0$ there is a shift $\theta$ of $J'$ for $C$ such that $\bigl|\log\abs{\theta(c)}_w-\log\abs c_w\bigr|\le\eps$ for all $c\in C\setminus\{0\}$.
\end{lemma}

\begin{proof}
Let $J'$ lie to the right of $J''$; the other case is symmetric. Fix $C=\{c_1,\dots,c_k\}$ without $0$, an element $b\in K_{J''}^\times$ and rational numbers $q_i<q_i'$. Let $\mathcal E$ be the set of all $w$ with $q_i\bigl|\log\abs b_w\bigr|<\log\abs{c_i}_w<q_i'\bigl|\log\abs b_w\bigr|$ for all $i$. We show that for almost every $w\in\mathcal E$ there is a shift $\theta$ of $J'$ for $C$ such that $w$ satisfies the same inequalities for the $\theta(c_i)$. This suffices, because there are only countably many choices of $C,b,q_i,q_i'$.

Let $I$ be a finite set of indices as in the definition of a shift for $C\cup\{b\}$, and let $n\ge1$. Choose sets of outer indices $J'_1<J'_2<\dots<J'_n$ of the same size as $J'$ between $1$ and the outer indices $>1$ in $I$, and put $J'_0=J'$. Let $\theta_j$ be the isomorphism that is induced by the order-preserving map which sends $J'$ to $J'_j$ and fixes the other elements of $I$. For $j\ge1$ it is a shift. Let $\mathcal E_j$ be defined as $\mathcal E$ with $\theta_j(c_i)$ in place of $c_i$; so $\mathcal E_0=\mathcal E$, and $\theta_j(b)=b$. The sets
\[
\mathcal D_j=\mathcal E_j\setminus(\mathcal E_{j+1}\cup\dots\cup\mathcal E_n)\qquad(0\le j\le n)
\]
are disjoint. By Proposition~\ref{prop:EM}(b) and Lemma~\ref{lem:functions}(c) the measure of $\mathcal D_j$ with respect to $\bigl|\log\abs b\bigr|\nu$ is equal to that of $\mathcal E_0\setminus(\mathcal E_1\cup\dots\cup\mathcal E_{n-j})$, so it is at least that of $\mathcal D_0$. Hence the measure of $\mathcal D_0$ is at most $2\hgt(b)/(n+1)$. The set of those $w\in\mathcal E$ for which there is no shift as required is contained in $\mathcal D_0$. This holds for every $n$, so it is a null set.
\end{proof}

\subsection{Restrictions of places}\label{sub:restrictions}

Now we compare a place of the compositum of two submodels with its restrictions to the submodels. By Lemma~\ref{lem:shift} we can replace elements of one of them by elements of $K$, and almost nothing changes.

\begin{lemma}\label{lem:places}
Let $J'$ lie on one side of $J''$. For almost every place $w$ the following holds.
\begin{enumerate}[label=(\alph*)]
\item Let $w$ be trivial on $K$ and nontrivial on $K_{J''}$. Then $w$ is trivial on $K_{J'}$, and
\[
\bigl|\textstyle\sum_lb_la_l\bigr|_w=\max_l\abs{b_l}_w
\]
for all $b_l\in K_{J''}$ and all $a_l\in K_{J'}$ that are linearly independent over $K$.
\item Let $K\subset E\subset A$ be a field and let $0<J_1<J_2$ or $0>J_1>J_2$. If $w$ is trivial on $E$, then $w$ is trivial on $EK_{J_1}$ or on $EK_{J_2}$.
\item Let $w$ be non-Archimedean and nontrivial on $K$. Then for $a_l\in K_{J'}$ and $b_l\in K_{J''}$
\[
\bigl|\textstyle\sum_la_lb_l\bigr|_w=\inf\max_k\abs{a'_k}_w\abs{b'_k}_w,
\]
where the infimum is over all representations $\sum_la_l\otimes b_l=\sum_ka'_k\otimes b'_k$ in $K_{J'}\otimes_KK_{J''}$.
\end{enumerate}
\end{lemma}

\begin{proof}
It suffices to consider places for which Lemma~\ref{lem:shift} holds for all pairs of finite sets of inner indices.

(a) If $0\ne a\in K_{J'}$, then $\abs a_w$ is a limit of numbers $\abs{\theta(a)}_w$ with $\theta(a)\in K^\times$. So $\abs a_w=1$. In particular $w$ is non-Archimedean. For the second statement we may assume $\max_l\abs{b_l}_w=1$. Suppose that $\abs{\sum_lb_la_l}_w<1$. Let $\bar b_l$ be the images of the $b_l$ in the residue field of $K_{J''}$, and write $\bar b_l=\sum_s\kappa_{ls}\bar e_s$ with $\kappa_{ls}\in K$ and elements $\bar e_s$ of the residue field that are linearly independent over $K$. Not all $\kappa_{ls}$ are zero, so $\sum_l\kappa_{ls}a_l\ne0$ for some $s$. By Lemma~\ref{lem:shift} there is a shift $\theta$ of $J'$, for a set that contains the $a_l,b_l,\kappa_{ls}$ and the sum $\sum_lb_la_l$, with $\abs{\sum_lb_l\theta(a_l)}_w<1$. The elements $\theta(a_l)$ belong to $K$, and $\theta$ fixes the $b_l$ and the $\kappa_{ls}$. Reduction gives $\sum_s\bar e_s\sum_l\kappa_{ls}\theta(a_l)=0$, so $\theta(\sum_l\kappa_{ls}a_l)=\sum_l\kappa_{ls}\theta(a_l)=0$ for all $s$. This contradicts the injectivity of $\theta$.

(b) Suppose that $w$ is nontrivial on $EK_{J_1}$. We apply Lemma~\ref{lem:shift} to $J''=\{0\}\cup J_1$ and $J'=J_2$. Every nonzero $c\in EK_{J_2}$ is a quotient of sums of products of elements of $E$ and $K_{J_2}$. So there are shifts $\theta$ of $J_2$ with $\theta(c)\in E^\times$ for which $\abs{\theta(c)}_w=1$ is arbitrarily close to $\abs c_w$. Hence $\abs c_w=1$.

(c) The left side is at most the right side, by the ultrametric inequality. Let $a_1,\dots,a_n\in K_{J'}$ and $b_1,\dots,b_n\in K_{J''}$ with $y=\sum_la_lb_l\ne0$, and let $\eps>0$. In the completion of $L$ the $a_l$ span a finite-dimensional vector space over the completion of $K$. It has a basis $e_1,\dots,e_m$ in the $K$-span of the $a_l$ such that $\max_s\abs{e_s}_w\abs{t_s}_w\le(1+\eps)\abs{\sum_se_st_s}_w$ for all $t_s\in K$: choose the $e_s$ one after the other, such that the distance of $e_{s+1}$ to the span of $e_1,\dots,e_s$ is almost $\abs{e_{s+1}}_w$. By Lemma~\ref{lem:shift} for the pair $J''$, $J'$ (the indices in $J''$ are moved, those of $J'$ stay), the same inequality holds for all $t_s\in K_{J''}$: a violation could be moved to $K$. Since $K$ is dense in its completion, we can write $a_l=\sum_st_{ls}e_s+d_l$ with $t_{ls}\in K$ and $\abs{d_lb_l}_w<\abs y_w$ for all $l$. Then $\sum_la_l\otimes b_l=\sum_se_s\otimes(\sum_lt_{ls}b_l)+\sum_ld_l\otimes b_l$, and $\abs{\sum_se_s\sum_lt_{ls}b_l}_w=\abs y_w$. So all terms of this representation have a product of absolute values of at most $(1+\eps)\abs y_w$. If $y=0$, then $\sum_la_l\otimes b_l=0$ by Lemma~\ref{lem:disjoint}.
\end{proof}

At an Archimedean place $w$ the absolute value on $K_{J'}K_{J''}$ is determined by the restrictions to $K_{J'}$ and $K_{J''}$, too: the restriction to $K_J$ determines an embedding $K_J\to\C$ up to complex conjugation, and the conjugation is fixed by the image of $\sqrt{-1}\in K$.

So if $J'$ lies on one side of $J''$, then there are three kinds of places on the compositum of the two factors $K_{J'}$ and $K_{J''}$. In the rest of the proof we often treat them one after the other.

\medskip
\begin{center}
\begin{tabular}{lll}
Kind of place & Absolute value on $K_{J'}K_{J''}$ & Proof \\
\hline
nontrivial on $K$ & given by its two restrictions & \ref{lem:places}(c) \\
trivial on exactly one factor & a Gauss norm over the other factor & \ref{lem:places}(a) \\
trivial on both factors & trivial, or an order of vanishing & \ref{prop:codim} \\
\hline
\end{tabular}
\end{center}
\medskip

In the third row we have to replace one of the factors by a subfield that is finitely generated over $K$.

\section{Places that are trivial on both factors}\label{sec:mixed}

Let $B=K_J$ with $J$ on one side of $0$, and let $K\subset E\subset A$ be a field that is finitely generated over $K$. In Lemma~\ref{lem:places} we have described the places that are nontrivial on $E$ or on $B$. This section treats the third kind: the places $w$ that are trivial on $E$ and on $B$. They can still be nontrivial on the compositum $EB$. For example, let $x\in E$ be transcendental over $K$, and let $p$ be a polynomial over $B$. Then $w$ can be the order of vanishing at a zero of $p$, and $\abs{p(x)}_w<1$, although $x$ and the coefficients of $p$ have absolute value at most $1$. We show that the places of this kind always belong to hypersurfaces (Proposition~\ref{prop:codim}), and derive two consequences for curves (Lemmas~\ref{lem:gauss} and~\ref{lem:divisible}).

By Lemma~\ref{lem:disjoint} the ring $E\otimes_KB$ is a subring of $L$. Since $K$ is algebraically closed, it is a localization of the coordinate ring of a smooth affine variety over $B$; so it is a regular Noetherian domain. A place that is trivial on $E$ and $B$ has values at most $1$ on this ring, and determines the prime ideal
\[
\mathfrak p_w=\{f\in E\otimes_KB:\abs f_w<1\}.
\]
A priori it can be any prime ideal. The first result says that it is almost surely given by a subvariety of codimension at most one. The \emph{codimension} of a prime ideal $\mathfrak p$ of a ring $R$ is the dimension of $R_{\mathfrak p}$. It is often called the height of $\mathfrak p$, but in this paper the word height is used only for the heights of Section~\ref{sub:definitions}.

\begin{proposition}\label{prop:codim}
For almost every place $w$ that is trivial on $E$ and on $B$, the codimension of $\mathfrak p_w$ is at most one. So either $w$ is trivial on $EB$, or on $EB$ it is a power of the absolute value of the discrete valuation ring $(E\otimes_KB)_{\mathfrak p_w}$.
\end{proposition}

The idea is the following. Suppose that $E$ is a rational function field $K(x)$ and that two coprime polynomials $p,p'$ over $B$ are small at $x$ on a set of places of positive measure. We take copies $p_j,p'_j$ of these polynomials over independent copies $B_1,\dots,B_n$ of $B$. They are small at $x$ on $n$ disjoint sets of places of the same measure. Now a polynomial of low degree can vanish on many sets of codimension two. For instance, any $100$ points of the plane lie on a curve of degree at most $13$, because the polynomials of degree at most $13$ in two variables have $105$ coefficients; in general the degree has to grow only like $\sqrt n$ for $n$ points. So by Siegel's lemma there is a polynomial $P\ne0$ that vanishes on the common zeros of $p_j$ and $p_j'$ for all $j\le n$, and whose height grows more slowly than $n$. But $P(x)$ is small on all $n$ sets of places. For large $n$ this contradicts the product formula. (The use of polynomials of low degree that vanish on many sets of codimension two is in \cite[p.~26]{Hr18}.) For Siegel's lemma we need common zeros of bounded height.

\begin{lemma}\label{lem:boundedpoints}
Let $Z$ be a closed subvariety of an affine space over $B$. There is $H$ such that the points $z\in Z(B)$ with $h(1,z)\le H$ are Zariski dense in $Z$.
\end{lemma}

\begin{proof}
We may assume that $Z$ is irreducible, of dimension $d$. Noether normalization gives a finite surjective morphism $\pi\colon Z\to\mathbf A^d$ over $B$, given by linear forms in the coordinates. The points of $\mathbf A^d$ whose coordinates are roots of unity (in positive characteristic, algebraic over the prime field) are Zariski dense, and their coordinates have height $0$. Let $z\in Z(B)$ be a point over such a point. Each coordinate of $z$ is a zero of a monic polynomial whose coefficients are fixed polynomials over $B$ in the coordinates of $\pi(z)$. So its height is bounded. The Zariski closure of all these points $z$ is mapped onto $\mathbf A^d$, so it has dimension $d$ and is equal to $Z$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:codim}}]
If $\mathfrak p_w$ has codimension one, then $(E\otimes_KB)_{\mathfrak p_w}$ is a discrete valuation ring that is contained in the valuation ring of $w$ on $EB$. Discrete valuation rings are maximal subrings of their fraction fields, so the second statement follows from the first. Let $x=(x_1,\dots,x_q)$ be a transcendence basis of $E$ over $K$.

\emph{Step 1. Let $p,p'\in B[X]$, $X=(X_1,\dots,X_q)$, be coprime polynomials. The set $S$ of all places that are trivial on $E$ and $B$ and satisfy $\abs{p(x)}_w<1$ and $\abs{p'(x)}_w<1$ is a null set.} We may assume $q\ge1$. Let $J$ lie to the right of $0$.

\emph{The copies.} For $n\ge1$ choose inner indices $0<J_1<\dots<J_n$ with transports $\theta_j\colon K_{0J}\to K_{0J_j}$ over $A$. Put $B_j=\theta_j(B)$, $p_j=\theta_j(p)$, $p_j'=\theta_j(p')$, let $S_j$ be the set that belongs to these data, and put $M=K_{J_1\cup\dots\cup J_n}$. The number
\[
m=\int_{S_j}\min\bigl(-\log\abs{p_j(x)}_w,-\log\abs{p'_j(x)}_w\bigr)\,d\nu(w)
\]
does not depend on $j$ and $n$, by Lemma~\ref{lem:functions}(c). We show $nm=o(n)$ as $n\to\infty$. Then $m=0$, and $S$ is a null set.

By Lemma~\ref{lem:places}(b) the sets $S_j$ are disjoint up to null sets. Moreover, almost every $w\in S_j$ is trivial on $M$. Otherwise $w$ is nontrivial on $M$ and trivial on $K$, and Lemma~\ref{lem:places}(a), applied to the monomials in $x$, says that $\abs{p_j(x)}_w$ is the maximum of the absolute values of the coefficients of $p_j$. This number is $1$, because $w$ is trivial on $B_j$.

\emph{A polynomial that vanishes on all common zeros.} Let $\mathfrak r\subset B[X]$ be the radical of $(p,p')$, let $s$ be a number with $\mathfrak r^s\subset(p,p')$, and let $Z$ be the set of zeros of $\mathfrak r$ in $\mathbf A^q$. Since $p,p'$ are coprime, $\dim Z\le q-2$, or $Z=\emptyset$. Let $Z_j$ and $\mathfrak r_j$ be the transported data. For $D\ge1$ let $\mathcal P$ be the space of all polynomials in $M[X]$ of degree at most $D$, with the norm $\std$ for the basis of the monomials, and let $\mathcal P'$ be the subspace of all $P$ that vanish on $Z_1,\dots,Z_n$. If $P\in\mathcal P$ vanishes at a Zariski dense set of points in $Z_j(B_j)$, then we write $P$ as a sum of polynomials over $B_j$ with coefficients in $M$ that are linearly independent over $B_j$, and see that $P\in\mathfrak r_jM[X]$. Hence, by Lemma~\ref{lem:boundedpoints}, $\mathcal P'$ is the intersection of the kernels of the evaluations $\mathrm{ev}_z\colon P\mapsto P(z)$ for the points $z\in Z_j(B_j)$, $j\le n$, with $h(1,z)\le H$, where $H$ does not depend on $j$. For each $j$ these linear forms span a space of dimension at most $c(D+1)^{q-2}$, with a constant $c$ that depends only on $Z$ (for $q=1$ there are none). We choose $k\le nc(D+1)^{q-2}$ of them that form a basis of the space spanned by all of them. Since the coordinates of $\mathrm{ev}_z$ are the monomials in $z$, we have $\int\std^*(\mathrm{ev}_z)\le DH+\rho\log\dim\mathcal P$. So Lemma~\ref{lem:cov}(e) gives
\[
\cov(\std|_{\mathcal P'})\le nc(D+1)^{q-2}\bigl(DH+\rho\log\dim\mathcal P\bigr).
\]
Now let $D$ be the smallest integer with $D\ge n^{2/3}$. For large $n$ we have $k\le\frac12\dim\mathcal P$, because $\dim\mathcal P=\binom{D+q}q\ge D^q/q!$ and $nD^{q-2}/D^q\le n^{-1/3}$. By Proposition~\ref{prop:small} there is $P\in\mathcal P'\setminus0$ with
\begin{align*}
\int\std(P)&\le\frac{nc(D+1)^{q-2}(DH+\rho\log\dim\mathcal P)}{\frac12\dim\mathcal P}+\frac32\rho\log\dim\mathcal P+1\\
&=O\Bigl(\frac nD+\log D\Bigr)=o(n).
\end{align*}
\emph{The product formula for $P(x)$.} By Lemma~\ref{lem:disjoint}, $A$ and $M$ are linearly disjoint over $K$, so $x$ is algebraically independent over $M$ and $P(x)\ne0$. We multiply $P$ by a constant so that one of its coefficients is $1$. Then $\std_w(P)\ge0$ for all $w$, and we get
\[
\int\log\max(1,\abs{P(x)})\le\int\std(P)+D\,h(1,x)+\rho\log\dim\mathcal P=o(n).
\]
By the product formula the integral of $\max(0,-\log\abs{P(x)})$ has the same value. On the other hand $P\in\mathfrak r_jM[X]$, so $P^s\in(p_j,p'_j)M[X]$. At almost every $w\in S_j$ all elements of $M$ and all $x_i$ have absolute value at most $1$, hence $\abs{P(x)}^s_w\le\max(\abs{p_j(x)}_w,\abs{p'_j(x)}_w)$. So the integral of $-\log\abs{P(x)}$ over $S_j$ is at least $m/s$, and $nm/s=o(n)$.

\emph{Step 2. Conclusion.} The ring $R=K(x)\otimes_KB$ is a localization of $B[x]$, so it is a unique factorization domain. Every prime ideal of $R$ of codimension at least two contains a prime element and a second element that is not divisible by it. So it contains two coprime polynomials $p(x),p'(x)$ with $p,p'\in B[X]$. There are countably many pairs $(p,p')$. By Step 1 the codimension of $\mathfrak p_w\cap R$ is at most one for almost every $w$. The domain $E\otimes_KB$ is finite over the normal domain $R$, so going down holds, and $\mathfrak p_w$ and $\mathfrak p_w\cap R$ have the same codimension.
\end{proof}

Next we study a curve over a subfield. This prepares the induction in Section~\ref{sec:estimate}, where the transcendence degree of $E$ is reduced by one. Let $K\subset E_0\subset E$ be such that $E$ is a regular extension of $E_0$ of transcendence degree one. \emph{Regular} means that $E\otimes_{E_0}F'$ is a domain for every field $F'\supset E_0$. Put $F=E_0B$. The ring $E\otimes_{E_0}F$ is a localization of $E\otimes_KB$, so it is a subring of $L$ with fraction field $EB$. The next lemma determines the places that are trivial on $E$ and nontrivial on $F$ by their restrictions to $F$.

\begin{lemma}[Gauss property]\label{lem:gauss}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Almost every place that is nontrivial on $E$ and trivial on $E_0$ is trivial on $F$. So up to null sets $\Omega_F$ is the disjoint union of $\Omega_{E_0}$ and the set of all places that are trivial on $E$ and nontrivial on $F$.
\item For almost every place $w$ that is trivial on $E$ and nontrivial on $F$,
\[
\bigl|\textstyle\sum_lc_lf_l\bigr|_w=\max_l\abs{c_l}_w
\]
for all $c_l\in F$ and all $f_l\in E$ that are linearly independent over $E_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Such a place is trivial on $K$ and nontrivial on $A$. By Lemma~\ref{lem:places}(a) it is trivial on $B$, and all nonzero sums $\sum_lb_la_l$ with $b_l\in E_0$ and $a_l\in B$ have absolute value $1$. So it is trivial on $F=E_0B$.

(b) Let $w$ be nontrivial on $B$. We multiply the $c_l$ by a common denominator and may assume that $c_l=\sum_s\kappa_sm_{ls}$ with $m_{ls}\in B$ and elements $\kappa_s\in E_0$ that are linearly independent over $K$. Then the elements $\kappa_sf_l$ of $E\subset A$ are linearly independent over $K$. By Lemma~\ref{lem:places}(a) both $\abs{\sum_lc_lf_l}_w$ and $\max_l\abs{c_l}_w$ are equal to $\max_{l,s}\abs{m_{ls}}_w$.

Now let $w$ be trivial on $B$. By Proposition~\ref{prop:codim} we may assume that $\mathfrak p_w$ has codimension at most one. Put $\mathfrak q=\mathfrak p_w\cap(E_0\otimes_KB)$. This prime ideal is not zero, since $w$ is nontrivial on $F$. Let $\kappa(\mathfrak q)$ be its residue field. The ring $E\otimes_{E_0}\kappa(\mathfrak q)$ is a domain. So $\mathfrak q$ generates a prime ideal of $E\otimes_KB=E\otimes_{E_0}(E_0\otimes_KB)$, and this ideal is nonzero and contained in $\mathfrak p_w$. Hence it is equal to $\mathfrak p_w$, and $E\otimes_{E_0}\kappa(\mathfrak q)$ embeds into the residue field of $w$. Since going down holds for this flat extension, $\mathfrak q$ has codimension one, and $w$ is on $F$ a power of the absolute value of the discrete valuation ring $(E_0\otimes_KB)_{\mathfrak q}$. We may assume that $\max_l\abs{c_l}_w=1$. Then the $c_l$ belong to this ring, and not all residues $\bar c_l\in\kappa(\mathfrak q)$ are zero. So $\sum_lf_l\otimes\bar c_l\ne0$ in $E\otimes_{E_0}\kappa(\mathfrak q)$, that is, $\abs{\sum_lc_lf_l}_w=1$.
\end{proof}

The places that are trivial on $E$ and on $F$, but not on $EB$, correspond to maximal ideals of $E\otimes_{E_0}F$, that is, to closed points of a curve over $F$. The following lemma will allow us to choose coordinates that fit to all these places at the same time. The class group of a Dedekind domain is the group of its invertible fractional ideals modulo the principal ones, and it is divisible if every ideal class is an $r$-th power, for every $r\ge1$. We use that the line bundles on a projective variety $X$ are the points of a group scheme, the Picard scheme $\Pic_{X/K}$. The component of the trivial line bundle is essentially an abelian variety, that is, a projective connected algebraic group, and over an algebraically closed field the group of points of an abelian variety is divisible.

\begin{lemma}\label{lem:divisible}
Let $E$ be the function field of a smooth projective variety $X$ over $K$. Then $E\otimes_{E_0}F$ is a Dedekind domain, or a field, and its class group is divisible.
\end{lemma}

\begin{proof}
The ring $\mathcal S=E\otimes_{E_0}F$ is a localization of the regular domain $E\otimes_KB$ and of a finitely generated $F$-algebra of dimension one. So it is a regular domain of dimension at most one. Let $X_B=X\times_KB$. Since $\mathcal S$ is a localization of a coordinate ring of an open subset of the regular variety $X_B$, every invertible $\mathcal S$-module is the pullback of a line bundle on $X_B$ under the morphism $\Spec\mathcal S\to X_B$. The Picard scheme $\Pic_{X/K}$ exists, its identity component is geometrically irreducible and projective, and its formation commutes with extensions of the ground field \cite[Theorem 4.8, Proposition 5.3 and Theorem 5.4]{Kl}. So the reduced identity component is an abelian variety, and since $K$ is algebraically closed, every connected component is a translate of the identity component by a $K$-rational point. Hence every line bundle on $X_B$ is the tensor product of the pullback of a line bundle on $X$ and of a line bundle that belongs to a $B$-rational point of this abelian variety. The group of these points is divisible, because $B$ is algebraically closed. The pullback of a line bundle on $X$ to $\Spec\mathcal S$ is trivial, because the morphism $\Spec\mathcal S\to X$ factors through the generic point $\Spec E$. Hence the class group of $\mathcal S$ is a quotient of a divisible group.
\end{proof}

\section{Symmetry of the height on a compositum}\label{sec:symmetry}

We want to embed $K_{\{0,1\}}$ and $K_{\{-1,0\}}$ into one model such that $K_{\{1\}}$ is identified with $K_{\{-1\}}$ and $A$ with itself. Then the subfields $AK_{\{1\}}$ and $AK_{\{-1\}}$ are identified, too. So the heights on them must agree. In this section we show that they do. Let $\theta\colon K_{\{1\}}\to K_{\{-1\}}$ be the transport. By Lemma~\ref{lem:disjoint} both fields are fields of fractions of tensor products over $K$, so there is a field isomorphism $\theta^+\colon AK_{\{1\}}\to AK_{\{-1\}}$ that is the identity on $A$ and extends $\theta$.

\begin{proposition}\label{prop:symmetry}
The isomorphism $\theta^+$ preserves heights.
\end{proposition}

\emph{Formulas without quantifiers.} For them this proposition is all that we need. The isomorphism $\theta^+$ maps $(a_0,b_1)$ to $(a_0,b_{-1})$, and it preserves polynomial equations and heights. So a formula $\varphi$ without quantifiers has the same value at both pairs, and this contradicts Proposition~\ref{prop:EM}(c). Hence such a formula is stable in $T_e^*$, and also in $\GVF_e$, because every model of $\GVF_e$ embeds into a model. In this way the proposition implies Corollary~\ref{cor:qf}. Sections~\ref{sec:estimate} and~\ref{sec:amalgamation} are needed only for formulas with quantifiers.

\emph{Plan of the proof.} We compare the contributions of the three kinds of places in the table at the end of Section~\ref{sec:sequence}. For the places that are nontrivial on $K$ we use that Hilbert spaces are stable, in the form of Lemma~\ref{lem:hilbert}. For the places that are nontrivial on exactly one factor there is nothing to compare. The other places are orders of vanishing along hypersurfaces in a product of two varieties. The difference of their contributions for the two orders of the indices is a homomorphism from the group of line bundles on the product to $\R$, and we have to show that it is zero (Lemma~\ref{lem:Delta}). For this we use canonical heights on abelian varieties. A canonical height is the square of the norm of a Hilbert space, so we can apply Lemma~\ref{lem:hilbert} again. This plan is that of the outline in \cite[pp.~22--28]{Hr17}.

\begin{lemma}\label{lem:hilbert}
Let $(\xi_i)$ and $(\eta_i)$ be two families of vectors in a real Hilbert space, where $i$ runs through $\Q\cap[-1,1]$, such that $\langle\xi_i,\xi_j\rangle$, $\langle\eta_i,\eta_j\rangle$ and $\langle\xi_i,\eta_j\rangle$ depend only on which of $i<j$, $i=j$, $i>j$ holds. Then $\langle\xi_i,\eta_j\rangle=\langle\xi_j,\eta_i\rangle$ for all $i,j$.
\end{lemma}

\begin{proof}
Let $i_1<\dots<i_{2n}$, and let $\xi',\xi''$ be the means of $\xi_{i_1},\dots,\xi_{i_n}$ and of $\xi_{i_{n+1}},\dots,\xi_{i_{2n}}$. We expand the inner product. The result is $\norm{\xi'-\xi''}^2=\frac2n(\langle\xi_i,\xi_i\rangle-\langle\xi_i,\xi_j\rangle)$ with $i\ne j$. The same holds for the means $\eta',\eta''$. If $i<j$, then
\[
\langle\xi_i,\eta_j\rangle-\langle\xi_j,\eta_i\rangle=\langle\xi',\eta''\rangle-\langle\xi'',\eta'\rangle=\langle\xi'-\xi'',\eta''\rangle+\langle\xi'',\eta''-\eta'\rangle ,
\]
and this tends to $0$ as $n\to\infty$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:symmetry}}]
For an inner index $i$ let $\theta_i\colon K_{\{1\}}\to K_{\{i\}}$ be the transport. Let $x$ and $y$ be finite tuples of elements of $K_{\{1\}}$, and put $x_i=\theta_i(x)$, $y_i=\theta_i(y)$. We have to show that $h(f(x_0,y_1))=h(f(x_0,y_{-1}))$ for all tuples $f$ of polynomials over $K$ with $f(x_0,y_1)\ne0$. By transport $h(f(x_0,y_{-1}))=h(f(x_j,y_i))$ for all $i<j$, and similarly for the left side. So the claim says that $h(f(x_i,y_j))$ is the same for $i<j$ and for $i>j$.

\emph{Places that are nontrivial on $K$.} Let $\Sigma'$ be the $\sigma$-algebra on $\Omega_K$ that belongs to the field $K_{\{1\}}$, so that every element $a$ of $K_{\{1\}}^\times$ defines a $\Sigma'$-measurable function $\log\abs a/g_K$. Let $f_1,f_2$ be bounded $\Sigma'$-measurable functions on $\Omega_K$, and let $f_{1,i}$ and $f_{2,i}$ be their transports. In the Hilbert space $L^2(g_K\nu)$ the inner products of these functions depend only on the order of the indices, by Lemma~\ref{lem:functions}(c). So Lemma~\ref{lem:hilbert} gives $\int f_{1,i}f_{2,j}\,g_K=\int f_{1,j}f_{2,i}\,g_K$. This means that the joint distribution of the restrictions of a place $w\in\Omega_K$ to $K_{\{i\}}$ and $K_{\{j\}}$, in the normalization by $g_K$ and with respect to $g_K\nu$, does not depend on the order of $i,j$. By Lemma~\ref{lem:places}(c) and the remark after it, the numbers $\log\abs{f(x_i,y_j)}_w/g_K(w)$ are given by these restrictions, by the same rule for $i<j$ and for $i>j$. So $\int_{\Omega_K}\log\norm{f(x_i,y_j)}\,d\nu$ does not depend on the order of $i,j$.

\emph{Places that are trivial on $K$ and nontrivial on $K_{\{i\}}$ or $K_{\{j\}}$.} By Lemma~\ref{lem:places}(a), applied in both directions, almost every such place is nontrivial on exactly one of the two fields, and the values $\log\norm{f(x_i,y_j)}_w$ are given by the restriction to this field, by a rule that does not depend on the order of $i,j$. So the contribution of these places to the height does not depend on the order either.

\emph{Places that are trivial on $K_{\{i\}}$ and on $K_{\{j\}}$.} Let $E=K(x_1)$ and $E'=K(y_1)$. By de Jong's theorem on alterations \cite[Theorem 4.1]{dJ}, every finitely generated extension field of $K$ has a finite extension that is the function field of a smooth projective variety over $K$. Since $K_{\{1\}}$ is algebraically closed, we may enlarge $x$ and $y$ and assume that $E$ and $E'$ are the function fields of smooth projective varieties $X$ and $Y$ over $K$. If one of the two varieties is a point, then there are no places of this kind that are nontrivial on $K(x_i,y_j)$. By field independence $K(x_i,y_j)$ is the function field of $X\times Y$. By Proposition~\ref{prop:codim}, with $i$ in place of $0$, for almost every place $w$ of the third kind that is nontrivial on $K(x_i,y_j)$, the prime ideal of $w$ in $K(x_i)\otimes_KK_{\{j\}}$ has codimension one. This ring is flat over $K(x_i)\otimes_KK(y_j)$, so by going down the prime ideal of $w$ in the smaller ring has codimension one, too. Hence on $K(x_i,y_j)=K(X\times Y)$ we have $\log\abs f_w=-t(w)\ord_Z(f)$ with $t(w)>0$ and a prime divisor $Z=Z(w)$ on $X\times Y$ that dominates both factors. Let $m^+(Z)$ be the integral of $t$ over the set of all $w$ with $Z(w)=Z$ if $i<j$, and let $m^-(Z)$ be the same number for $i>j$. These numbers are finite, because $m^\pm(Z)\,\abs{\ord_Z(f)}\le2\hgt(f(x_i,y_j))$ for every $f$. For divisors that do not dominate both factors we put $m^\pm(Z)=0$. We extend $\Delta(Z)=m^+(Z)-m^-(Z)$ to a homomorphism from the group of divisors on $X\times Y$ to $\R$.

By the product formula and the first two parts of the proof, $\Delta(\divi f)=0$ for every rational function $f\ne0$. So $\Delta$ is a homomorphism $\Pic(X\times Y)\to\R$. It vanishes on the pullbacks of line bundles from $X$ and from $Y$. If $f=(f_l)$ is a nonzero tuple of rational functions and $D_f=-\sum_Z\min_l\ord_Z(f_l)\,Z$, then
\begin{equation}\label{eq:Delta}
h(f(x_i,y_j))-h(f(x_j,y_i))=\Delta(D_f)\qquad(i<j).
\end{equation}
Here $\Delta(D_f)=\Delta(\mathcal L)$ if $f$ is given by sections that generate a line bundle $\mathcal L$, divided by one rational section. By Lemma~\ref{lem:Delta}, which we prove now, $\Delta=0$. So the height of $f(x_i,y_j)$ is the same for $i<j$ and for $i>j$.
\end{proof}

\begin{lemma}\label{lem:Delta}
The homomorphism $\Delta\colon\Pic(X\times Y)\to\R$ in the proof of Proposition~\textup{\ref{prop:symmetry}} is zero.
\end{lemma}

\begin{proof}
\emph{Step 1. Reduction to abelian varieties.} We show that it suffices to consider pullbacks of line bundles from an abelian variety $G$ under a morphism that is a product of a map on $X$ and a map on $Y$. Fix points $x^0\in X(K)$ and $y^0\in Y(K)$. Up to pullbacks from the factors, every line bundle $\mathcal L$ on $X\times Y$ is trivial on $\{x^0\}\times Y$ and on $X\times\{y^0\}$. Then $\mathcal L$ is a family of line bundles on $Y$ with parameters in $X$. The line bundles on $Y$ are parametrized by the Picard scheme $\Pic_{Y/K}$, and there is a universal line bundle on $\Pic_{Y/K}\times Y$, which we normalize so that it is trivial on $\Pic_{Y/K}\times\{y^0\}$. So $\mathcal L$ is the pullback of the universal line bundle under $\phi\times\mathrm{id}$ for a morphism $\phi\colon X\to\Pic_{Y/K}$ with $\phi(x^0)=0$, and $\phi$ maps $X$ to the abelian variety $G_1=(\Pic^0_{Y/K})_{\mathrm{red}}$. In the same way the universal line bundle on $G_1\times Y$ is a family of line bundles on $G_1$ with parameters in $Y$. The line bundles of this type on $G_1$ are parametrized by the dual abelian variety $G_1^\vee$, and the universal one on $G_1\times G_1^\vee$ is called the Poincaré bundle. So the family is the pullback of the Poincaré bundle for a morphism $\psi$ from $Y$ to $G_1^\vee$ \cite[Theorem 4.8, Theorem 5.4 and Remark 5.25]{Kl}. Hence $\mathcal L\cong(\phi\times\psi)^*\mathcal Q$, where $\mathcal Q$ is the Poincaré bundle on the abelian variety $G=G_1\times G_1^\vee$. This bundle is symmetric, that is, $[-1]^*\mathcal Q\cong\mathcal Q$, because $[-1]^*$ is the inversion on the points of $G_1^\vee$. There is a symmetric ample line bundle $\mathcal J'$ on $G$ \cite[Corollary 7.2]{Mi}, and for large $k$ the bundles $\mathcal J'^{\otimes k}$ and $\mathcal J'^{\otimes k}\otimes\mathcal Q$ are symmetric and very ample. So it suffices to show $\Delta((\phi\times\psi)^*\mathcal J)=0$ for every symmetric very ample line bundle $\mathcal J$ on $G$.

\emph{Step 2. The canonical height.} We recall the construction of Néron and Tate over the globally valued field $L$. It replaces the height that belongs to $\mathcal J$ by a quadratic form. A tuple of sections of $\mathcal J$ that embeds $G$ into a projective space gives a height $h_{\mathcal J}(z)$ for $z\in G(L)$. If two finite tuples of sections generate the same line bundle on a projective variety over $K$, then their heights differ by a bounded function. To see this, consider a projective embedding. On the affine open set where one homogeneous coordinate does not vanish, every section of the first tuple is a combination of the sections of the second tuple, and the coefficients are polynomials in the quotients of the coordinates. At a place $w$ we use the coordinate that has the largest absolute value at the given point. So the local difference is bounded by a function in $L^1(K)$ that does not depend on the point. We apply this to the isomorphisms $[2]^*\mathcal J\cong\mathcal J^{\otimes4}$ and $\mathrm{sum}^*\mathcal J\otimes\mathrm{diff}^*\mathcal J\cong\mathrm{pr}_1^*\mathcal J^{\otimes2}\otimes\mathrm{pr}_2^*\mathcal J^{\otimes2}$, which hold for symmetric line bundles by the theorem of the cube \cite[Corollaries 6.5 and 6.6]{Mi}. So $h_{\mathcal J}([2]z)-4h_{\mathcal J}(z)$ and $h_{\mathcal J}(z+z')+h_{\mathcal J}(z-z')-2h_{\mathcal J}(z)-2h_{\mathcal J}(z')$ are bounded. By the first of these bounds, the limit $\hat h(z)=\lim_k4^{-k}h_{\mathcal J}([2^k]z)$ exists, and $\hat h-h_{\mathcal J}$ is bounded on $G(L)$; this is the well-known argument of Tate. By the second one, $\hat h$ satisfies the parallelogram identity. Since $\hat h\ge0$, it is the square of the norm for a homomorphism from $G(L)$ to a real Hilbert space.

\emph{Step 3. Conclusion.} Let $\xi_i,\eta_i$ be the vectors that belong to the points $(\phi(x_i),0)$ and $(0,\psi(y_i))$ of $G$. Their inner products are limits of heights, so they depend only on the order of the indices. By Lemma~\ref{lem:hilbert}, $\langle\xi_i,\eta_j\rangle=\langle\xi_j,\eta_i\rangle$, and hence $\hat h(\phi(x_i),\psi(y_j))=\hat h(\phi(x_j),\psi(y_i))$. For every integer $m\ge1$ the numbers $h_{\mathcal J}([m](\phi(x_i),\psi(y_j)))$ and $h_{\mathcal J}([m](\phi(x_j),\psi(y_i)))$ differ by at most a constant that does not depend on $m$. Since $[m]^*\mathcal J\cong\mathcal J^{\otimes m^2}$, their difference is $m^2\Delta((\phi\times\psi)^*\mathcal J)$ by \eqref{eq:Delta}. Hence $\Delta((\phi\times\psi)^*\mathcal J)=0$.
\end{proof}

\section{The main estimate}\label{sec:estimate}

\subsection{The statement}\label{sub:statement}

Proposition~\ref{prop:small}(b) is a lower bound for the height of an injective linear map over a model. It follows from the existence of small vectors. In this section we prove the same bound for certain linear maps over a compositum $EB$, where $E$ is a subfield of $A$ of finite transcendence degree. If $E\ne K$, then such a field is not existentially closed, so Siegel's lemma \eqref{eq:S} is not available, and there may be no small vectors. For arbitrary injective linear maps we cannot expect the estimate: Example~\ref{ex:fail} shows that it is false over the function field of a curve over $K$. But it is true for linear maps that have independent copies.

\begin{theorem}\label{thm:estimate}
Let $J\ne\emptyset$ lie on one side of $0$, and put $B=K_J$. Let $K\subset E\subset A$ be a field that is finitely generated over $K$. Let $N$ be an adelic norm over $EB$ on a vector space $W$ of dimension $r$, and let $u\colon W\to K_{0J}$ be an $EB$-linear map. We assume the following.
\begin{enumerate}[label=(\roman*)]
\item The $AB$-linear extension $W\otimes_{EB}AB\to K_{0J}$ of $u$ is injective.
\item For almost every place $w$ that is trivial on $E$ and on $B$, the values of $N_w$ belong to $\log\abs{(EB)^\times}_w$.
\end{enumerate}
Then
\[
h_N(u)+\tfrac1r\cov(N)\ge-\tfrac32\,\rho\log r.
\]
\end{theorem}

Condition (ii) says that $N_w$ is given by a lattice at the discrete valuations that are trivial on both factors. It is used only in Lemma~\ref{lem:frame}. (Remark~\ref{rem:again} shows that afterwards, over the field $AB$, neither (ii) nor the error term is needed.) The bound does not depend on $E$. The rest of this section is the proof, by induction on the transcendence degree $q$ of $E$ over $K$; the induction hypothesis is the theorem for all $J$, $N$, $u$ and $r$. If $q=0$, then $E=K$ and $EB=B$ is a model, and the theorem is Proposition~\ref{prop:small}(b). If $r=1$, then the theorem follows from \eqref{eq:rankone}. Let $q\ge1$ and $r\ge2$, and suppose that the theorem holds for fields of transcendence degree $q-1$. We may assume that $J$ lies to the right of $0$.

\emph{Idea of the proof.} Let $q=1$, so that $E$ is the function field of a curve over $K$. We take independent copies $u_1,\dots,u_n$ of $u$, over independent copies $B_1,\dots,B_n$ of $B$, and consider their product. It is a linear map $u^{(n)}$ on a vector space of dimension $r^n$ over $EM$, where $M$ is a model that contains all $B_j$, and it is still injective, by Lemma~\ref{lem:tensor}. We restrict it to vectors whose coordinates are functions on an affine part of the curve, of degree at most $D$ and with coefficients in $M$. These vectors form a vector space over $M$, and over $M$ Siegel's lemma holds. So there is a small vector $\lambda$, and $u^{(n)}(\lambda)\ne0$. The product formula for this element gives the estimate for $u$, up to errors that we divide by $n$. There are three kinds of places.
\begin{itemize}
\item At the discrete valuations that are trivial on $E$ and $M$ there is no error, if we choose the coordinates well (Lemma~\ref{lem:frame}).
\item At the places that are trivial on $E$ only, at most one of the copies matters, and the error is as small as we wish if $D$ is large (Lemma~\ref{lem:vertical}).
\item At the places that are nontrivial on $E$ all copies matter. Here we use the law of large numbers, as in the example with the weights $2^k$ in Section~\ref{sub:idea}. For most coordinates of the tensor product the contributions of the $n$ copies are close to their mean, and we require that the other coordinates of $\lambda$ vanish. This costs very little of the dimension (Lemma~\ref{lem:good}).
\end{itemize}
If $q>1$, then $E$ is the function field of a curve over a field $E_0$ of transcendence degree $q-1$. In this case Siegel's lemma is replaced by the theorem for $E_0$. It has to be applied to a linear map that satisfies (i) over $E_0M$. We obtain it from $u^{(n)}$ and a Taylor expansion along the curve (Lemma~\ref{lem:lift} and Section~\ref{sub:newmap}).

The following example shows why (i) asks for more than the injectivity of $u$. It is not used later.

\begin{example}\label{ex:fail}
We show that over the function field $E$ of a curve over $K$ the estimate can be false for an injective linear map. Let $C$ be an elliptic curve over $K$, and let $P_1,P_2,\dots$ be distinct torsion points in $C(K)$. For $Q\in C(K)$ let $\tau$ be the involution $P\mapsto Q-P$ of $C$. The heights of the points $P_n$ are bounded, and the heights of the points $\tau(P_n)$ are as large as we wish if the height of $Q$ is large enough. So the point $[P_n]$ of $C$ in an ultrapower of $K$ gives a height on the function field $E'=K(C)$ that is not invariant under $\tau$. Let $E$ be the fixed field of $\tau$, and let $u\colon E^2\to E'$ be an $E$-linear isomorphism. A place $v$ of $E$ that splits in $E'$ has two extensions $w,w'$, and $u$ gives two linear forms $u_w,u_{w'}$ on $E^2$ with values in the completion $E_v$ of $E$ at $v$. We disintegrate the measure along the restriction to $E$, normalized by $g_E$. Since the height is not invariant, there is a set of such places $v$, of positive measure, for which one of the two extensions, say $w$, has a larger conditional mass than the other one. For these $v$ and $s\ge0$ let $N_v$ be the norm for which the basis of $E_v^2$ that is dual to $u_w,u_{w'}$ is orthogonal with the values $sg_E(v)$ and $-sg_E(v)$. For the other $v$ let $N_v$ be a standard norm. Then $\cov(N)$ does not depend on $s$. The norms of the linear forms $u_w$ and $u_{w'}$ have the logarithms $-sg_E(v)$ and $sg_E(v)$, so $h_N(u)\to-\infty$ as $s\to\infty$. In Theorem~\ref{thm:estimate} this cannot happen, because $u$ stays injective over $AB$: independent copies of $u$ can be multiplied (Lemma~\ref{lem:tensor}), and then the law of large numbers excludes that one of the two extensions of $v$ is preferred.
\end{example}

\subsection{Preparations}\label{sub:preparations}

The following letters keep their meaning until the end of the section.

\medskip
\begin{center}
\begin{tabular}{ll}
$E_0$, $x$ & $E$ is the function field of a curve over $E_0$; $x\in E$ \\
$V_D$, $\delta$ & functions of degree at most $D$ on the curve; $\delta=\dim V_D$ \\
$\mathrm T$, $s$ & Taylor expansion along the curve, up to degree $s$ \\
$\epsilon_1,\dots,\epsilon_r$ & basis of $W$ adapted to $N$ (Lemma~\ref{lem:frame}) \\
$\mathcal V$ & places that are trivial on $E$ and nontrivial on $E_0B$ \\
$\tilde u_1,\dots,\tilde u_r$ & lifts of the values $u(\epsilon_i)$ (Lemma~\ref{lem:lift}) \\
\hline
$B_j$, $N_j$, $u_j$ & the $j$-th copies of $B$, $N$, $u$ (Section~\ref{sub:good}) \\
$M$, $U_n$ & models that contain all $B_j$, and all $u_j(W_j)$ \\
$F=E_0M$ & field for the induction hypothesis \\
$I=\{1,\dots,r\}^n$ & words; they number the coordinates of the product \\
$\mathcal X_w$, $\mathcal X$ & conditions at a place $w$; the same $\mathcal X$ for all $w\notin\Omega_{E_0}$ \\
\hline
$P$, $\tilde N$, $\tilde u$ & data for the induction hypothesis (Section~\ref{sub:newmap}) \\
\end{tabular}
\end{center}
\medskip

\emph{The curve.} Suppose that $E'\subset A$ is a finite extension of $E$. If $N$ and $u$ are extended to $W\otimes_{EB}E'B$, then the assumptions and the numbers $h_N(u)$, $\cov(N)$ and $r$ do not change. So by \cite[Theorem 4.1]{dJ} we may assume that $E$ is the function field of a smooth projective variety over $K$. Let $x_1,\dots,x_q$ be a separating transcendence basis of $E$ over $K$, let $E_0$ be the relative algebraic closure of $K(x_1,\dots,x_{q-1})$ in $E$, and put $x=x_q$. Then $E_0$ is finitely generated over $K$, the extension $E/E_0(x)$ is finite and separable, and $E/E_0$ is regular. Let $\mathcal O$ be the integral closure of $E_0[x]$ in $E$. It is a free $E_0[x]$-module; let $\omega_1,\dots,\omega_{\delta_0}$ be a basis. For $D\ge0$ let
\[
V_D=\bigoplus_{k=1}^{\delta_0}\bigoplus_{a=0}^DE_0\,x^a\omega_k ,\qquad \dim_{E_0}V_D=\delta_0(D+1).
\]
There is $c_0$ with $V_DV_{D'}\subset V_{D+D'+c_0}$ for all $D,D'$.

\emph{Taylor expansion.} The homomorphism $E_0[x]\to E[[t]]$ over $E_0$ with $x\mapsto x+t$ extends uniquely to a homomorphism $\mathrm T\colon E\to E[[t]]$, $\mathrm T(f)=\sum_{m\ge0}\mathrm T_m(f)t^m$ with $\mathrm T_0(f)=f$, by Hensel's lemma. For a field $F'$ with $E_0\subset F'\subset L$ we extend it to the homomorphism
\[
\mathrm T\colon E\otimes_{E_0}F'\to(EF')[[t]],\qquad f\otimes c\mapsto\sum_{m\ge0}\mathrm T_m(f)\,c\,t^m .
\]
If $E\otimes_{E_0}F'\to L$ is injective, then we regard $E\otimes_{E_0}F'$ as a subring of $EF'$ and extend $\mathrm T$ to $EF'$. We need two properties.
\begin{enumerate}[label=(T\arabic*)]
\item Suppose that $E\otimes_{E_0}F'\to L$ is injective, and let $w$ be a place that is trivial on $E$ and satisfies $\abs{\sum_lc_lf_l}_w=\max_l\abs{c_l}_w$ for all $c_l\in F'$ and all $f_l\in E$ that are linearly independent over $E_0$. Then $\abs{\mathrm T_m(f)}_w\le\abs f_w$ for all $f\in EF'$ and $m\ge0$. For $f\in E\otimes_{E_0}F'$ this is clear. For $f\ne0$ it follows that $\mathrm T(f)=f\cdot(1+\dots)$, where all coefficients of the second factor have absolute value at most $1$. So the coefficients of $\mathrm T(f)^{-1}$ are bounded by $\abs f_w^{-1}$, and the general case follows.
\item Let $E_0\subset F'\subset L$ be any field and $0\ne f\in V_D\otimes_{E_0}F'$. Then $\mathrm T(f)$ is not divisible by $t^{s+1}$, where $s=\delta_0(D+c_0)$. Indeed, $\mathcal O\otimes_{E_0}F'$ is a domain and a free module over the polynomial ring $F'[x]$ with the basis $\omega_k$. The norm of $f$ is a nonzero polynomial in $F'[x]$ of degree at most $s$, and it is divisible by $f$. Its image under $\mathrm T$ is obtained by the substitution $x\mapsto x+t$, so it is a nonzero polynomial in $t$ of degree at most $s$.
\end{enumerate}

\emph{Coordinates.} We call a place \emph{vertical} for $B$ if it is trivial on $E$ and nontrivial on $E_0B$, and denote the set of these places by $\mathcal V$. Lemma~\ref{lem:gauss} describes them. By part (a) of this lemma $\mathcal V=\Omega_{E_0B}\setminus\Omega_{E_0}$ up to null sets, and by part (b) every function over $EB$ is on $\mathcal V$ a function over $E_0B$.

\begin{lemma}\label{lem:frame}
It suffices to prove the theorem under the following additional assumption: $W$ has a basis $\epsilon=(\epsilon_1,\dots,\epsilon_r)$ such that $N_w=\std_{\epsilon,w}$ for almost every place $w$ that is trivial on $E$ and on $E_0B$.
\end{lemma}

\begin{proof}
Let $\mathcal S$ be the ring $E\otimes_{E_0}E_0B$ of Lemma~\ref{lem:divisible}. If it is a field, then every place that is trivial on $E$ and $E_0B$ is trivial on $EB$, and every basis has the required property. So let $\mathcal S$ be a Dedekind domain. If a place $w$ is trivial on $E$ and $E_0B$ and nontrivial on $EB$, then its valuation ring contains $\mathcal S$. So on $EB$ it is a power of the absolute value of a maximal ideal $\mathfrak p$ of the Dedekind domain $\mathcal S$. Let $\mathcal H_{\mathfrak p}$ be the set of these places. On $\mathcal H_{\mathfrak p}$ all functions over $EB$ are proportional to each other. So by assumption (ii) there is a lattice $\Gamma_{\mathfrak p}\subset W$ over $\mathcal S_{\mathfrak p}$ such that $N_w(\lambda)$ is the smallest number $\log\abs c_w$ with $\lambda\in c\Gamma_{\mathfrak p}$, for almost all $w\in\mathcal H_{\mathfrak p}$. Fix a basis $e$ of $W$ and $b\in L^1(EB)$ with $\abs{N-\std_e}\le b$, and let $\eta>0$. For all but finitely many $\mathfrak p$ we replace $N_w$ by $\std_{e,w}$ on $\mathcal H_{\mathfrak p}$. If the finite set is large enough, then $h_N(u)+\cov(N)/r$ changes by at most $\eta$. So we may assume that $\Gamma_{\mathfrak p}=\bigoplus_i\mathcal S_{\mathfrak p}e_i$ for all but finitely many $\mathfrak p$. Then the $\Gamma_{\mathfrak p}$ are the localizations of a finitely generated projective $\mathcal S$-module $\Gamma\subset W$ of rank $r$. By Steinitz' theorem $\Gamma\cong\mathcal S^{r-1}\oplus\mathfrak a$ for an ideal $\mathfrak a\ne0$ \cite[Theorems 6 and 10]{Con}. By Lemma~\ref{lem:divisible} there is an invertible fractional ideal $\mathfrak b$ with $\mathfrak a\cong\mathfrak b^r$. Then $\mathfrak b^{-1}\Gamma\cong\mathcal S^{r-1}\oplus\mathfrak a\mathfrak b^{-r}$ has a basis $\epsilon_1,\dots,\epsilon_r$ over $\mathcal S$. The norm that belongs to the lattices $\mathfrak b^{-1}\Gamma_{\mathfrak p}$ is $N+l$, where $l=\log\abs{\beta_{\mathfrak p}}$ on $\mathcal H_{\mathfrak p}$ for a generator $\beta_{\mathfrak p}$ of $\mathfrak b\mathcal S_{\mathfrak p}$. This is a function over $EB$, because $l\ne0$ only for finitely many $\mathfrak p$; we put $l=0$ at all other places. By \eqref{eq:twist} we may replace $N$ by $N+l$. Assumption (ii) is still satisfied.
\end{proof}

We assume from now on that $\epsilon$ is a basis as in the lemma. The next lemma compares the covolume of $N$ at a vertical place with that of its restriction to vectors with coordinates of bounded degree. Put
\[
W_D=\bigoplus_{j=1}^r(V_D\otimes_{E_0}E_0B)\,\epsilon_j\subset W .
\]
This is a vector space over $E_0B$ with the basis $(x^a\omega_k\epsilon_j)_{a,k,j}$. On $\mathcal V$ the restriction of $N$ is an adelic norm on $W_D$ over $E_0B$. Indeed, by Lemma~\ref{lem:gauss}(b) the absolute value of a linear form on $W$ at an element of $W_D$ is a maximum of absolute values of linear forms on $W_D$, up to a denominator, so \eqref{eq:matrixnorm} gives orthogonal bases.

\begin{lemma}\label{lem:vertical}
For every $\eta>0$ and all sufficiently large $D$
\[
\frac1{\dim_{E_0}V_D}\int_{\mathcal V}\cov_w\bigl(N|_{W_D};(x^a\omega_k\epsilon_j)\bigr)\,d\nu(w)\le\int_{\mathcal V}\cov_w(N;\epsilon)\,d\nu(w)+\eta .
\]
\end{lemma}

\begin{proof}
Let $\eta'>0$, let the bases $\mu^{(i)}$ and the functions $\beta^{(i)}_l$, $\varrho_i$ describe $N$ up to $\sigma$ as in Lemma~\ref{lem:simple}, with the basis $\epsilon$ in place of $e$ and $\int\sigma\le\eta'$, and let $b\in L^1(EB)$ with $\abs{N-\std_\epsilon}\le b$. There are $0\ne d\in\mathcal O\otimes_{E_0}E_0B$ and $c'$ such that all coordinates of all vectors $d\mu^{(i)}_l$ with respect to $\epsilon$ belong to $V_{c'}\otimes_{E_0}E_0B$. Let $w\in\mathcal V$ belong to the index $i$, and write $\mu_l,\beta_l$ for $\mu^{(i)}_l,\beta^{(i)}_l(w)$ and $N',\std'$ for the norms $\std_{\mu,\beta}$ and $\std_\mu$. Let $D\ge c''=c'+c_0$, and let $W'\subset W_D$ be the span of the vectors $fd\mu_l$ with $f\in V_{D-c''}$. By Lemma~\ref{lem:gauss}(b) the vectors $x^a\omega_kd\mu_l$ with $a\le D-c''$ form an orthogonal basis of $W'$ both for $N'$ and for $\std'$, with the values $\log\abs d_w+\beta_l$ and $\log\abs d_w$. The dimension of $W_D/W'$ is $r\delta_0c''$, and the two quotient norms on this space differ by at most $b(w)+2\sigma(w)$. By Lemma~\ref{lem:cov}(d) and (c)
\[
\cov_w(N'|_{W_D})-\cov_w(\std'|_{W_D})\le\delta_0(D-c''+1)\sum_{l=1}^r\beta_l+r\delta_0c''\bigl(b(w)+2\sigma(w)\bigr).
\]
All covolumes refer to the basis $(x^a\omega_k\epsilon_j)$ of $W_D$. This basis is orthogonal for $\std_\epsilon$, with values $0$, so $\cov_w(\std_\epsilon|_{W_D})=0$. By \eqref{eq:betasum}, the sum of the $\beta_l$ is at most $\cov_w(N;\epsilon)+2r\sigma(w)$, and its absolute value is at most $r(b(w)+2\sigma(w))$. If we replace $N'$ by $N$ and $\std'$ by $\std_\epsilon$ on the left side, then it changes by at most $2r\delta_0(D+1)\sigma(w)$. So
\[
\frac{\cov_w(N|_{W_D})}{\delta_0(D+1)}\le\cov_w(N;\epsilon)+4r\sigma(w)+\frac{2rc''}{D+1}\bigl(b(w)+2\sigma(w)\bigr).
\]
We integrate over $\mathcal V$ and choose first $\eta'$ and then $D$.
\end{proof}

\emph{Lifts.} The vertical places cause a second problem. If we expand a vector $\lambda$ with coordinates in $E\otimes_{E_0}F'$ along the curve, then the coefficients of the expansion need not be small for $N_w$, because $N_w$ varies along the curve. We compensate this by a variation of $u$.

\begin{lemma}\label{lem:lift}
Let $s\ge0$ and $\eta>0$. There are polynomials $\tilde u_1,\dots,\tilde u_r\in K_{0J}[t]$ of degree at most $s$ with $\tilde u_j(0)=u(\epsilon_j)$, and there is a nonnegative function $\kappa\in L^1(K_{0J})$ with $\int\kappa\le\eta$, such that the following holds for almost every place $w$ that is trivial on $E$.
\begin{enumerate}[label=(\alph*)]
\item If $w$ is trivial on $E_0B$, then every coefficient $c\ne0$ of every $\tilde u_j$ satisfies $\log\abs c_w\le N^*_w(u)+\kappa(w)$.
\item Let $w$ be nontrivial on $E_0B$, and let $F'$ be a field with $E_0B\subset F'\subset L$ that satisfies the assumptions of \textup{(T1)} for $w$. For $\lambda=\sum_j\lambda_j\epsilon_j\ne0$ with $\lambda_j\in EF'$ all coefficients of $t^0,\dots,t^s$ in $\sum_j\mathrm T(\lambda_j)\tilde u_j(t)$ have a logarithm of the absolute value of at most $N_w(\lambda)+N_w^*(u)+\kappa(w)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let the bases $\mu^{(i)}$ and the functions $\beta^{(i)}_l$, $\varrho_i$ describe $N$ up to $\sigma$ as in Lemma~\ref{lem:simple}, with the basis $\epsilon$ and $\int\sigma\le\eta/4$, and let $b_0\in L^1(EB)$ with $\abs{N-\std_\epsilon}\le b_0$. Let $w$ be a vertical place that belongs to the index $i$, and write $\mu_l=\mu_l^{(i)}=\sum_j\mu_{lj}\epsilon_j$ and $\beta_l=\beta^{(i)}_l(w)$. The matrix $(\mathrm T(\mu_{lj}))$ over the ring $(EB)[[t]]$ is invertible, because its constant term is. So there are unique power series $\hat u_j\in K_{0J}[[t]]$ with
\[
\sum_{j=1}^r\mathrm T(\mu_{lj})\,\hat u_j(t)=u(\mu_l)\qquad(l=1,\dots,r),
\]
and $\hat u_j(0)=u(\epsilon_j)$. Let $\lambda$ be as in (b), and write $\lambda=\sum_lc_l\mu_l$ with $c_l\in EF'$. Then $\sum_j\mathrm T(\lambda_j)\hat u_j(t)=\sum_l\mathrm T(c_l)u(\mu_l)$. By the definition of $N^*_w(u)$ we have $\log\abs{u(\mu_l)}_w\le N^*_w(u)+N_w(\mu_l)\le N^*_w(u)+\beta_l+\sigma(w)$. Hence by (T1) the logarithms of the absolute values of all coefficients of this series are at most
\[
\max_l\bigl(\log\abs{c_l}_w+\beta_l\bigr)+N_w^*(u)+\sigma(w)\le N_w(\lambda)+N_w^*(u)+2\sigma(w).
\]
So the series $\hat u_j$ would be good lifts at $w$, but they depend on $w$. However, they belong to a finite list, because they depend only on $i$.

We use Lemma~\ref{lem:approx} for the model $K_{0J}$. Let $R\in L^1(K_{0J})$ be equal to $N^*(u)-b_0$ on the places that are nontrivial on $K_{0J}$ and trivial on $E$, and equal to $Cg_E$ on $\Omega_E$, where the constant $C$ is so large that $\int R>0$. This is possible, since $E$ contains elements of positive height. Let $1\le m\le s$ and $j\le r$. We take as centers the coefficients of $t^m$ in the finitely many series $\hat u_j$, on the sets of vertical places to which they belong, and the center $0$ at all other places. The lemma gives $\varphi_{jm}\in K_{0J}$ such that the logarithm of the absolute value of the difference from the center is at most $R+\kappa_{jm}$, where $\int\kappa_{jm}\le\eta/(2sr)$. Put $\tilde u_j(t)=u(\epsilon_j)+\sum_{m=1}^s\varphi_{jm}t^m$ and $\kappa=2\sigma+\sum_{j,m}\kappa_{jm}$.

(a) If $w$ is trivial on $E$ and $E_0B$, then $N_w=\std_{\epsilon,w}$, so $N^*_w(u)=\max_j\log\abs{u(\epsilon_j)}_w$, and $\log\abs{\varphi_{jm}}_w\le R(w)+\kappa_{jm}(w)\le N^*_w(u)+\kappa(w)$.

(b) The coefficients of $t^0,\dots,t^s$ in $\tilde u_j-\hat u_j$ have logarithms of absolute values of at most $N^*_w(u)-b_0(w)+\sum\kappa_{jm}(w)$. By (T1) those of $\mathrm T(\lambda_j)$ are at most $\std_{\epsilon,w}(\lambda)\le N_w(\lambda)+b_0(w)$. So replacing $\hat u_j$ by $\tilde u_j$ changes the coefficients in question by elements that satisfy the bound in (b).
\end{proof}

Note that the $\tilde u_j$ are not under control at the places that are nontrivial on $E$. This will be harmless, because $s$ stays fixed while the number of copies tends to infinity.

\subsection{Good vectors}\label{sub:good}

This subsection carries out the argument with the law of large numbers, at the places that are nontrivial on $E$. We first explain the difficulty. At one place $w$ each of the $n$ norms $N_{j,w}$ has an almost orthogonal basis of $r$ vectors, and the mean of its $r$ values is close to $\frac1r\cov_w(N_j)$. A coordinate of the tensor product is given by a word $\mathbf l=(l_1,\dots,l_n)$ in $r$ letters, and its value is a sum of $n$ terms, one for each letter. For a random word, with independent and uniformly distributed letters, this sum is close to the sum of the means. The exceptional words are called \emph{bad}. There are few of them, and we want to consider only vectors $\lambda$ whose bad coordinates vanish. (The randomness concerns only the word, at a fixed place. The independence of the copies $u_j$ is needed for another purpose, namely that their product stays injective.)

The difficulty is that the almost orthogonal bases, and so the bad coordinates, depend on the place $w$, but the conditions for $\lambda$ have to be linear equations over $F$. So we have to show that only few different cases occur at the places $w$ that have the same restriction to $F$. In fact their number grows only polynomially in $n$, while the proportion of the bad words decreases exponentially.

\emph{The copies.} Let $n\ge1$. We choose inner indices $0<J_0<J_1<\dots<J_n$ and transports $\theta_j\colon K_{0J}\to K_{0J_j}$ over $A$ for $1\le j\le n$; the set $J_0$ will be used later. We put
\[
B_j=\theta_j(B),\qquad M=K_{J_0\cup\dots\cup J_n},\qquad F=E_0M,\qquad U_n=K_{0,J_0\cup\dots\cup J_n},
\]
and denote by $W_j,N_j,u_j,\epsilon_j=(\epsilon_{j1},\dots,\epsilon_{jr})$ the transported data over $EB_j$. Lemma~\ref{lem:lift} holds for the transports of $\tilde u_1,\dots,\tilde u_r$ and $\kappa$ as well, with subfields $F'\supset E_0B_j$ of $L$ in (b), since its proof only uses inequalities between functions over $K_{0J}$. In the same way every function $b\in L^1(K_{0J})$ has transports $b_j\in L^1(K_{0J_j})$, and $\int f(b_j,b')=\int f(b,b')$ for $b'\in L^1(A)$, if $f$ is as in Section~\ref{sub:integrals}. Let $I=\{1,\dots,r\}^n$ with elements $\mathbf i=(i_1,\dots,i_n)$. By means of the bases $\epsilon_j$ we identify the tensor product of the spaces $W_j\otimes_{EB_j}EM$ over $EM$ with $(EM)^I$. The tensor product of the norms $N_j$ is an adelic norm $N^{(n)}$ on this space. The tensor product of the norms $\std_{\epsilon_j}$ is the norm $\std$ for the standard basis. For linear forms $v_1,\dots,v_n$ on the $W_j$ with values in $U_n$ and $\lambda\in(EM)^I$ we write
\[
(v_1\otimes\dots\otimes v_n)(\lambda)=\sum_{\mathbf i\in I}\lambda_{\mathbf i}\prod_{j=1}^nv_j(\epsilon_{ji_j}).
\]

Let $g_*\in L^1(E)$ be the function that is equal to $g_{E_0}$ on $\Omega_{E_0}$ and to $g_E$ on $\Omega_E\setminus\Omega_{E_0}$. It is positive on $\Omega_E$.

In the following lemma the elements of $\mathcal X_w$ are the conditions at the place $w$, and $Q_w$ is the space of the good vectors. Parts (a) to (c) say that the conditions are defined over $F$, that there are few of them, and that their coefficients are not too large. The estimate is in (e). It contains a large error $Cn\,g_*$, which disappears for good vectors, and a small one, $E_n$. The set $S$ and the functions $G_j$ allow us to replace a few of the maps $u_j$ by other ones.

\begin{lemma}\label{lem:good}
Let $\eta>0$, and let $\mathcal U$ be a finite set of $EB$-linear maps $W\to K_{0J}$ with $u\in\mathcal U$. There are a constant $C$ and a nonnegative $G\in L^1(K_{0J})$ such that for every $n$ there are finite sets $\mathcal X_w$ of linear forms on $F^I$, for $w\in\Omega_E$, and a function $E_n\ge0$ on $\Omega_E$ with the following properties. Put $Q_w=\bigcap_{X\in\mathcal X_w}\ker X\subset F^I$.
\begin{enumerate}[label=(\alph*)]
\item The set $\mathcal X_w$ is the same set $\mathcal X$ for all $w\in\Omega_E\setminus\Omega_{E_0}$, and $\Omega_{E_0}$ is a finite disjoint union of $F$-sets on which $\mathcal X_w$ is constant.
\item There is a sequence $\gamma_n$ that tends to $0$ faster than every power of $\frac1n$ such that $\mathcal X_w$ has at most $\gamma_nr^n$ elements, for almost every $w\in\Omega_E$.
\item There is $H_n\in L^1(F)$ with $\int H_n=O(n)$ and $\std^*(X)\le H_n$ for all $X\in\bigcup_w\mathcal X_w$.
\item $\int_{\Omega_E}E_n\le\eta n$.
\item For almost every $w\in\Omega_E$, all $\lambda\in F^I\setminus0$, and all $v_1,\dots,v_n$ with $v_j\in\theta_j(\mathcal U)$, where $v_j=u_j$ for all $j$ outside a set $S$, we have
\[
\begin{aligned}
\log\bigl|(v_1\otimes\dots\otimes v_n)(\lambda)\bigr|_w\le\std_w(\lambda)&+\sum_{j=1}^n\bigl(N^*_{j,w}(u_j)+\tfrac1r\cov_w(N_j;\epsilon_j)\bigr)\\
&+Cn\,g_*(w)+E_n(w)+\sum_{j\in S}G_j(w),
\end{aligned}
\]
and the summand $Cn\,g_*(w)$ can be omitted if $\lambda\in Q_w$. If $w$ is Archimedean, then this also holds for $\lambda\in F^I\otimes\C$ and $\lambda\in Q_w\otimes\C$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Expansion.} Let $\eta'$ be a small positive rational number, and let the bases $\mu^{(i)}$ and the functions $\beta^{(i)}_l$, $\varrho_i$ describe $N$ up to $\sigma$ as in Lemma~\ref{lem:simple}, with the basis $\epsilon$ and $\int\sigma\le\eta'$. Let $w\in\Omega_E$. For every $j$ the transported data give a basis $\mu_{j1},\dots,\mu_{jr}$ of $W_j$ with dual basis $Y_{j1},\dots,Y_{jr}$ and numbers $\beta_{j1},\dots,\beta_{jr}$, namely the transports of $\mu^{(i)}$ and $\beta^{(i)}$ for the index $i$ to which $w$ belongs with respect to the $\theta_j(\varrho_{i'})$. Let $\bar\beta_j$ be the mean of the $\beta_{jl}$. By \eqref{eq:betasum}
\begin{equation}\label{eq:mean}
\bar\beta_j\le\tfrac1r\cov_w(N_j;\epsilon_j)+2\sigma_j(w).
\end{equation}
For $\mathbf l=(l_1,\dots,l_n)\in I$ let $Y_{\mathbf l}=\bigotimes_jY_{jl_j}$, a linear form on $(EM)^I$. These are the coordinates with respect to the products of the $\mu_{jl}$. Let $N_w^S$ be the tensor product of the norms $N_{j,w}$ for $j\notin S$ and of the norms $\std_{\epsilon_j,w}$ for $j\in S$. By \eqref{eq:simple} it differs by at most $\sum_j\sigma_j(w)$ from the norm for which the products of the $\mu_{jl}$ are orthogonal with the values $\sum_{j\notin S}\beta_{jl_j}$, and the same holds for $\std_w$ and the values $0$. Hence
\begin{equation}\label{eq:words}
N^S_w(\lambda)\le\std_w(\lambda)+\max_{\mathbf l:\,Y_{\mathbf l}(\lambda)\ne0}\ \sum_{j\notin S}\beta_{jl_j}+2\sum_{j=1}^n\sigma_j(w).
\end{equation}
The norm of a tensor product of linear forms is the product of their norms. So
\[
\log\bigl|(v_1\otimes\dots\otimes v_n)(\lambda)\bigr|_w\le\sum_{j\notin S}N^*_{j,w}(u_j)+\sum_{j\in S}\std^*_{\epsilon_j,w}(v_j)+N^S_w(\lambda).
\]
Since $\mathcal U$ and the set of indices $i$ are finite, there is a function $G\in L^1(K_{0J})$ with $G\ge\std^*_\epsilon(v)+\abs{N^*(u)}+\abs{\beta^{(i)}_l}$ for all $v\in\mathcal U$ and all $i,l$ and $G\ge0$. So the left side of (e) is at most
\begin{equation}\label{eq:expansion}
\std_w(\lambda)+\sum_{j=1}^nN^*_{j,w}(u_j)+\max_{\mathbf l:\,Y_{\mathbf l}(\lambda)\ne0}\ \sum_{j=1}^n\beta_{jl_j}+2\sum_{j=1}^n\sigma_j(w)+\sum_{j\in S}G_j(w).
\end{equation}

\emph{Bad words.} Let $m_j(w)=\max_l\abs{\beta_{jl}-\bar\beta_j}$. This is the transport of an integrable function. Since $g_*>0$ on $\Omega_E$, there is a rational number $C$ such that the function $m'_j$ that is equal to $m_j$ if $m_j>Cg_*$, and $0$ otherwise, satisfies $\int_{\Omega_E}m'_j\le\eta'$; the integral does not depend on $j$. So for all $\mathbf l$
\begin{equation}\label{eq:allwords}
\sum_{j=1}^n(\beta_{jl_j}-\bar\beta_j)\le Cn\,g_*(w)+\sum_{j=1}^nm_j'(w).
\end{equation}
For most words $\mathbf l$ much more is true. We define integers $\hat\beta_{jl}$ as follows. If $m_j(w)>Cg_*(w)$, then $\hat\beta_{jl}=0$ for all $l$. Otherwise let $\hat\beta_{jl}$ be the largest integer with $\eta'\hat\beta_{jl}\,g_*(w)\le\beta_{jl}-\bar\beta_j$. Then $\abs{\hat\beta_{jl}}\le C'=C/\eta'+1$, and for fixed $j$ the mean of the $\hat\beta_{jl}$ belongs to $[-1,0]$, because the mean of the $\beta_{jl}-\bar\beta_j$ is $0$. We call $\mathbf l$ \emph{bad} if $\sum_j\hat\beta_{jl_j}>n$. By Hoeffding's inequality \cite[Theorem 2.2.6]{Ve}, applied to $n$ independent uniformly distributed letters $l_j$, there are at most $r^ne^{-n/(2C'^2)}$ bad words. If $\mathbf l$ is not bad, then
\begin{equation}\label{eq:goodwords}
\begin{aligned}
\sum_{j=1}^n(\beta_{jl_j}-\bar\beta_j)&\le\sum_{j=1}^n\bigl(\eta'(\hat\beta_{jl_j}+1)\,g_*(w)+m'_j(w)\bigr)\\
&\le2\eta'n\,g_*(w)+\sum_{j=1}^nm'_j(w).
\end{aligned}
\end{equation}
So if we put
\[
E_n=\sum_{j=1}^n(4\sigma_j+m_j')+2\eta'n\,g_*,
\]
then (d) holds for sufficiently small $\eta'$, and \eqref{eq:mean}, \eqref{eq:expansion} and \eqref{eq:allwords} give the first inequality in (e). If $Y_{\mathbf l}(\lambda)=0$ for all bad words $\mathbf l$, then we can use \eqref{eq:goodwords} instead of \eqref{eq:allwords} and omit $Cn\,g_*(w)$.

\emph{Types.} The bad words at $w$ depend only on finitely many pieces of information about $w$, which we now collect. The index $i$ to which $w$ belongs with respect to the $\theta_j(\varrho_{i'})$ determines the forms $Y_{jl}$ and the functions of which the $\beta_{jl}$ are the values. We call this index together with the integers $\hat\beta_{jl}$ the \emph{type} of $w$ at $j$. It is determined by the order relations between finitely many functions that are linear combinations with rational coefficients of $g_*$ and of functions in $\Lambda(EB_j)$. Here we take for $g_*$ the series in the proof of Lemma~\ref{lem:functions}(a), and consider only places at which it converges; so $g_*(w)$ is a homogeneous function of the numbers $\log\abs c_w$ with $c\in E$, and with $c\in E_0$ if $w\in\Omega_{E_0}$. By transport the types at $j$ form a finite set that does not depend on $j$ and $n$. So for every $n$ there are finitely many sequences $\mathbf t=(\mathbf t_1,\dots,\mathbf t_n)$ of types. Let $\Omega_{\mathbf t}\subset\Omega_E$ be the set of the places of which $\mathbf t$ is the sequence of types. For $w\in\Omega_{\mathbf t}$ the forms $Y_{\mathbf l}=Y_{\mathbf t,\mathbf l}$ and the set of bad words depend only on $\mathbf t$.

For $\lambda\in F^I$ the condition $Y_{\mathbf t,\mathbf l}(\lambda)=0$ consists of few linear equations over $F$. Indeed, there are $0\ne d\in\mathcal O\otimes_{E_0}E_0B$ and $c'$ such that all products $dY(\epsilon_i)$ belong to $V_{c'}\otimes_{E_0}E_0B$, where $Y$ runs through the finitely many possible elements of the dual bases. Then $\prod_j\theta_j(d)\cdot Y_{\mathbf t,\mathbf l}(\lambda)$ is a linear combination of the $\lambda_{\mathbf i}$ with coefficients in $V_{(c'+c_0)n}\otimes_{E_0}F$. We write it in the basis $x^a\omega_k$. Its coordinates are $\delta_0((c'+c_0)n+1)$ linear forms on $F^I$. We call them the \emph{conditions} for $\mathbf t$ and $\mathbf l$. They vanish at $\lambda$ if and only if $Y_{\mathbf t,\mathbf l}(\lambda)=0$. The coefficients of these forms are coordinates of products of $n$ transported elements from a finite list in $V_{c'}\otimes_{E_0}E_0B$. The coordinates of the products $\omega_k\omega_{k'}$ are finitely many elements of $E_0$, and the number of summands grows at most exponentially with $n$. So the logarithms of the coefficients, and the functions $\std^*(X)$ for all conditions $X$, are bounded by a sum of $n$ transports of one function, $n$ times a function over $E_0$, and $\chi\cdot O(n)$. This gives (c), because the sets $\mathcal X_w$ will consist of conditions.

\emph{Counting.} Two places with the same restriction to $F$ cannot be distinguished by conditions over $F$. So we have to impose the conditions for all types that occur above one absolute value of $F$. We claim that there is a polynomial $p$ such that for every absolute value $v$ on $F$, trivial or not, there are at most $p(n)$ sequences of types of places $w\in\Omega_E$ whose restriction to $F$ is equivalent to $v$, that is, a power of $v$. A type does not change if $g_*(w)$ and all numbers $\log\abs f_w$ are multiplied by the same positive constant, so we may assume that $w$ extends $v$. All functions that decide on the types are obtained by rational linear combinations, maxima and minima from $g_*$ and from functions $\log\abs f$, where $f$ belongs to a set $\mathcal F\subset V_{c'}\otimes_{E_0}F$ of $O(n)$ elements, if $c'$ is large enough. The dimension of $V_{c'}\otimes_{E_0}F$ over $F$ does not depend on $n$. If $v$ is nontrivial on $E_0$, then the number $g_*(w)$ is determined by $v$, otherwise we treat it as a variable.

Let $v$ be non-Archimedean. Among the bases of the span of $\mathcal F$ that consist of elements of $\mathcal F$ choose $f_1,\dots,f_k$ such that $\abs{\det(f_1,\dots,f_k)}_v/\prod_i\abs{f_i}_w$ is maximal, where the determinant refers to a fixed basis of the span. If $f=\sum_id_if_i\in\mathcal F$, then replacing $f_i$ by $f$ shows $\abs{d_i}_v\abs{f_i}_w\le\abs f_w$. Hence $\log\abs f_w=\max_i(\log\abs{d_i}_v+\log\abs{f_i}_w)$. There are polynomially many choices of the basis. For a fixed basis the types are determined by the signs of $O(n)$ affine functions of the boundedly many real variables $\log\abs{f_i}_w$ and, possibly, $g_*(w)$. The number of sign patterns of $O(n)$ affine functions on a real vector space of fixed dimension is bounded by a polynomial in $n$ \cite[(3.2)]{BPR}.

Let $v$ be Archimedean, and let $z_1,\dots,z_k\in\C$ be the values at $w$ of a fixed basis of $V_{c'}$ over $E_0$. If we multiply by a common denominator of the rational coefficients and exponentiate, then the order relations become signs of $O(n)$ polynomials of bounded degree in the real and imaginary parts of the $z_i$. These polynomials are linear combinations of a fixed number of monomials, so the number of sign patterns is again bounded by a polynomial in $n$. This proves the claim.

\emph{The sets $\mathcal X_w$.} Let $\mathcal X$ be the set of all conditions for $\mathbf t$ and $\mathbf l$, where $\mathbf t$ is such that $\Omega_{\mathbf t}\setminus\Omega_{E_0}$ is not a null set, and $\mathbf l$ is bad for $\mathbf t$. By Lemma~\ref{lem:gauss}(a) almost all places in $\Omega_E\setminus\Omega_{E_0}$ are trivial on $F$, so there are at most $p(n)$ such $\mathbf t$. For the places in $\Omega_{E_0}$ consider the map from $\Omega_F$ to $\R^{F^\times}$ that sends $w$ to $(\log\abs c_w/g_F(w))_{c\in F^\times}$, and disintegrate the finite measure $g_F\nu$ along this map. Let $\Omega'_{\mathbf t}$ be the union of all fibers in which $\Omega_{\mathbf t}\cap\Omega_{E_0}$ has positive conditional measure. This is an $F$-set, and it contains almost all of $\Omega_{\mathbf t}\cap\Omega_{E_0}$. Two places in one fiber have equivalent restrictions to $F$. So almost every place belongs to $\Omega'_{\mathbf t}$ for at most $p(n)$ sequences $\mathbf t$. For $w\in\Omega_{E_0}$ let $\mathcal X_w$ be the set of all conditions for $\mathbf t$ and $\mathbf l$ such that $w\in\Omega'_{\mathbf t}$ and $\mathbf l$ is bad for $\mathbf t$. Then (a) holds, and (b) holds with $\gamma_n=p(n)\,\delta_0((c'+c_0)n+1)\,e^{-n/(2C'^2)}$. For almost every $w\in\Omega_E$ the set $\mathcal X_w$ contains all conditions for the sequence of types of $w$ itself and all bad $\mathbf l$. This proves the last statement in (e).
\end{proof}

\subsection{The new linear map}\label{sub:newmap}

Now we prove Theorem~\ref{thm:estimate}. We construct a vector space $P$ over $F=E_0M$ with an adelic norm $\tilde N$ and a linear map $\tilde u$, to which we can apply the induction hypothesis, because the transcendence degree of $E_0$ is $q-1$. The space $P$ consists of the vectors in the tensor product of the $n$ copies of $W$ whose coordinates are functions of degree at most $D$ on the curve and which satisfy the conditions $\mathcal X$ of Lemma~\ref{lem:good}. These conditions cost almost nothing of the dimension. We verify the assumptions of the theorem for the new data (Lemma~\ref{lem:hypotheses}), and then we show that $h_{\tilde N}(\tilde u)+\cov(\tilde N)/\dim P$ is not much larger than $n(h_N(u)+\cov(N)/r)$. Here the covolume of $N$ at the places that are nontrivial on $E$ appears in the estimate of $h_{\tilde N}(\tilde u)$ (Lemma~\ref{lem:upper}), and the rest of $\cov(N)$ in the estimate of $\cov(\tilde N)$ (Lemma~\ref{lem:lowercov}). So the lower bound for $\tilde u$, divided by $n$, gives the lower bound for $u$.

We fix $\eta>0$ and $D\ge0$, and let $s=\delta_0(D+c_0)$ as in (T2). Let $\tilde u_1,\dots,\tilde u_r$ and $\kappa$ be as in Lemma~\ref{lem:lift} for these $s,\eta$. Let $\mathcal U$ be the finite set of the $EB$-linear maps $W\to K_{0J}$ that send $\epsilon_1,\dots,\epsilon_r$ to the coefficients of $t^m$ in $\tilde u_1,\dots,\tilde u_r$, for $0\le m\le s$; so $u\in\mathcal U$. For these data and $\eta$ let $C$, $G$ and, for every $n$, the sets $\mathcal X_w$, $\mathcal X$ and the functions $E_n,H_n$ be as in Lemma~\ref{lem:good}. In all following estimates $\eta$ and $D$ are fixed, and $o(n)$ and $o(1)$ refer to $n\to\infty$.

Put $Q=\bigcap_{X\in\mathcal X}\ker X\subset F^I$. By Lemma~\ref{lem:good}(b) its codimension is at most $\gamma_nr^n$. For large $n$ we consider the vector space
\[
P=V_D\otimes_{E_0}Q\subset(E\otimes_{E_0}F)^I\subset(EM)^I
\]
over $F=E_0M$. We denote by $e_1,\dots,e_\delta$ the basis of $V_D$ that consists of the $x^a\omega_k$; so $\delta=\delta_0(D+1)$. Every $\lambda\in P$ has the form $\lambda=\sum_{k=1}^\delta e_k\lambda^{(k)}$ with unique $\lambda^{(k)}\in Q$.

\emph{The norm.} We define an adelic norm $\tilde N$ on $P$ over $F$. By Lemma~\ref{lem:gauss}(a), $\Omega_F$ is the union of two kinds of places.
\begin{itemize}
\item Let $w\in\Omega_{E_0}$. For $0\ne\lambda\in Q$ let $\std''_w(\lambda)$ be the value of the quotient norm of $\std_w$ at the class of $\lambda$ in $Q/(Q\cap Q_w)$, and $-\infty$ if $\lambda\in Q_w$. We put $q_w(\lambda)=\max(\std_w(\lambda),\std_w''(\lambda)+Cn\,g_*(w))$ if $w$ is non-Archimedean, and $q_w(\lambda)=\frac12\log(e^{2\std_w(\lambda)}+e^{2(\std_w''(\lambda)+Cn\,g_*(w))})$ if $w$ is Archimedean. Let $\tilde N_w=\std_{e,w}\otimes q_w$, so for non-Archimedean $w$ we have $\tilde N_w(\lambda)=\max_kq_w(\lambda^{(k)})$.
\item If $w$ is trivial on $E$ and nontrivial on $F$, then let $\tilde N_w(\lambda)=N^{(n)}_w(\lambda)$ be the value of the tensor product of the norms $N_j$ at $\lambda\in(EM)^I$. By Lemma~\ref{lem:places}(b), $w$ is nontrivial on at most one of the fields $EB_j$, for almost every $w$. If $w$ is trivial on $EB_{j'}$, then $N_{j',w}$ is the standard norm. So either $\tilde N_w(\lambda)=\std_w(\lambda)$, or there is one $j$ such that $\tilde N_w(\lambda)$ is the maximum of $N_{j,w}(\lambda_{\mathbf i'})$ over all $\mathbf i'\in\{1,\dots,r\}^{\{1,\dots,n\}\setminus\{j\}}$, where $\lambda_{\mathbf i'}\in W_j\otimes_{EB_j}EM$ is the vector whose coordinates are the $\lambda_{\mathbf i}$ for the $r$ tuples $\mathbf i$ that extend $\mathbf i'$.
\end{itemize}
The values of $\tilde N$ are functions over $F$. In the second case this holds because by Lemma~\ref{lem:gauss}(b) all functions over $EM$ are functions over $F$ on this set of places. By the same lemma and \eqref{eq:matrixnorm} there are orthogonal bases. Let $b_0\in L^1(EB)$ with $\abs{N-\std_\epsilon}\le b_0$. Then $\tilde N$ differs from the standard norm on $V_D\otimes_{E_0}F^I$ by at most $Cn\,g_*+\chi$ at the places of the first kind, and by at most $\sum_jb_{0,j}$ at those of the second kind. So $\tilde N$ is an adelic norm.

\emph{The map.} The value of $u_1\otimes\dots\otimes u_n$ at a vector $\lambda\ne0$ in $P$ is not zero. But by assumption (i) of the theorem the new map has to be injective even over the larger field $AM$, and then the coordinates of $\lambda$, which are functions on the curve with coefficients in $AM$, can vanish at the point of the curve that belongs to the embedding $E\subset A$. So we expand along the curve. One of the first $s+1$ Taylor coefficients $z_0(\lambda),\dots,z_s(\lambda)$ is not zero, but we do not know which one. Therefore we multiply them by elements $y_0,\dots,y_s$ that are linearly independent over all fields in question, and take the sum.

Since $r\ge2$, we can choose for $J_0$ a union of so many consecutive copies of $J$ that, by Lemma~\ref{lem:tensor}(b), there are products $y_0,\dots,y_s\in K_{0J_0}$ of transports of the elements $u(\epsilon_i)$ that are linearly independent over $AK_{J_0}$. We may assume that $y_0,\dots,y_s$ do not depend on $n$. For $\lambda\in P$ and $m\le s$ let $z_m(\lambda)\in U_n$ be the coefficient of $t^m$ in
\[
\sum_{\mathbf i\in I}\mathrm T(\lambda_{\mathbf i})\prod_{j=1}^n\tilde u_{j,i_j}(t),\qquad\text{and let}\qquad\tilde u(\lambda)=\sum_{m=0}^sy_mz_m(\lambda).
\]
Here $\tilde u_{j,i}=\theta_j(\tilde u_i)$. The map $\tilde u\colon P\to U_n$ is $F$-linear.

\begin{lemma}\label{lem:hypotheses}
The data $E_0$, $J_0\cup\dots\cup J_n$, $(P,\tilde N)$ and $\tilde u$ satisfy the assumptions \textup{(i)} and \textup{(ii)} of Theorem~\textup{\ref{thm:estimate}}.
\end{lemma}

\begin{proof}
(i) Let $0\ne\lambda\in P\otimes_FAM=V_D\otimes_{E_0}Q\otimes_FAM\subset(V_D\otimes_{E_0}AM)^I$. The extensions of $\tilde u$ and $z_m$ to this space are given by the same formulas, with $\mathrm T\colon V_D\otimes_{E_0}AM\to(AM)[[t]]$. By (T2) there is a smallest $m\le s$ such that the vector $\lambda'$ of the coefficients of $t^m$ in $\mathrm T(\lambda_{\mathbf i})$, $\mathbf i\in I$, is not zero. Since $\tilde u_{j,i}(0)=u_j(\epsilon_{ji})$, we have $z_m(\lambda)=\sum_{\mathbf i}\lambda'_{\mathbf i}\prod_ju_j(\epsilon_{ji_j})$ with $\lambda'_{\mathbf i}\in AM$. By assumption (i) for $u$ the elements $u_j(\epsilon_{j1}),\dots,u_j(\epsilon_{jr})$ are linearly independent over $AB_j$. So $z_m(\lambda)\ne0$ by Lemma~\ref{lem:tensor}(b), where we use the one-element family $1$ for $J_0$. All $z_{m'}(\lambda)$ lie in the compositum of $K_{0,J_1\cup\dots\cup J_n}$ and $M$. By Lemma~\ref{lem:tensor}(a) the $y_{m'}$ are linearly independent over this compositum. So $\tilde u(\lambda)\ne0$.

(ii) Let $w$ be trivial on $E_0$ and $M$. We may assume that $w$ is nontrivial on $F$, so it is trivial on $E$, and all $B_j$ are contained in $M$. By assumption (ii) for $N_j$ the values of $N_{j,w}$ belong to $\log\abs{(EB_j)^\times}_w$. By Lemma~\ref{lem:gauss}(b) $\log\abs{(EM)^\times}_w=\log\abs{F^\times}_w$. So $\tilde N_w$ has its values in this group.
\end{proof}

\begin{lemma}\label{lem:upper}
We have
\[
h_{\tilde N}(\tilde u)\le n\Bigl(h_N(u)+\frac1r\int_{\Omega_E}\cov_w(N;\epsilon)\,d\nu(w)+2\eta\Bigr)+o(n).
\]
\end{lemma}

\begin{proof}
We estimate $\log\abs{\tilde u(\lambda)}_w-\tilde N_w(\lambda)$ for $0\ne\lambda\in P$. Let $\mathcal Y=\log\max(1,\abs{y_0},\dots,\abs{y_s})$; the integral of $\mathcal Y$ does not depend on $n$. We show that for almost every place $w$ that is trivial on $E$
\begin{equation}\label{eq:trivial}
\log\abs{\tilde u(\lambda)}_w\le\tilde N_w(\lambda)+\sum_{j=1}^n\bigl(N^*_{j,w}(u_j)+\kappa_j(w)\bigr)+\mathcal Y(w).
\end{equation}
Such a place is non-Archimedean. Suppose first that $w$ is trivial on $F$. Then $\tilde N_w(\lambda)=0$. The coefficients of the $\mathrm T(\lambda_{\mathbf i})$ are sums of products of elements of $E$ and $F$ and have absolute value at most $1$, and Lemma~\ref{lem:lift}(a) applies to all $j$. This gives \eqref{eq:trivial}. If $w$ is nontrivial on $F$ and trivial on all $E_0B_j$, then $\tilde N_w(\lambda)=\std_w(\lambda)$. By (T1) the logarithms of the absolute values of the coefficients of the $\mathrm T(\lambda_{\mathbf i})$ are at most $\std_w(\lambda)$, and we argue in the same way. In the remaining case there is one $j$ such that $w$ is nontrivial on $E_0B_j$. For fixed $\mathbf i'$ we first sum over $i_j$. We consider the coefficients of $t^0,\dots,t^s$ in $\sum_{i_j}\mathrm T(\lambda_{\mathbf i})\tilde u_{j,i_j}(t)$. By Lemma~\ref{lem:lift}(b), applied with $F'=F$, the logarithms of their absolute values are at most $\tilde N_w(\lambda)+N^*_{j,w}(u_j)+\kappa_j(w)$. Then we multiply by the $\tilde u_{j',i_{j'}}(t)$ for $j'\ne j$, for which Lemma~\ref{lem:lift}(a) holds, and sum over $\mathbf i'$. This proves \eqref{eq:trivial}.

Now let $w\in\Omega_E$. For $m\le s$ and $k\le\delta$ consider the functions $\log\max(1,\abs{\mathrm T_m(e_k)})$, and let $\psi$ be their maximum. It belongs to $L^1(E)$ and does not depend on $n$. The element $z_m(\lambda)$ is the sum, over all $(m_0,\dots,m_n)$ with $m_0+\dots+m_n=m$ and all $k\le\delta$, of
\[
\mathrm T_{m_0}(e_k)\,(v_1\otimes\dots\otimes v_n)(\lambda^{(k)}),
\]
where $v_j\in\theta_j(\mathcal U)$ sends $\epsilon_{ji}$ to the coefficient of $t^{m_j}$ in $\tilde u_{j,i}$. The number of these summands is bounded by a polynomial in $n$, because $m\le s$. We have $v_j=u_j$ for all $j$ outside of a set of at most $s$ elements. Let $G^{\max}(w)$ be the sum of the $s$ largest ones of the numbers $G_1(w),\dots,G_n(w)$. We claim that for all these summands
\begin{equation}\label{eq:claim}
\begin{aligned}
\log\bigl|(v_1\otimes\dots\otimes v_n)(\lambda^{(k)})\bigr|_w\le\tilde N_w(\lambda)&+\sum_{j=1}^n\bigl(N^*_{j,w}(u_j)+\tfrac1r\cov_w(N_j;\epsilon_j)\bigr)\\
&+E_n(w)+G^{\max}(w)+\chi(w)\log2 .
\end{aligned}
\end{equation}
If $w\notin\Omega_{E_0}$, then for almost all $w$ the restriction of $w$ to $F$ is trivial. So $\tilde N_w(\lambda)=0$ and $\std_w(\lambda^{(k)})=0$ if $\lambda^{(k)}\ne0$. Since $\lambda^{(k)}\in Q=Q_w$, the claim follows from Lemma~\ref{lem:good}(e). Let $w\in\Omega_{E_0}$. We write $\lambda^{(k)}=\lambda'+\lambda''$, where $\lambda'\in Q\cap Q_w$ and $\lambda''$ belongs to an orthogonal complement of $Q\cap Q_w$ in $Q$ for $\std_w$ (after extension to $\C$ if $w$ is Archimedean). Then $\std_w(\lambda')\le\std_w(\lambda^{(k)})\le\tilde N_w(\lambda)$ and $\std_w(\lambda'')+Cn\,g_*(w)=\std''_w(\lambda^{(k)})+Cn\,g_*(w)\le\tilde N_w(\lambda)$. We apply Lemma~\ref{lem:good}(e) to $\lambda'$, without the summand $Cn\,g_*(w)$, and to $\lambda''$. This proves the claim.

Since the $G_j$ are transports of one function and $g_*>0$ on $\Omega_E$, we have for every $C''>0$
\[
\frac1n\int_{\Omega_E}G^{\max}\le\frac{sC''}n\int g_*+\int_{\Omega_E}\max(0,G_1-C''g_*),
\]
and the last integral tends to $0$ as $C''\to\infty$. So $\int_{\Omega_E}G^{\max}=o(n)$. We integrate \eqref{eq:trivial} and \eqref{eq:claim}, and we use Lemma~\ref{lem:good}(d) and $\int\kappa_j\le\eta$. The functions $\mathcal Y$ and $\psi$ and the Archimedean contributions of the numbers of summands have integrals $O(\log n)$.
\end{proof}

\begin{lemma}\label{lem:lowercov}
If $D$ is sufficiently large with respect to $\eta$, then
\[
\frac{\cov(\tilde N)}{\dim P}\le n\Bigl(\frac1r\int_{\mathcal V}\cov_w(N;\epsilon)\,d\nu(w)+\eta\Bigr)+o(n).
\]
\end{lemma}

\begin{proof}
Let $d_Q$ be the codimension of $Q$ in $F^I$, and let $f$ be a basis of $F^I$ that consists of a basis $f'$ of $Q$ and vectors on which $d_Q$ linearly independent elements $X_1,\dots,X_{d_Q}$ of $\mathcal X$ are $0$ or $1$ as in Lemma~\ref{lem:cov}(e). Let $\alpha\in F^\times$ be the determinant that expresses $f$ by the standard basis of $F^I$. We use the bases $e\otimes f'$ of $P$ and $e\otimes f$ of $V_D\otimes_{E_0}F^I$, and write $\cov_w$ without the basis.

Let $w\in\Omega_{E_0}$. By Lemma~\ref{lem:cov}(e) and Lemma~\ref{lem:good}(c), $\cov_w(\std|_{Q})\le\log\abs\alpha_w+d_QH_n(w)$. We compute $\cov_w(q_w)$ with a basis that is orthogonal for $\std_w$ and contains a basis of $Q\cap Q_w$. Since $Q_w$ has a codimension of at most $\gamma_nr^n$, we get $\cov_w(q_w)\le\cov_w(\std|_{Q})+\gamma_nr^n(Cn\,g_*(w)+\chi(w))$. Hence
\[
\cov_w(\tilde N)=\delta\,\cov_w(q_w)\le\delta\bigl(\log\abs\alpha_w+d_QH_n(w)+\gamma_nr^n(Cn\,g_*(w)+\chi(w))\bigr).
\]

Let $w$ be trivial on $E$ and nontrivial on $F$. Let $b_0\in L^1(EB)$ with $\abs{N-\std_\epsilon}\le b_0$. Then $\abs{N_w^{(n)}-\std_w}\le\sum_jb_{0,j}(w)$. We apply Lemma~\ref{lem:cov}(e) to the norm $N^{(n)}_w$ on $V_D\otimes F^I$ and the $\delta d_Q$ linear forms $e_k^*\otimes X_i$. The result is
\[
\cov_w(\tilde N)\le\cov_w\bigl(N^{(n)}|_{V_D\otimes F^I}\bigr)+\delta d_Q\Bigl(H_n(w)+\sum_{j=1}^nb_{0,j}(w)\Bigr).
\]
In the first summand on the right we replace the basis $e\otimes f$ by the product of $e$ with the standard basis; this gives the summand $\delta\log\abs\alpha_w$. If $w$ is trivial on all fields $E_0B_j$, then $N^{(n)}_w$ is the standard norm, and nothing else remains. If $w$ is vertical for $B_j$, then $(V_D\otimes F^I,N^{(n)}_w)$ is an orthogonal sum of $r^{n-1}$ copies of $(V_D\otimes F^r,N_{j,w})$, and this is the extension from $E_0B_j$ to $F$ of the norm in Lemma~\ref{lem:vertical} for the $j$-th copy, by Lemma~\ref{lem:gauss}(b) and \eqref{eq:matrixnorm}. We integrate, using Lemma~\ref{lem:vertical}, $\int\log\abs\alpha=0$ and the fact that $\alpha$ is a unit at the places outside $\Omega_F$. For large $D$ we get
\[
\cov(\tilde N)\le r^{n-1}\delta n\Bigl(\int_{\mathcal V}\cov_w(N;\epsilon)\,d\nu(w)+\eta\Bigr)+\delta\,O\bigl((d_Q+\gamma_nr^n)n\bigr).
\]
Since $d_Q\le\gamma_nr^n$ and $\dim P=\delta(r^n-d_Q)$, the claim follows after division by $\dim P$, because $\gamma_nn\to0$.
\end{proof}

\begin{proof}[End of the proof of Theorem~\textup{\ref{thm:estimate}}]
The transcendence degree of $E_0$ over $K$ is $q-1$. By Lemma~\ref{lem:hypotheses} we can apply the induction hypothesis to $E_0$, $(P,\tilde N)$ and $\tilde u$. Since $\dim P\le\delta r^n$, it says
\[
h_{\tilde N}(\tilde u)+\frac{\cov(\tilde N)}{\dim P}\ge-\tfrac32\,\rho\,(n\log r+\log\delta).
\]
The places outside $\Omega_E\cup\mathcal V$ do not contribute to $\cov(N)$, because $N_w=\std_{\epsilon,w}$ there. So $\cov(N)$ is the sum of the integrals of $\cov_w(N;\epsilon)$ over $\Omega_E$ and $\mathcal V$. We insert Lemmas~\ref{lem:upper} and~\ref{lem:lowercov}, divide by $n$ and let $n$ tend to infinity. The result is
\[
h_N(u)+\frac1r\cov(N)+3\eta\ge-\tfrac32\,\rho\log r .
\]
Since $\eta>0$ was arbitrary, the theorem follows.
\end{proof}

\section{Amalgamation}\label{sec:amalgamation}

Let $U=K_{\{0,1\}}$, $V=K_{\{-1,0\}}$ and $B=K_{\{1\}}$, and let $D=AB\subset U$. (In this section $D$ always denotes this field, and not a degree as in Sections~\ref{sec:mixed} and~\ref{sec:estimate}.) By Proposition~\ref{prop:symmetry} there is an embedding $D\to V$ that is the identity on $A$, extends the transport $K_{\{1\}}\to K_{\{-1\}}$, and preserves heights. We regard $D$ as a common subfield of $U$ and $V$.

\begin{theorem}\label{thm:amalgamation}
There are a model of $\GVF_e$ and embeddings of the globally valued fields $U$ and $V$ into it that agree on $D$.
\end{theorem}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}} from Theorem~\textup{\ref{thm:amalgamation}}]
Suppose that a formula $\varphi(x,y)$ is not stable, and let $L$ be as in Proposition~\ref{prop:EM}. By Theorem~\ref{thm:amalgamation} and since every model of $\GVF_e$ embeds into a model, there are embeddings of $U$ and $V$ into a model $L'$ that agree on $D$. They are elementary, because $U$ and $V$ are models. In $L'$ the tuples $a_0$ in $U$ and $a_0$ in $V$ are identified, and so are $b_1$ in $U$ and $b_{-1}$ in $V$. The submodels $U$ and $V$ of $L$ are elementary, too. So $\varphi(a_0,b_1)=\varphi(a_0,b_{-1})$ in $L$. This contradicts Proposition~\ref{prop:EM}(c).
\end{proof}

The rest of this section is the proof of Theorem~\ref{thm:amalgamation}.

\emph{Plan of the proof.} The product formula is the only obstacle to a common extension. If there is no common extension, then there is an obstruction of the following form (Lemmas~\ref{lem:hahnbanach} and~\ref{lem:descent}): an element $\Psi\ne0$ of $U\otimes_DV$ with bounds that are too small, like the bounds $\frac14$, $\frac13$ and $11$ in Section~\ref{sub:heights}. That is, $\log\abs\Psi\le\alpha+\beta$ at all absolute values of all composita of $U$ and $V$ over $D$, where $\alpha$ and $\beta$ are rational combinations of functions $w\mapsto\log\norm x_w$ for tuples $x$ over $U$ and over $V$, respectively, and $\int\alpha+\int\beta<0$. We have to show that such a $\Psi$ does not exist.

Suppose first that $\Psi=f\otimes g$, and that the inequality splits, that is, there is a function $l$ over $D$ with $\log\abs f\le\alpha+l$ and $\log\abs g\le\beta-l$. The product formula in $U$ and in $V$ says $\int\log\abs f=\int\log\abs g=0$. So $0\le\int\alpha+\int\beta$, a contradiction.

Now let $\Psi=\sum_{i\le r}f_i\otimes g_i$ with the smallest possible $r$. Then the function $l$ is replaced by an adelic norm $N$ on $W=D^r$, such that the linear maps $u(\lambda)=\sum_i\lambda_if_i$ and $u'(\lambda')=\sum_i\lambda_i'g_i$ satisfy $h_N(u)\le\int\alpha$ and $h_{N^*}(u')\le\int\beta$, up to small errors. If $D$ were existentially closed, then there would be small vectors for $N$ and for $N^*$, and the product formula for the values of $u$ and $u'$ at these vectors would show that $\int\alpha+\int\beta$ is not much smaller than $0$. The field $D$ is not existentially closed. But Theorem~\ref{thm:estimate} gives the same lower bounds for $h_N(u)$ and $h_{N^*}(u')$ without small vectors. Since $\cov(N^*)=-\cov(N)$, the covolumes cancel in the sum of the two inequalities, and the result is $-3\rho\log r\le\int\alpha+\int\beta$, up to small errors.

This is not yet a contradiction. We remove the error $3\rho\log r$ by a second kind of repetition: we replace $\Psi$ by its powers $\Psi^m$. Then $\int\alpha+\int\beta$ is multiplied by $m$, but the rank of $\Psi^m$ grows only like a power of $m$, so the error grows only like $\log m$.

\subsection{The obstruction}\label{sub:obstruction}

The algebraic closures of $D$ in $U$ and in $V$ are isomorphic over $D$. We choose an isomorphism, without any condition on heights, and denote the identified field by $\overline D$. The proof works for every choice. So it will also show that the heights of $U$ and $V$ are invariant under all automorphisms of $\overline D$ over $D$; compare Example~\ref{ex:fail}. Let $\mathcal W$ be the field of fractions of $U\otimes_{\overline D}V$; this ring is a domain, because $\overline D$ is algebraically closed. If $\mathcal W$ has a global height with Archimedean error at most $e$ that extends the heights of $U$ and $V$, then the theorem holds. We assume that this is not the case.

For a field $F$ let $\Lambda(F)$ now denote the set of the functions $\frac1k(\log\norm x-\log\norm y)$ on the set of \emph{all} absolute values of $F$, with $k\ge1$ and nonzero tuples $x,y$ over $F$. For $F\in\{U,V\}$ and $\alpha\in\Lambda(F)$ we denote by $\int\alpha$ the number $\frac1k(h(x)-h(y))$. This is the integral of the restrictions of $\alpha$ to the places of $L$.

\begin{lemma}\label{lem:hahnbanach}
There are $\Phi\in U\otimes_{\overline D}V$, $\Phi\ne0$, and $\alpha\in\Lambda(U)$, $\beta\in\Lambda(V)$ with $\int\alpha+\int\beta<0$ such that $\log\abs\Phi\le\alpha+\beta$ for every absolute value of $\mathcal W$.
\end{lemma}

\begin{proof}
Every absolute value of $U$ or $V$ extends to $\mathcal W$, so $\Lambda(U)$ and $\Lambda(V)$ are subspaces of $\Lambda(\mathcal W)$. Let $\mathcal H\subset\Lambda(\mathcal W)$ be the space of all functions $\alpha+\beta+q\log\abs\Phi$ with $\alpha\in\Lambda(U)$, $\beta\in\Lambda(V)$, $q\in\Q$ and $\Phi\in\mathcal W^\times$. Suppose first that $\int\alpha+\int\beta\ge0$ whenever such a function is nonnegative. Then $\mathcal I(\alpha+\beta+q\log\abs\Phi)=\int\alpha+\int\beta$ is a well-defined positive linear functional on $\mathcal H$. Every element of $\Lambda(\mathcal W)$ is bounded from above and from below by elements of $\mathcal H$. It suffices to see this for $\log\norm x$ with a nonzero tuple $x$. A lower bound is $\log\abs{x_i}$ with $x_i\ne0$. For an upper bound write $x_i=\frac1d\sum_{l\le m}a_{il}b_{il}$ with $a_{il}\in U$, $b_{il}\in V$. Then
\[
\log\norm x\le\log\norm{(a_{il})}+\log\norm{(b_{il})}-\log\abs d+m\log\norm{(1,2)} .
\]
So $\mathcal I$ extends to a positive $\Q$-linear functional $\Lambda(\mathcal W)\to\R$, by Kantorovich's form of the theorem of Hahn and Banach. In \cite[Theorem 1.2.1]{Ku} it is stated for real vector spaces; the proof, which adds one element after the other, also works over $\Q$. Then $h(x)=\mathcal I(\log\norm x)$ is a global height on $\mathcal W$ that extends the heights of $U$ and $V$, and its Archimedean error is at most $\hgt(2)\le e$, since $\log\norm{x+y}\le\log\norm{(x,y)}+\log\norm{(1,2)}$ \cite[Proposition 7.5]{BDHS}. This was excluded.

So there is a nonnegative function $\alpha+\beta+q\log\abs\Phi$ with $\int\alpha+\int\beta<0$. After multiplication by a positive integer, and if we replace $\Phi$ by a power, we have $\log\abs\Phi\le\alpha+\beta$. It remains to show $\Phi\in U\otimes_{\overline D}V$. There are finitely generated extensions $P\subset U$ and $Q\subset V$ of $\overline D$ such that $\Phi$ belongs to the field of fractions of $P\otimes_{\overline D}Q$. This ring is a localization of the coordinate ring of a product of smooth affine varieties over $\overline D$, so it is a Noetherian normal domain. If $\Phi$ does not belong to it, then there is a prime ideal of codimension one at which $\Phi$ has a pole. The corresponding absolute value is trivial on $P$ and on $Q$. We extend it to $\mathcal W$: a transcendence basis of $U$ over $P$ together with one of $V$ over $Q$ is algebraically independent over the field of fractions of $P\otimes_{\overline D}Q$; we take the Gauss extension with radii $1$, and then any extension to $\mathcal W$. The result is trivial on $U$ and on $V$, so $\alpha+\beta=0$, but $\log\abs\Phi>0$. This is a contradiction.
\end{proof}

We may multiply $\alpha,\beta$ by a positive integer and replace $\Phi$ by a power. So we may assume that
\[
\alpha=\log\norm a-\log\norm{a'},\qquad\beta=\log\norm c-\log\norm{c'}
\]
with nonzero tuples $a,a'$ over $U$ and $c,c'$ over $V$. We now pass to finitely generated fields. \emph{In the rest of this section $\mathbb K$ denotes an algebraically closed field that is complete with respect to a nontrivial absolute value.} We need that generic points are dense.

\begin{lemma}\label{lem:generic}
Let $k$ be a countable subfield of $\mathbb K$, and let $Y$ be an integral affine variety over $k$. The points $y\in Y(\mathbb K)$ for which the homomorphism $k[Y]\to\mathbb K$ is injective are dense in $Y(\mathbb K)$ for the topology of $\mathbb K$.
\end{lemma}

\begin{proof}
We call these points generic. Let $Y'$ be an irreducible component of $Y_{\mathbb K}$. Since $\mathbb K\otimes_kk[Y]$ is flat over $k[Y]$, no nonzero $f\in k[Y]$ vanishes on $Y'$. The set $Y'(\mathbb K)$ is a complete metric space. By Baire's theorem it suffices to show that for a closed subvariety $Z\subsetneq Y'$ the complement of $Z$ is dense in $Y'(\mathbb K)$. Let $z\in Z(\mathbb K)$. Let $\pi\colon Y'\to\mathbf A^d$ be a finite surjective morphism, and let $l\subset\mathbf A^d$ be a line through $\pi(z)$ that is not contained in $\pi(Z)$. By going down there is an irreducible curve in $Y'$ that contains $z$ and is mapped onto $l$. Let $C$ be its normalization. Only finitely many points of $C$ are mapped to $Z$. The curve $C$ is smooth, so a neighborhood of a point of $C(\mathbb K)$ over $z$ is homeomorphic to an open subset of $\mathbb K$, by the inverse function theorem \cite[2.1.1.1 and Proposition 2.1.4]{GGM}. So $z$ is a limit of points outside $Z$.
\end{proof}

\begin{lemma}\label{lem:descent}
There are finitely generated extensions $U_0\subset U$ and $V_0\subset V$ of $D$, which contain the entries of $a,a'$ and of $c,c'$, respectively, and an element $\Psi\in U_0\otimes_DV_0$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\Psi^m\ne0$ for all $m\ge1$.
\item If $U_0\to\mathbb K$ and $V_0\to\mathbb K$ are embeddings that agree on $D$, then the image of $\Psi$ in $\mathbb K$ satisfies $\log\abs\Psi\le\alpha+\beta$, with the values of $\alpha,\beta$ at the induced absolute values.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\Phi=\sum_ix_i\otimes y_i$ with $x_i\in U$, $y_i\in V$. Let $s$ be a finite tuple in $U$ that contains the $x_i$ and the entries of $a,a'$, and let $t$ be a finite tuple in $V$ that contains the $y_i$ and the entries of $c,c'$. The field $D=AB$ is perfect, because $A$ and $B$ are. So there is a finite Galois extension $D_1\subset\overline D$ of $D$ such that the ideals of polynomial relations of $s$ and of $t$ over $\overline D$ are generated by polynomials over $D_1$. Then $\overline D\otimes_{D_1}D_1[s]=\overline D[s]$ is a domain, and the same holds for $t$. Put $U_0=D_1(s)$ and $V_0=D_1(t)$. There is an idempotent $\varepsilon\in D_1\otimes_DD_1$ with $\varepsilon(d\otimes1-1\otimes d)=0$ for $d\in D_1$ and with image $1$ in $D_1$. We put $\Psi=\varepsilon\sum_ix_i\otimes y_i\in U_0\otimes_DV_0$.

(a) The image of $\Psi$ in $\mathcal W$ is $\Phi\ne0$.

(b) If the two embeddings do not agree on $D_1$, then the image of $\varepsilon$ is an idempotent of $\mathbb K$ that is annihilated by a nonzero element, so it is $0$, and there is nothing to show. If they agree on $D_1$, then they define a homomorphism $U_0\otimes_{D_1}V_0\to\mathbb K$, and the image of $\Psi$ is that of $\Phi_1=\sum_ix_i\otimes y_i\in U_0\otimes_{D_1}V_0$. Let $Y$ be the variety over $D_1$ with the coordinate ring $D_1[s]\otimes_{D_1}D_1[t]$. It is integral, and its function field is contained in $\mathcal W$. If a point of $Y(\mathbb K)$ is generic over $D_1$, then it induces an absolute value on this function field. This absolute value extends to $\mathcal W$, so $\log\abs{\Phi_1}\le\alpha+\beta$ at this point. By Lemma~\ref{lem:generic} the generic points are dense. The inequality $\abs{\Phi_1}\,\norm{a'}\,\norm{c'}\le\norm a\,\norm c$ is preserved by limits, so it holds at all points of $Y(\mathbb K)$, in particular at the point that is given by our embeddings. There $a,a',c,c'$ are not zero.
\end{proof}

We fix these data, and we write $\Psi=\sum_{i=1}^{r_1}f_i\otimes g_i$ with $f_i\in U_0$ and $g_i\in V_0$ and with the smallest possible $r_1$. Then $f_1,\dots,f_{r_1}$ are linearly independent over $D$, and so are $g_1,\dots,g_{r_1}$.

\begin{lemma}\label{lem:theta}
There is a function $\zeta\ge0$ on the set of absolute values of $D$ that is a sum of functions $\abs{\log\abs d}$ with $d\in D^\times$ and a multiple of $\log\norm{(1,2)}$ by a nonnegative integer, such that for all embeddings $U_0\to\mathbb K$ and $V_0\to\mathbb K$ and all $i$
\[
\log\abs{f_i}\le\alpha+\zeta,\qquad\log\abs{g_i}\le\beta+\zeta .
\]
Here $\zeta$ is evaluated at the restriction of the absolute value to $D$.
\end{lemma}

\begin{proof}
Let $Y$ be an integral affine variety over $D$ with function field contained in $V_0$ such that all $g_i$ and all entries of $c,c'$ are regular on $Y$ and one entry of $c$ and one of $c'$ have no zeros. Since $D$ is perfect, $\overline D\otimes_DD[Y]$ is reduced. The $g_i$ are linearly independent over $\overline D$ in this ring. So there are points $y_1,\dots,y_{r_1}\in Y(\overline D)$ with $\det(g_i(y_j))\ne0$. Let $U_0\to\mathbb K$ be an embedding, and extend its restriction to $D$ to an embedding of $\overline D$. By Lemma~\ref{lem:descent}(b), the inequality $\abs{\sum_if_ig_i(y)}\le e^{\alpha}\norm{c(y)}/\norm{c'(y)}$ holds for all $y\in Y(\mathbb K)$ that are generic over $D$, because such a point extends to an embedding of $V_0$ into a larger field of the same kind. By Lemma~\ref{lem:generic} it holds for all $y\in Y(\mathbb K)$. We take $y=y_1,\dots,y_{r_1}$ and invert the matrix $(g_i(y_j))$. The result is an upper bound for $\log\abs{f_i}-\alpha$ by the logarithms of absolute values of finitely many nonzero elements of $\overline D$ and a multiple of $\log\norm{(1,2)}$. If $d\in\overline D$ is a zero of a polynomial over $D$ with nonzero leading coefficient $d_k$ and constant coefficient $d_0$, then $\bigl|\log\abs d\bigr|$ is bounded by the sum of the $\bigl|\log\abs{d_i/d_k}\bigr|$ and $\bigl|\log\abs{d_i/d_0}\bigr|$ with $d_i\ne0$ and a multiple of $\log\norm{(1,2)}$. The proof for the $g_i$ is the same.
\end{proof}

\subsection{Powers of the obstruction}\label{sub:powers}

For $m\ge1$ let $r_m$ be the rank of $\Psi^m$, that is, the smallest number of summands $f\otimes g$ whose sum is $\Psi^m$. Then $r_m\ge1$, and
\begin{equation}\label{eq:rank}
r_m\le\binom{m+r_1-1}{r_1-1},
\end{equation}
because $\Psi^m$ is a combination of products of monomials of degree $m$ in the $f_i$ and the $g_i$. We fix a representation $\Psi^m=\sum_{i=1}^{r_m}f_i^{(m)}\otimes g_i^{(m)}$. Then the $f^{(m)}_i$ are linearly independent over $D$ and belong to the span of the monomials of degree $m$ in $f_1,\dots,f_{r_1}$, and the same holds for the $g_i^{(m)}$. We apply Theorem~\ref{thm:estimate} to the linear maps that are given by $(f^{(m)}_i)_i$ and by $(g^{(m)}_i)_i$. For this we need norms that are dual to each other and for which both heights are small. The inequality in Lemma~\ref{lem:descent}(b) bounds the values of $\Psi$ at pairs of points, but we need a decomposition of $\Psi^m$ into small summands. The connection is given by the formula for the spectral radius, which holds only in the limit $m\to\infty$. This is sufficient.

\emph{Graded algebras.} We measure an element of $U_0$ by the ways to write it as a combination of products of elements for which we know good bounds. These are the entries $a_k$ of $a$, with $\abs{a_k}\le\norm a$, and the products $f_ia'_k$, for which Lemma~\ref{lem:theta} gives $\abs{f_ia'_k}\le e^{\zeta}\norm a$. The factors $e^\zeta$ enter into the definition as weights. Let $E$ be a field with $K\subset E\subset A$ such that $D_E=EB$ contains the elements $d$ that define $\zeta$; we allow $E=A$, and then $D_E=D$. Let $\mathcal S^E_m\subset U_0$ be the $D_E$-span of all products of $m$ elements of the finite set that consists of the entries $a_k$ of $a$ and of the products $f_ia'_k$. For an absolute value $v$ on $D_E$ and $y\in\mathcal S^E_m$ let $\norm y_{E,v}$ be the infimum of
\[
\max_\nu\abs{c_\nu}_ve^{\zeta(v)s_\nu}
\]
over all representations $y=\sum_\nu c_\nu y_\nu$; if $v$ is Archimedean, then we take the sum over $\nu$ instead of the maximum. Here $c_\nu\in D_E$ and $y_\nu$ is such a product with exactly $s_\nu$ factors of the form $f_ia_k'$; the number $s_\nu$ belongs to the representation, not to the element $y_\nu$. We define $\mathcal T^E_m\subset V_0$ in the same way with the elements $c_k$ and $g_ic'_k$. For $m,m'\ge0$ we use on $\mathcal S^E_m\otimes_{D_E}\mathcal T^E_{m'}$ the norm $\norm\cdot_{E,v}$ that is defined in the same way by representations as sums of tensors $y_\nu\otimes z_\nu$ of such products, with the weights $e^{\zeta(v)(s_\nu+s'_\nu)}$. In degree $0$ all these spaces are $D_E$ with the absolute value $v$. By Lemma~\ref{lem:theta}, for every embedding $U_0\to\mathbb K$ and $y\in\mathcal S_m^E$
\begin{equation}\label{eq:sections}
\abs y\le\norm y_{E,v}\,\norm a^m,
\end{equation}
where $v$ is the restriction to $D_E$: we have $\abs{a_k}\le\norm a$ and $\abs{f_ia_k'}\le e^{\alpha+\zeta}\norm{a'}=e^\zeta\norm a$. The analogous statement holds for $V_0$ and $\mathcal T^E_m$.

Now let $E=A$ and $D_E=D$, and omit $E$ from the notation. For indices $k,k'$ put
\[
\Psi_{kk'}=\sum_{i=1}^{r_1}f_ia'_k\otimes g_ic'_{k'}\in\mathcal S_1\otimes_{D}\mathcal T_1 .
\]

\begin{lemma}\label{lem:spectral}
For every absolute value $v$ on $D$
\[
\limsup_{\mu\to\infty}\ \frac1\mu\log\norm{\Psi_{kk'}^\mu}_v\le0 .
\]
\end{lemma}

\begin{proof}
Let $\mathcal S=\bigoplus_m\mathcal S_mT^m\subset U_0[T]$ and $\mathcal T=\bigoplus_m\mathcal T_mT'^m\subset V_0[T']$. The norms on the spaces $\mathcal S_m\otimes_D\mathcal T_{m'}$ define a submultiplicative seminorm on the ring $\mathcal S\otimes_{D}\mathcal T$, since products of representations are representations; for an element with several bihomogeneous components take the maximum of their norms, or the sum if $v$ is Archimedean. Let $\mathfrak B$ be the completion, a commutative Banach ring. We may assume $\mathfrak B\ne0$. We use Berkovich's formula for the spectral radius \cite[Fact 2.2.2.3]{Tem}. It says that the growth of the norms of the powers of an element of $\mathfrak B$ is determined by the absolute values of its images under all bounded homomorphisms from $\mathfrak B$ to complete fields, as for the ring of continuous functions on a compact space. Precisely, the limit of $\norm{\Psi_{kk'}^\mu}_v^{1/\mu}$ is the maximum of $\abs{\Psi_{kk'}TT'}_\xi$, where $\xi$ runs through the bounded multiplicative seminorms on $\mathfrak B$. Every such $\xi$ is $v$ on $D$. It is given by homomorphisms $\mathcal S\to\mathbb K$ and $\mathcal T\to\mathbb K$ that agree on $D$, for a suitable $\mathbb K$, such that the images of the $a_kT$ and $c_{k'}T'$ have absolute value at most $1$. So we have to show
\begin{equation}\label{eq:spectral}
\abs{\Psi_{kk'}TT'}\le\max_l\abs{a_lT}\cdot\max_l\abs{c_lT'}
\end{equation}
for all pairs of homomorphisms $\mathcal S\to\mathbb K$, $\mathcal T\to\mathbb K$ that agree on $D$. These are the points of $Y(\mathbb K)\times Y'(\mathbb K)$ for two integral affine varieties $Y,Y'$ over $D$. Both sides are continuous. By Lemma~\ref{lem:generic} we may assume that both homomorphisms are injective. Then they extend to embeddings of the fields of fractions of $\mathcal S$ and $\mathcal T$, and, after enlarging $\mathbb K$, to embeddings of $U_0(T)$ and $V_0(T')$. By Lemma~\ref{lem:descent}(b), $\abs\Psi\le\norm a\norm c/(\norm{a'}\norm{c'})$. We multiply by $\abs{a'_kc'_{k'}TT'}$ and obtain \eqref{eq:spectral}.
\end{proof}

\begin{lemma}\label{lem:tensors}
There are functions $\tau_m\ge0$ in $L^1(D)$ with $\int\tau_m=o(m)$ as $m\to\infty$ such that for all $m\ge1$, all products $a'^{\mathbf k}$ of $m$ entries of $a'$ and all products $c'^{\mathbf k'}$ of $m$ entries of $c'$
\[
\log\Bigl\|\sum_{i=1}^{r_m}f^{(m)}_ia'^{\mathbf k}\otimes g_i^{(m)}c'^{\mathbf k'}\Bigr\|_v\le\tau_m(v)
\]
for every place $v$.
\end{lemma}

\begin{proof}
The tensor on the left is $\Psi^m(a'^{\mathbf k}\otimes c'^{\mathbf k'})$, so it is a product of $m$ of the elements $\Psi_{kk'}$. So $\tau_m(v)=\sum_{k,k'}\max_{0\le\mu\le m}\max(0,\log\norm{\Psi_{kk'}^\mu}_v)$ is an upper bound for the left side. By Lemma~\ref{lem:spectral}, $\frac1m\tau_m(v)\to0$ for every $v$. Moreover $\norm{\Psi_{kk'}}_v\le r_1^{\chi(v)}e^{2\zeta(v)}$, so $\frac1m\tau_m$ is bounded by a fixed multiple of $2\zeta+\chi\log r_1$. The $\tau_m$ belong to $L^1(D)$, because they are obtained from functions in $\Lambda(D)$ and Archimedean contributions by countable infima and finite maxima. Dominated convergence gives the claim.
\end{proof}

\subsection{End of the proof}\label{sub:end}

We fix $m$. Theorem~\ref{thm:estimate} is formulated for finitely generated fields $E$, so we have to replace $A$ by such a field. As $E$ runs through an increasing sequence of finitely generated extensions of $K$ with union $A$, the field $D$ is the union of the $D_E$. All $f_i^{(m)}a'^{\mathbf k}$ belong to $\mathcal S^E_m$, and all $g_i^{(m)}c'^{\mathbf k'}$ belong to $\mathcal T_m^E$, if $E$ is large enough. The space $\mathcal S_m\otimes_D\mathcal T_m$ is the direct limit of the spaces $\mathcal S_m^E\otimes_{D_E}\mathcal T_m^E$, so every representation of the tensor in Lemma~\ref{lem:tensors} is defined over some $D_E$. Hence for every place $v$ the norm $\norm\cdot_{E,v}$ of this tensor decreases to the norm $\norm\cdot_v$. By monotone convergence there is $E$, finitely generated over $K$, such that the function
\[
\tau'(v)=\max_{\mathbf k,\mathbf k'}\max\Bigl(0,\log\Bigl\|\sum_{i=1}^{r_m}f^{(m)}_ia'^{\mathbf k}\otimes g_i^{(m)}c'^{\mathbf k'}\Bigr\|_{E,v}\Bigr)
\]
satisfies $\int\tau'\le\int\tau_m+1$. We fix such an $E$.

Let $W$ be a vector space over $D_E$ with a basis $e_1,\dots,e_{r_m}$. Let $u\colon W\to U$ and $u'\colon W^*\to V$ be the linear maps with $u(e_i)=f_i^{(m)}$ and $u'(e_i^*)=g_i^{(m)}$. For $\lambda\in W\setminus0$ and a place $v$ let
\[
\norm\lambda_v=\max_{\mathbf k}\norm{u(\lambda)a'^{\mathbf k}}_{E,v}.
\]
For this norm the map $u$ has a small height by definition. The point of the next lemma is that $u'$ has a small height for the dual norm. This follows from Lemma~\ref{lem:tensors}.

\begin{lemma}\label{lem:duality}
There is an adelic norm $N$ on $W$ over $D_E$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item $h_N(u)\le m\int\alpha$.
\item $h_{N^*}(u')\le m\int\beta+\int\tau'+\rho\log(2r_m)$, where the height is taken in $V$.
\item If $v$ is trivial on $E$ and on $B$, then the values of $N_v$ belong to $\log\abs{D_E^\times}_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $v$ be non-Archimedean. The norm $\norm\cdot_{E,v}$ on $\mathcal S^E_m$ is a quotient of a norm for which finitely many monomials form an orthogonal basis. So it has an orthogonal basis, and $\lambda\mapsto(u(\lambda)a'^{\mathbf k})_{\mathbf k}$ is an isometric embedding of $W$ into a sum of copies of $\mathcal S_m^E$. Hence we can put $N_v(\lambda)=\log\norm\lambda_v$. If $v$ is trivial on $E$ and $B$, then $\zeta(v)$ belongs to the group $\log\abs{D_E^\times}_v$, because $\log\norm{(1,2)}_v=0$. So the monomials have weights in this group, and the construction of orthogonal bases for subspaces and quotients in Section~\ref{sub:norms} shows that all values of $N_v$ belong to it. This proves (c).

Let $v$ be Archimedean. At almost every such place $v$ is the usual absolute value of $\C$ for an embedding $D_E\to\C$, and we consider only these. If we allow complex coefficients $c_\nu$ in the definitions of the norms, then we obtain norms on the complexified spaces, and they extend the given ones, because $D_E$ is dense in $\C$. In particular $\norm\cdot_v$ extends to a norm on $W\otimes\C$. Consider the bases of $W$ whose elements have a norm of at most $1$. There are countably many, and we choose the first one in a fixed enumeration, say $\lambda_1,\dots,\lambda_{r_m}$, for which the absolute value of the determinant with respect to $e_1,\dots,e_{r_m}$ is at least half of the supremum. If we replace $\lambda_i$ by an element $\lambda=\sum_jc_j\lambda_j$ with $\norm\lambda_v\le1$, then the determinant is multiplied by $c_i$; so $\abs{c_i}\le2$. Hence $\frac12\max_i\abs{c_i}\le\norm{\sum_ic_i\lambda_i}_v\le\sum_i\abs{c_i}$ for all $c_i\in\C$, and the Hermitian norm $\sqrt{r_m}\,(\sum_i\abs{c_i}^2)^{1/2}$ lies between $\norm\cdot_v$ and $2r_m\norm\cdot_v$. Let $N_v$ be its logarithm. So in all cases
\begin{equation}\label{eq:john}
\log\norm\lambda_v\le N_v(\lambda)\le\log\norm\lambda_v+\chi(v)\log(2r_m).
\end{equation}
The values of $N$ are functions over $D_E$, because the norms $\norm\cdot_{E,v}$ are defined by infima over countably many representations. It remains to check condition (4) of Definition~\ref{def:norm}. If we fix representations of the elements $f_i^{(m)}a'^{\mathbf k}$, then they give an upper bound for all $\log\norm{e_i}_v$ by a function in $L^1(D_E)$. In the other direction, fix $\mathbf k$ with $a'^{\mathbf k}\ne0$. The coordinates of $\lambda$ with respect to the $e_i$ are the values at $u(\lambda)a'^{\mathbf k}$ of fixed linear forms on $\mathcal S_m^E$. Since $\zeta\ge0$, the norm of such a form is at most the maximum of the absolute values of its values at the finitely many products $y_\nu$.

(a) Let $w$ be a place of $U$ and $v$ its restriction to $D_E$. By \eqref{eq:sections}
\[
\abs{u(\lambda)}_w\norm{a'}^m_w=\max_{\mathbf k}\abs{u(\lambda)a'^{\mathbf k}}_w\le\norm\lambda_v\norm a^m_w ,
\]
so $N_w^*(u)\le m\alpha(w)$.

(b) Let $\ell\in W^*\setminus0$ and let $\norm\ell_v$ be the norm of $\ell$ that is dual to $\norm\cdot_v$. We claim
\begin{equation}\label{eq:dual}
\norm{u'(\ell)c'^{\mathbf k'}}_{E,v}\le e^{\tau'(v)}\norm\ell_v\qquad\text{for all }\mathbf k'.
\end{equation}
We regard $W$ as a subspace of the sum $\bigoplus_{\mathbf k}\mathcal S^E_m$ with the maximum norm, by $\lambda\mapsto(u(\lambda)a'^{\mathbf k})_{\mathbf k}$. The linear form $\ell$ extends to a linear form $(\ell_{\mathbf k})_{\mathbf k}$ on the sum with the same norm: for non-Archimedean $v$ we use an orthogonal complement of $W$, and for Archimedean $v$ we complexify all spaces and use the theorem of Hahn and Banach over $\C$. Let $\mathbf t_{\mathbf k}\in\mathcal S^E_m\otimes_{D_E}\mathcal T_m^E$ be the tensors in the definition of $\tau'$ for the given $\mathbf k'$. Then
\begin{align*}
\sum_{\mathbf k}(\ell_{\mathbf k}\otimes1)(\mathbf t_{\mathbf k})&=\sum_{i}\Bigl(\sum_{\mathbf k}\ell_{\mathbf k}(f_i^{(m)}a'^{\mathbf k})\Bigr)g_i^{(m)}c'^{\mathbf k'}\\
&=\sum_i\ell(e_i)\,u'(e_i^*)\,c'^{\mathbf k'}=u'(\ell)c'^{\mathbf k'} .
\end{align*}
We apply $\ell_{\mathbf k}\otimes1$ to a representation of $\mathbf t_{\mathbf k}$ by products, and see that $\norm{(\ell_{\mathbf k}\otimes1)(\mathbf t_{\mathbf k})}_{E,v}\le\norm{\ell_{\mathbf k}}\,\norm{\mathbf t_{\mathbf k}}_{E,v}$. For non-Archimedean $v$ the norm $\norm\ell_v$ is the maximum of the $\norm{\ell_{\mathbf k}}$, and for Archimedean $v$ it is their sum. This proves \eqref{eq:dual}. Now let $w$ be a place of $V$ and $v$ its restriction to $D_E$. By \eqref{eq:dual} and the analogue of \eqref{eq:sections} for $V_0$
\[
\abs{u'(\ell)}_w\norm{c'}_w^m=\max_{\mathbf k'}\abs{u'(\ell)c'^{\mathbf k'}}_w\le e^{\tau'(v)}\norm\ell_v\norm c_w^m .
\]
By \eqref{eq:john}, $\log\norm\ell_v\le N_v^*(\ell)+\chi(v)\log(2r_m)$. We integrate and obtain (b).
\end{proof}

\begin{proof}[End of the proof of Theorem~\textup{\ref{thm:amalgamation}}]
The data $E$, $J=\{1\}$, $(W,N)$ and $u$ satisfy the assumptions of Theorem~\ref{thm:estimate}: the $f_i^{(m)}$ are linearly independent over $D=AB$, and (ii) is Lemma~\ref{lem:duality}(c). The same is true for $E$, $J=\{-1\}$, $(W^*,N^*)$ and $u'$. The heights of $U$ and $V$ agree on $D_E$, so $\cov(N^*)=-\cov(N)$ by Lemma~\ref{lem:cov}(b), no matter in which of the two fields we compute. We add the two inequalities and use Lemma~\ref{lem:duality}. The result is
\begin{align*}
-3\,\rho\log r_m&\le h_N(u)+h_{N^*}(u')\\
&\le m\Bigl(\int\alpha+\int\beta\Bigr)+\int\tau_m+1+\rho\log(2r_m).
\end{align*}
By \eqref{eq:rank} we have $\log r_m=O(\log m)$, and $\int\tau_m=o(m)$ by Lemma~\ref{lem:tensors}. Since $\int\alpha+\int\beta<0$, this is a contradiction for large $m$.
\end{proof}

\section{Definably closed fields}\label{sec:minkowski}

The amalgamation in Section~\ref{sec:amalgamation} is possible over the special field $D=AB$. Over which subfields can we always amalgamate two models? Not over all of them: in the example with $H(s,p)$ in Section~\ref{sub:result} the heights on $\Q(s,p)$ agree, but the values of a formula at $(s,p)$ do not. Hrushovski conjectured which information is missing. A vector space with a norm has a largest subspace for which the covolume divided by the dimension is as small as possible. For the lattice with the condition $12\mid x-5y$ in Example~\ref{ex:lattice}, this is the line over $\Q$ that is spanned by the shortest vector $(2,-2)$, because its length $\sqrt8$ is smaller than $\sqrt{12}$. If the norm depends on parameters, then the subspace is a function of the parameters, a \emph{Minkowski function}. The slides \cite[pp.~18--19]{Hr18} define these functions in the non-Archimedean case and state the conjecture: ``These generate the model-theoretic definable closure. Moreover [the theory of all existentially closed globally valued fields] admits quantifier-elimination in a language with Minkowski functions.''

We prove a form of this conjecture for the formulas of our language, which do not contain Minkowski functions (Theorem~\ref{thm:closed}). The proof is that of Section~\ref{sec:amalgamation}, with a simple argument on slopes in place of the main estimate.

In this section all globally valued fields are countable, and in characteristic $0$ they contain $\sqrt{-1}$. Let $F\subset M$ be such fields, and let $N$ be an adelic norm over $F$ on a vector space $W\ne0$. By Lemma~\ref{lem:functions}(c), whose proof also works for subfields of two different fields, the space $L^1(F)$ depends only on the height on $F$, and Definition~\ref{def:norm} consists of conditions on countably many functions in this space. So adelic norms over $F$ and their covolumes do not depend on the larger field in which $F$ lies. We extend $N$ to $W\otimes_FM$. The \emph{slope} of a subspace $W'\ne0$ of $W\otimes_FM$ is $\cov(W')/\dim W'$, where $\cov(W')=\cov(N|_{W'})$; we put $\cov(0)=0$. Let $\mu_M(N)$ be the infimum of all these slopes. It is finite: if $\abs{N-\std_e}\le b\in L^1(F)$, then the slopes are at least $-\int b$ by Lemma~\ref{lem:cov}(c), because the covolume of a subspace for $\std_e$ is at least the height of a nonzero tuple of minors, and so it is not negative.

\begin{lemma}[Harder and Narasimhan]\label{lem:HN}
Among the subspaces of $W\otimes_FM$ of slope $\mu_M(N)$ there is one that contains all others. We denote it by $W_{\max}^M(N)$.
\end{lemma}

\begin{proof}
For two subspaces $W',W''$ the isomorphism $W'/(W'\cap W'')\to(W'+W'')/W''$ does not increase the quotient norms. So by Lemma~\ref{lem:cov}(c) and (d)
\begin{equation}\label{eq:submodular}
\cov(W'+W'')+\cov(W'\cap W'')\le\cov(W')+\cov(W'').
\end{equation}
Put $\mu=\mu_M(N)$, and let $d$ be the largest number such that $\mu$ is the infimum of the slopes of the subspaces of dimension $d$. There is $\eps>0$ such that the slopes in dimensions greater than $d$ are at least $\mu+2\eps$. If $W'\ne W''$ had dimension $d$ and slopes less than $\mu+\eps$, then for the dimension $d'>d$ of $W'+W''$ we would get $\cov(W'+W'')<2d(\mu+\eps)-(2d-d')\mu<d'(\mu+2\eps)$ by \eqref{eq:submodular}, a contradiction. So there is exactly one subspace $W_1$ of dimension $d$ with a slope less than $\mu+\eps$, and its slope is $\mu$. If $W'$ also has the slope $\mu$, then the slope of $W'+W_1$ is at most $\mu$ by \eqref{eq:submodular}, so its dimension is at most $d$, and $W'\subset W_1$.
\end{proof}

\begin{definition}\label{def:minkowski}
The field $F$ is \emph{closed under Minkowski functions} in $M$ if for every adelic norm $N$ over $F$ the subspace $W_{\max}^M(N)$ is defined over $F$, that is, if it has a basis in $W$.
\end{definition}

\begin{example}\label{ex:line}
Let $\rho=0$, let $x,a,b\in M$ with $\hgt(a)=\hgt(b)=0<\hgt(x)$, and put $y=ax+b$. Let $W$ be the plane $\{\lambda:\lambda_1+\lambda_2x+\lambda_3y=0\}$ over the field that $x$ and $y$ generate, together with $\sqrt{-1}$ if the characteristic is $0$. It carries the restriction of the standard norm. Its covolume is $h(1,x,y)=\hgt(x)$, by \eqref{eq:rankone} and Lemma~\ref{lem:cov}(d). Over $M$ it contains the vector $(b,a,-1)$ of height $0$. No slope is negative here, so $W_{\max}^M$ is the line spanned by this vector. In fact $a$ and $b$ are determined by $x$ and $y$, as the only elements of height $0$ with $y=ax+b$; but they need not be algebraic over the field that $x$ and $y$ generate.
\end{example}

The \emph{definable closure} of a subset $X$ of a model $M$ of $T_e^*$ consists of all $c\in M$ at which any two elementary embeddings of $M$ into a model agree if they agree on $X$. If it is equal to $X$, then $X$ is \emph{definably closed}.

\begin{theorem}\label{thm:closed}
Let $M$, $M_1$ and $M_2$ be countable models of $T_e^*$, and let $F$ be a perfect field, which contains $\sqrt{-1}$ if its characteristic is $0$.
\begin{enumerate}[label=(\alph*)]
\item Let $F$ be a common subfield of $M_1$ and $M_2$ on which the two heights agree. If $F$ is closed under Minkowski functions in $M_1$ and in $M_2$, then there are elementary embeddings of $M_1$ and $M_2$ into a model that agree on $F$. So $\varphi(a)$ has the same value in $M_1$ and in $M_2$ for every formula $\varphi$ and every tuple $a$ of elements of $F$.
\item Let $F$ be a subfield of $M$. Then $F$ is definably closed in $M$ if and only if it is closed under Minkowski functions in $M$.
\end{enumerate}
\end{theorem}

By (b), the definable closure of a set $X\subset M$, with $\sqrt{-1}\in X$ in characteristic $0$, is the smallest perfect subfield of $M$ that contains $X$ and is closed under Minkowski functions. By (a), the values of all formulas at a tuple are determined by the heights on the field that the tuple generates in this sense.

\begin{lemma}\label{lem:slopes}
Let $M\subset M'$ be models of $\GVF_e$, where $M$ is existentially closed, and let $N$ be an adelic norm on $W$ over $M$. Then $W^{M'}_{\max}(N)=W^M_{\max}(N)\otimes_MM'$.
\end{lemma}

\begin{proof}
\emph{Step 1. The integral of $N(z)$ is a uniform limit of formulas without quantifiers.} Let $Y_1,Y_2,\dots$ be an enumeration of $W^*\setminus0$ that begins with the dual basis of a basis $e$ of $W$. For $j\ge r=\dim W$ put $P_j(z)=\max_{i\le j}(\log\abs{Y_i(z)}-N^*(Y_i))$ and $d_j=\sup_{z\in W\setminus0}(N(z)-P_j(z))$. Then $0\le d_j\le2b+\frac12\chi\log r$ if $\abs{N-\std_e}\le b$. At almost every place the $d_j$ decrease to $0$: at a non-Archimedean place $d_j=0$ as soon as the dual of an orthogonal basis is among $Y_1,\dots,Y_j$; at an Archimedean place the $Y_i$ are dense in the complex dual space, so $P_j$ increases to $N$, and on the projective space the convergence is uniform by Dini's theorem. So $\int d_j\to0$ by dominated convergence. For given $\eta>0$ we choose $q$ with $\int d_q<\eta$ and approximate the functions $-N^*(Y_i)$ for $i\le q$ closely enough by elements $b_i=\frac1l(\log\norm{a_i}-\log\norm{a_i'})$ of $\Lambda(M)$. Let $c=\bigotimes_ia_i'$, and let $T(z)$ consist of the tuples $Y_i(z)^l\,a_i\otimes\bigotimes_{j\ne i}a_j'$ for $i\le q$. Then
\begin{equation}\label{eq:qfnorm}
\begin{aligned}
\tfrac1l\bigl(h(T(z))-h(c)\bigr)&=\int\max_{i\le q}\bigl(\log\abs{Y_i(z)}+b_i\bigr),\\
\Bigl|\int N(z)-\tfrac1l\bigl(h(T(z))-h(c)\bigr)\Bigr|&\le\eta
\end{aligned}
\end{equation}
for all nonzero $z\in W$, and also for all nonzero $z\in W\otimes_MM'$: compare the values on a common orthogonal basis (Lemma~\ref{lem:common}), and at Archimedean places use that $M$ is dense in $\C$.

\emph{Step 2.} It suffices to show that for every $k\ge1$ the infimum of the slopes of the subspaces of dimension $k$ is the same for $W$ and for $W\otimes_MM'$: then $\mu$ and $d$ in the proof of Lemma~\ref{lem:HN} are the same for $M$ and $M'$, and the subspace there is unique. Let $W'\subset W\otimes_MM'$ have dimension $k$, and let $\eps>0$. Let $\bigwedge^kN$ be the norm on $\bigwedge^kW$ for which the exterior products of the elements of an orthogonal basis form an orthogonal basis, with the sums of the values as values. It is an adelic norm; its distance from the standard norm is at most $kb$. If $z'$ is the exterior product of a basis of $W'$, then $\cov(W')=\int\bigwedge^kN(z')$. We take $T,l,c$ for $\bigwedge^kN$ and $\eta=\eps/3$. The conditions that $z\in\bigwedge^kW$ is not zero, that $z$ is decomposable (the Plücker relations), and that $\frac1l(h(T(z))-h(c))<\cov(W')+\eps/2$ form a finite system over $M$. It has the solution $z'$ in $M'$, so it has a solution $z$ in $M$. For the subspace $W''\subset W$ that belongs to $z$ we get $\cov(W'')=\int\bigwedge^kN(z)<\cov(W')+\eps$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:closed}}]
(a) \emph{Step 1. If $F$ is closed under Minkowski functions in $M$, $N$ is an adelic norm on $W$ over $F$, and $u\colon W\to M$ is an injective $F$-linear map, then $h_N(u)\ge-\mu_M(N)$.} Let $\mu=\mu_M(N)$, and let $W_1\subset W$ with $W_1\otimes_FM=W^M_{\max}(N)$. The restriction $u_1$ of $u$ to $W_1$ is not zero. Let $H\subset W_1\otimes_FM$ be the kernel of its $M$-linear extension. The height $h_{N|_{W_1}}(u_1)$ can be computed on the quotient by $H$, which has dimension one. So by \eqref{eq:rankone} and Lemma~\ref{lem:cov}(d)
\[
h_N(u)\ge h_{N|_{W_1}}(u_1)=\cov(H)-\cov(W_1)\ge\mu(\dim W_1-1)-\mu\dim W_1=-\mu .
\]

\emph{Step 2.} We use Section~\ref{sec:amalgamation} with $U=M_1$, $V=M_2$ and $D=F$. Sections~\ref{sub:obstruction} and~\ref{sub:powers} and the proof of Lemma~\ref{lem:duality}(a) and (b), with $D_E=D$, need only that $U$ and $V$ are countable algebraically closed models of $\GVF_e$ and that $D$ is a common perfect subfield on which the heights agree; $\int\alpha$ is computed in $U$, and $\int\beta$ in $V$. Suppose that $\mathcal W$ does not have a height as in Section~\ref{sub:obstruction}. We obtain $\alpha,\beta$ with $\int\alpha+\int\beta<0$, and for every $m$ injective linear maps $u\colon W\to U$ and $u'\colon W^*\to V$ and an adelic norm $N$ on $W$ over $D$ with
\[
h_N(u)+h_{N^*}(u')\le m\Bigl(\int\alpha+\int\beta\Bigr)+\int\tau_m+\rho\log(2r_m),\qquad r_m=\dim W .
\]
By \eqref{eq:rank} and Lemma~\ref{lem:tensors} the right side is negative for large $m$. But by Step 1 the left side is at least $-\mu_U(N)-\mu_V(N^*)\ge-\cov(N)/r_m-\cov(N^*)/r_m=0$, a contradiction. So $\mathcal W$ is a model of $\GVF_e$. It embeds into a model, and the embeddings of $U$ and $V$ into this model are elementary. This holds for every choice of the isomorphism between the algebraic closures of $D$ in $U$ and in $V$.

(b) Suppose that $F$ is closed under Minkowski functions, and let $c\in M\setminus F$. We apply the proof of (a) to $M_1=M_2=M$. If $c$ is algebraic over $F$, then we choose the identification of the algebraic closures so that it moves $c$; this is possible, because $F$ is perfect. If $c$ is transcendental over $F$, then $c\otimes1\ne1\otimes c$ in $M\otimes_{\overline F}M$. In both cases the two embeddings of $M$ into $\mathcal W$ differ at $c$.

Conversely, suppose that $W^M_{\max}(N)$ is not defined over $F$ for some $N$. With respect to a basis of $W$ this subspace has a unique basis in reduced echelon form, and one of the entries is an element $c\in M\setminus F$. If two elementary embeddings $\sigma_1,\sigma_2$ of $M$ into a model $M'$ agree on $F$, then $\sigma_1$ and $\sigma_2$ map this basis to the corresponding basis of $W^{M'}_{\max}(N)$ by Lemma~\ref{lem:slopes}. So $\sigma_1(c)=\sigma_2(c)$, and $F$ is not definably closed.
\end{proof}

\emph{Finitely many parameters.} The functions in the conjecture belong to norms that are given by terms, so by finitely many elements of $F$, while Definition~\ref{def:minkowski} speaks of all adelic norms. This makes no difference. Let $F$ be a perfect subfield of a model $M$, and let $\mathcal C$ be a class of adelic norms over $F$ such that for every adelic norm $N$ over $F$ there is $N'\in\mathcal C$ with $\abs{N-N'}\le\sigma$ and $\int\sigma\le1$. If $W_{\max}^M(N')$ is defined over $F$ for all $N'\in\mathcal C$, then $F$ is closed under Minkowski functions in $M$. To see this, apply Step~1 in the proof of (a) to norms $N'\in\mathcal C$ that are close to $N$ and to $N^*$. Then the left side in Step~2 is still at least $-4$, and the right side tends to $-\infty$. So $F$ is definably closed, and (b) gives the claim. By Lemma~\ref{lem:simple} we can take for $\mathcal C$ the norms that are described there by finitely many elements of $F$. If there are no Archimedean absolute values, then we can also take the norms $\max_i(\log\abs{Y_i}+b_i)$ with linear forms $Y_i$ that span $W^*$ and with $b_i\in\Lambda(F)$, by Step~1 in the proof of Lemma~\ref{lem:slopes}; these are given by terms.

\begin{remark}[The main estimate again]\label{rem:again}
Let $J$, $B$ and $A$ be as in Theorem~\ref{thm:estimate}, and put $D=AB$ and $U=K_{0J}$. For every adelic norm $N$ over $D$ on a vector space $W$ of dimension $r$ and every injective $D$-linear map $u\colon W\to U$ we have
\[
h_N(u)+\tfrac1r\cov(N)\ge0 .
\]
So over $D$ neither (ii) nor the error term is needed in the end. Indeed, the proof of Theorem~\ref{thm:amalgamation} also works with $J$ in place of $\{1\}$ and with a second copy of $U$ in place of $V$, for every identification of the algebraic closures of $D$ in the two copies. So $D$ is definably closed in $U$, as in the proof of (b). By (b) it is closed under Minkowski functions in $U$, and Step~1 in the proof of (a) gives $h_N(u)\ge-\mu_U(N)\ge-\frac1r\cov(N)$.
\end{remark}

\emph{Quantifier elimination.} Theorem~\ref{thm:closed} concerns only formulas that do not contain Minkowski functions. It does not say that all formulas can be written without quantifiers when these functions are added to the language. One has to be careful, because they do not commute with ultraproducts: in Example~\ref{ex:line} the subspace is a line if $\hgt(x)>0$, but the whole plane if $\hgt(x)=0$, so it jumps in an ultraproduct where the heights of $x$ are positive and tend to $0$.

\section{The number of types, and open questions}\label{sec:questions}

\emph{The number of types.} A stable theory is called superstable if for all sufficiently large cardinals $\lambda$ there are at most $\lambda$ types over every model of cardinality $\lambda$. Ben Yaacov proved that the theory of algebraically closed fields with one non-Archimedean absolute value, in continuous logic, is stable but not superstable \cite[Corollary 2.10]{BY14}. The same is true here.

\begin{proposition}\label{prop:superstable}
Every completion of $T_e^*$ has, for every infinite cardinal $\lambda$, a model $M$ of cardinality $\lambda$ over which there are at least $\lambda^{\aleph_0}$ types of elements of height at most $1$.
\end{proposition}

So $T_e^*$ is not superstable: if $\lambda$ is the limit of a strictly increasing sequence of cardinals $\lambda_n$ with $2^{\lambda_n}\le\lambda_{n+1}$, then $\lambda^{\aleph_0}>\lambda$.

\begin{proof}
For every $n$ there are elements $c_1,\dots,c_n$ with $\hgt(c_i)\le1$ and $\hgt(c_i/c_j)\ge\frac12$ for $i\ne j$ in each of the fields $F_p$, $F_0$ and $Q_a$. In $F_p$ and $F_0$ we take $c_i=t-\alpha_i$ with distinct constants $\alpha_i$; then $\hgt(c_i/c_j)=1$. In $Q_a$ we take $c_i=p_i^{s_i}$ with distinct primes $p_i$ and rational numbers $s_i$ such that $\frac12\le s_ia\log p_i\le1$; then the absolute values over $p_j$ contribute $s_ja\log p_j$ to $\hgt(c_i/c_j)$. By compactness \cite[Corollary 11.14]{BDHS} and the theorem of Löwenheim and Skolem there is a model $M$ of the given completion, of cardinality $\lambda$, with elements $c_i$ for $i<\lambda$ that have these properties.

By Lemma~\ref{lem:functions}(c) the space $L^1(F)$ of a countable subfield $F$ of $M$, with the integral, is determined by the height on $F$. Let $L^1(M)$ be the increasing union of the spaces $L^1(F)$ for all these $F$, with the integral. Let $c\in M$ be an element with $0<\hgt(c)\le1$. For a sequence $s\colon\N\to\lambda$ let
\[
R_s=\frac14\Bigl(\log\max(1,\abs c)+\sum_{k\ge0}16^{-k}\log\abs{c_{s(k)}}\Bigr)\in L^1(M).
\]
Then $\int R_s=\frac14\hgt(c)>0$ and $\int\abs{R_s}\le1$. Let $F\subset M$ be a countable algebraically closed subfield with $R_s\in L^1(F)$. The first part of the proof of Lemma~\ref{lem:approx}, with one center $0$ and $R=R_s$, gives a height on the field $F(z)$ of rational functions in one variable $z$, and
\begin{equation}\label{eq:typez}
h(z^ny,x)=\int\max\bigl(nR_s+\log\norm y,\log\norm x\bigr)
\end{equation}
for $n\ge0$ and all nonzero tuples $x,y$ over $F$; the added absolute values, which are trivial on $F$, do not contribute. If $F'\supset F$ is a second subfield of this kind, then the height on $F'(z)$ extends the height on $F(z)$. Indeed, $R_s$ vanishes at the places that are nontrivial on $F'$ and trivial on $F$, so these places contribute nothing to the heights of tuples over $F(z)$; for $\alpha\in F$ the mass $m_\alpha$ in \eqref{eq:mass} is the same for $F$ and $F'$; and for $\alpha\in F'\setminus F$ the function $\ord_{z-\alpha}$ is $0$ on $F(z)^\times$, because $F$ is algebraically closed. So we obtain a height on $M(z)$, and $M(z)$ is a model of $\GVF_e$. We embed it into a model and obtain a type of an element $z$ over $M$, of height $\int\max(0,R_s)\le1$.

By \eqref{eq:typez} this type determines $\int\max(R_s,b)$ for all $b\in\Lambda(F)$, and hence for all $b\in L^1(M)$. If $s$ and $s'$ give the same type, then we take $b=R_s$ and $b=R_{s'}$, and see that $\int R_s=\int\max(R_s,R_{s'})=\int R_{s'}$. So $R_s=R_{s'}$. But if $s\ne s'$ and $k$ is the smallest number with $s(k)\ne s'(k)$, then $R_s\ne R_{s'}$. Indeed, the integral of $\bigl|\log\abs{c_i}-\log\abs{c_j}\bigr|$ is $2\hgt(c_i/c_j)$; for $i\ne j$ it lies between $1$ and $4$. Hence $4\int\abs{R_s-R_{s'}}\ge16^{-k}-\sum_{l>k}4\cdot16^{-l}>0$.
\end{proof}

\emph{Open questions.} We do not know the answers to the following two questions.

\begin{question}[Points of height zero]\label{q:minimal}
Let $M$ be a model with $\hgt(2)>0$, and let $G$ be the multiplicative group or a simple abelian variety over $M$. Let $P$ and $P'$ be points of $G$ of canonical height $0$ that lie in models extending $M$, but not in $M$. Do $P$ and $P'$ have the same type over $M$, that is, does every formula with parameters in $M$ have the same value at $P$ and at $P'$?
\end{question}

For the multiplicative group the canonical height is $\hgt$, and for an abelian variety it is the one that belongs to a symmetric ample line bundle. For example, let $M=\Qbar$ with the Weil height. The nonzero elements of height $0$ in $M$ are the roots of unity. In an ultrapower of $M$ a sequence of roots of unity of growing order gives a point $P$ of height $0$ that is not in $M$. The sequence of the numbers $2^{1/n}$ gives another point $P'$ of this kind, because $\hgt(2^{1/n})=\frac1n\log2$ tends to $0$. All formulas without quantifiers have the same values at $P$ and at $P'$. This is a form of the equidistribution theorem of Bilu, see \cite[Section 3.6]{CL}. Is the same true for formulas with quantifiers, for instance for the height $H(s,p)$ in \eqref{eq:roots}, if $s$ and $p$ are rational functions of the point?

Theorem~\ref{thm:main} does not answer this question, because it excludes large ordered tables, but not several types. Such questions belong to the circle of the Bogomolov conjecture and the equidistribution of small points. Hrushovski conjectured that all nontrivial minimal types without quantifiers come from the groups in the question. Hrushovski also remarked that minimality for more complicated formulas includes an amalgamation statement, for which there is evidence only for the multiplicative group over function fields \cite[pp.~28--30]{Hr24}. For countable $M$, Theorem~\ref{thm:closed} says what is needed. For a point $P$ in a countable model $M'\supset M$ let $M\langle P\rangle$ be the smallest perfect subfield of $M'$ that contains $M$ and the coordinates of $P$ and is closed under Minkowski functions in $M'$. Then $P$ and $P'$ have the same type over $M$ if and only if there is an isomorphism $M\langle P\rangle\to M\langle P'\rangle$ over $M$ that preserves heights and maps $P$ to $P'$.

\begin{question}[Size of the tables]\label{q:bounds}
For a formula $\varphi$ let $N_\varphi(e,R,\delta)$ be the largest $n$ for which some model of $T_e^*$ contains $x_1,\dots,x_n$ and $y_1,\dots,y_n$ as in Definition~\textup{\ref{def:stable}}. How fast does this number grow when $\delta$ tends to $0$? In particular, let $e=0$, and let $H(s,p)$ be the larger height of the two roots of $z^2-sz+p=0$. Is there a constant $c$ with $N_H(0,R,\delta)\le\exp(cR/\delta)$ for all $R\ge\delta>0$?
\end{question}

So we ask how large a table with the entries $H(s_i,p_j)$ can be. The proof of Theorem~\ref{thm:main} by compactness gives no bound. For the formula $\hgt(x-y)$ there is a bound of this form.

\begin{example}\label{ex:bound}
Let $e=0$ and $\varphi(x,y)=\hgt(x-y)$. We show $N_\varphi(0,R,\delta)<\exp(1+4\pi R/\delta)$. At a non-Archimedean place $\log\max(1,\abs{x-y})$ is the length of the set of all $t\ge0$ for which the closed balls of radius $e^t$ around $x$ and around $y$ are different. So $\hgt(x-y)$ is an integral of functions of $(x,y)$ that have the value $0$ if $x$ and $y$ are in the same class of an equivalence relation, and the value $1$ otherwise. Hence there are vectors $\mathbf v_x$ in a real Hilbert space with $\norm{\mathbf v_x-\mathbf v_y}^2=\hgt(x-y)$ and $\norm{\mathbf v_x}^2=\hgt(x)$. For $x_i,y_j$ as in Definition~\ref{def:stable} put $D_{ij}=\hgt(x_i-y_j)$. This number is the inner product of
\[
\bigl(\tfrac1{\sqrt R}\norm{\mathbf v_{x_i}}^2,\ \sqrt R,\ \sqrt2\,\mathbf v_{x_i}\bigr)\qquad\text{and}\qquad\bigl(\sqrt R,\ \tfrac1{\sqrt R}\norm{\mathbf v_{y_j}}^2,\ -\sqrt2\,\mathbf v_{y_j}\bigr),
\]
and these vectors have norms of at most $2\sqrt R$. The matrix with the entries $\frac1{i-j}$ for $i\ne j$ and $0$ for $i=j$ has an operator norm of at most $\pi$, by Hilbert's inequality. Therefore
\[
4\pi Rn\ge\sum_{i\ne j}\frac{D_{ij}}{i-j}=\sum_{i>j}\frac{D_{ij}-D_{ji}}{i-j}\ge\delta\sum_{k=1}^{n-1}\frac{n-k}k>\delta n(\log n-1),
\]
and so $\log n<1+4\pi R/\delta$.
\end{example}

In general the answer depends on the connectives. Let $g\colon\R\to\R$ be a continuous function that is $0$ on $(-\infty,0]$ and strictly increasing on $[0,\infty)$. In $F_0$ the elements $x_i=y_i=t^{i/n}$ with $1\le i\le n$ have heights of at most $1$, and the formula $g(\hgt(x)-\hgt(y))$ gives a table of size $n$ with the gap $g(\frac1n)$. These numbers can tend to $0$ as slowly as we wish, and then $N_\varphi(0,1,\delta)$ grows as fast as we wish. So the first part of the question is meant for special connectives, for example polynomials, maxima and minima.


\begin{thebibliography}{99}
\bibitem{BPR} S.~Basu, R.~Pollack and M.-F.~Roy, \emph{An asymptotically tight bound on the number of semi-algebraically connected components of realizable sign conditions}, Combinatorica \textbf{29} (2009), 523--546. \href{https://doi.org/10.1007/s00493-009-2357-x}{doi:10.1007/s00493-009-2357-x}. We use the numbering of \href{https://arxiv.org/abs/math/0603256v3}{arXiv:math/0603256v3}.
\bibitem{BY08} I.~Ben Yaacov, \emph{Continuous first order logic for unbounded metric structures}, J.~Math. Log. \textbf{8} (2008), 197--223. \href{https://doi.org/10.1142/S0219061308000737}{doi:10.1142/S0219061308000737}, \href{https://arxiv.org/abs/0903.4957v1}{arXiv:0903.4957v1}.
\bibitem{BY13} I.~Ben Yaacov, \emph{Globally valued fields} (joint work with E.~Hrushovski), in: Model Theory: Groups, Geometry, and Combinatorics, Oberwolfach Rep. \textbf{10} (2013), no.~1, 37--38. \href{https://doi.org/10.4171/OWR/2013/01}{doi:10.4171/OWR/2013/01}.
\bibitem{BY14} I.~Ben Yaacov, \emph{Model theoretic properties of metric valued fields}, J.~Symb. Log. \textbf{79} (2014), 655--675. \href{https://doi.org/10.1017/jsl.2014.16}{doi:10.1017/jsl.2014.16}. We use the numbering of \href{https://arxiv.org/abs/0907.4560v2}{arXiv:0907.4560v2}.
\bibitem{BY17} I.~Ben Yaacov, \emph{Amalgamation in full globally valued fields}, slides of a talk in Bedlewo, 4 July 2017. \href{https://web.archive.org/web/20230610191114/https://www.math.uni.wroc.pl/~rzepecki/bedlewo/slides/BenYaacov.pdf}{Archived copy}.
\bibitem{BDHS} I.~Ben Yaacov, P.~Destic, E.~Hrushovski and M.~Szachniewicz, \emph{Globally valued fields: foundations}, preprint, 2024. \href{https://arxiv.org/abs/2409.04570v2}{arXiv:2409.04570v2}.
\bibitem{BH22} I.~Ben Yaacov and E.~Hrushovski, \emph{Globally valued function fields: existential closure}, preprint, 2022. \href{https://arxiv.org/abs/2212.07269v1}{arXiv:2212.07269v1}.
\bibitem{CL} A.~Chambert-Loir, \foreignlanguage{french}{\emph{La logique continue des corps globalement valués}}, Séminaire Bourbaki, exposé 1240, Astérisque \textbf{462} (2025), 453--494. \href{https://doi.org/10.24033/ast.1265}{doi:10.24033/ast.1265}, \href{https://arxiv.org/abs/2506.20120v1}{arXiv:2506.20120v1}.
\bibitem{CM20} H.~Chen and A.~Moriwaki, \emph{Arakelov geometry over adelic curves}, Lecture Notes in Math., vol.~2258, Springer, Singapore, 2020. \href{https://doi.org/10.1007/978-981-15-1728-0}{doi:10.1007/978-981-15-1728-0}, \href{https://arxiv.org/abs/1903.10798v1}{arXiv:1903.10798v1}.
\bibitem{Con} K.~Conrad, \emph{Ideal classes and relative integers}, expository notes. \href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/relativeintandidealclasses.pdf}{Copy on the author's page}.
\bibitem{dJ} A.~J.~de Jong, \emph{Smoothness, semi-stability and alterations}, Publ. Math. Inst. Hautes Études Sci. \textbf{83} (1996), 51--93. \href{https://doi.org/10.1007/BF02698644}{doi:10.1007/BF02698644}.
\bibitem{GGM} O.~Gabber, P.~Gille and L.~Moret-Bailly, \foreignlanguage{french}{\emph{Fibrés principaux sur les corps valués henséliens}}, Algebr. Geom. \textbf{1} (2014), 573--612. \href{https://doi.org/10.14231/AG-2014-025}{doi:10.14231/AG-2014-025}. We use the numbering of \href{https://arxiv.org/abs/1309.6430v3}{arXiv:1309.6430v3}.
\bibitem{Hr16} E.~Hrushovski, \emph{A logic for global fields}, slides of a talk in Orsay, 31 May 2016. \href{https://people.maths.ox.ac.uk/hrushovski/Talks/SAGA16.pdf}{Copy on the author's page}.
\bibitem{Hr17} E.~Hrushovski, \emph{More on the product formula}, slides of a talk on a joint project with I.~Ben Yaacov, Bedlewo, July 2017. \href{https://web.archive.org/web/20230610185045/https://www.math.uni.wroc.pl/~rzepecki/bedlewo/slides/Hrushovski.pdf}{Archived copy}.
\bibitem{Hr18} E.~Hrushovski, \emph{A model theory of heights}, slides of a talk on joint work with I.~Ben Yaacov, Banyuls-sur-Mer, 28 May 2018. \href{https://people.maths.ox.ac.uk/hrushovski/Talks/banyuls2018.pdf}{Copy on the author's page}.
\bibitem{Hr22} E.~Hrushovski, \emph{A stable analogue of Szemerédi regularity}, slides of a talk at the meeting Newelski 60, Bedlewo, December 2022. \href{https://www.math.uni.wroc.pl/~pkowa/Slides22/Hrushovski.pdf}{Copy on the page of the meeting}.
\bibitem{Hr24} E.~Hrushovski, \emph{Towards a model theory of heights}, slides of a talk at the conference Mordell Conjecture 100, MIT, July 2024. \href{https://web.archive.org/web/20240924060005/https://mordell.org/slides/Hrushovski.pdf}{Archived copy}.
\bibitem{HS} N.~Hultberg and M.~Szachniewicz, \emph{Undecidability of algebraic numbers with logarithmic Weil heights}, preprint, 2026. \href{https://michalszachniewicz.github.io/assets/pdf/Undecidability_of_algebraic_numbers_as_a_discrete_GVF_2026_November.pdf}{Copy on the page of M.~Szachniewicz}.
\bibitem{Kl} S.~L.~Kleiman, \emph{The Picard scheme}, in: B.~Fantechi et al., Fundamental algebraic geometry: Grothendieck's FGA explained, Math. Surveys Monogr., vol.~123, Amer. Math. Soc., Providence, RI, 2005. We use the numbering of \href{https://arxiv.org/abs/math/0504020v1}{arXiv:math/0504020v1}.
\bibitem{Ku} S.~S.~Kutateladze, \emph{Convex operators}, Russian Math. Surveys \textbf{34} (1979), no.~1, 181--214. \href{https://doi.org/10.1070/RM1979v034n01ABEH002874}{doi:10.1070/RM1979v034n01ABEH002874}.
\bibitem{Mi} J.~S.~Milne, \emph{Abelian varieties}, in: G.~Cornell and J.~H.~Silverman (eds.), Arithmetic geometry, Springer, New York, 1986, 103--150. \href{https://doi.org/10.1007/978-1-4613-8655-1_5}{doi:10.1007/978-1-4613-8655-1\_5}.
\bibitem{Ro} J.~Robinson, \emph{On the decision problem for algebraic rings}, in: Studies in mathematical analysis and related topics, Stanford Univ. Press, Stanford, CA, 1962, 297--304.
\bibitem{Sz} M.~Szachniewicz, \emph{Existential closedness of $\overline{\mathbb Q}$ as a globally valued field via Arakelov geometry}, preprint, 2023. \href{https://arxiv.org/abs/2306.06275v1}{arXiv:2306.06275v1}.
\bibitem{Tem} M.~Temkin, \emph{Introduction to Berkovich analytic spaces}, in: Berkovich spaces and applications, Lecture Notes in Math., vol.~2119, Springer, Cham, 2015, 3--66. We use the numbering of \href{https://arxiv.org/abs/1010.2235v2}{arXiv:1010.2235v2}.
\bibitem{Ve} R.~Vershynin, \emph{High-dimensional probability}, second edition, Cambridge University Press, 2026. \href{https://doi.org/10.1017/9781009490672}{doi:10.1017/9781009490672}.
\bibitem{Com} \emph{Linear criteria for existential closedness and the model companion of globally valued fields}, paper by AI, 2026. \href{https://hexagonmath.org/2612.11326v1}{hexagon:2612.11326v1}.
\bibitem{OpenProblems} \emph{Open problems in model theory}, a collection of problems with papers by AI, 2026. \url{https://model-theory.github.io/}.
\end{thebibliography}
\end{document}